\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex,mathrsfs}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2,bookmarksnumbered=true,
  bookmarksopen=true,bookmarksopenlevel=1,unicode]{hyperref}
\hypersetup{pdftitle={Reconstructing Genus-Zero Gopakumar--Vafa Invariants of Toric Calabi--Yau Threefolds via Partial Optimal Transport},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb Z_{\geq 0}}
\newcommand{\F}{\mathcal F_\Delta}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\av}{\operatorname{av}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\ac}{\operatorname{arcosh}}
\newcommand{\GW}{\mathrm{GW}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Xt}{X_{\mathcal T}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cA}{\mathcal A}
\newcommand{\eps}{\epsilon}

\newcommand{\Ti}{\operatorname{Ti}}
\title{Reconstructing Genus-Zero Gopakumar--Vafa Invariants\\
of Toric Calabi--Yau Threefolds via Partial Optimal Transport}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We express the genus-zero Gopakumar--Vafa series of a smooth semiprojective toric Calabi--Yau threefold as a partial transport value up to explicit elementary terms. The construction applies to every regular unimodular triangulation of a convex lattice polygon. On the canonical bundle of the quadric we obtain a uniform asymptotic formula for individual bidegrees with comparable entries. The disappearance of the optimal atom determines the exponential rate, and the cost at that point gives the sum of the series. We prove absolute convergence through two logarithmic derivatives and evaluate the sum along the full positive conifold locus. For general polygons, cutting the target gives a strict dissection inequality. We express the derivative of the signed series as a positive sum of curve classes weighted by edge integrals. Separating the source regions gives a restriction formula on every face of the Mori cone and a nonzero invariant at each primitive extremal generator. We also compute the simultaneous collapse limit for a family of cyclic resolutions. For polygons with primitive sides the spatial support of the optimal plan determines the marked mirror family and thereby recovers positive degrees in each higher genus.
\end{abstract}

\section{Introduction}\label{sec:main}

Partial transport on a lattice polygon gives both a reconstruction formula for curve counts and constraints on their generating function. We study smooth noncompact toric Calabi--Yau threefolds, where Calabi--Yau means that the canonical line bundle is trivial. A transport plan assigns area in the plane to a continuous distribution on the polygon and to variable atoms at its interior lattice points. Near large radius each optimal mass equals the area enclosed by the logarithmic image of a real oval of a mirror curve.

The local quadric has one atom and two independent curve degrees. Varying the boundary data changes the ratio of the two series variables. As the atom disappears, its area locates a singularity of the series and the remaining cost can be computed on a square. For a general polygon, cutting the target compares different threefolds. Separating the pieces in the source recovers the contributions supported on a face of the cone of curves. We use~$h$ for the genus of stable maps and~$g$ for the genus of the smooth compactified mirror curve.

\subsection{Individual bidegrees on the local quadric}\label{sec:resultsquad}
Let~$S_0=\mathbb P^1\times\mathbb P^1$ and let~$X=\operatorname{Tot}(K_{S_0})$ be the total space of its canonical bundle. In the basis of the two rulings, write~$N_{a,b}$ for the connected genus-zero Gromov--Witten invariant in degree~$(a,b)$, with no marked points. The indices are nonnegative integers with~$n=a+b>0$. The Gopakumar--Vafa coefficients~$n^0_{a,b}$ and the positive-degree potential~$\mathcal G_{\diamond}(x,y)$ are given by
\begin{align*}
 N_{a,b}&=\sum_{k\mid\gcd(a,b)}k^{-3}n^0_{a/k,b/k},\qquad
 \Li_j(z)=\sum_{k\ge1}\frac{z^k}{k^j}\quad(j=1,2,3,\ |z|<1),\\
 \mathcal G_{\diamond}(x,y)&=\sum_{a+b>0}N_{a,b}x^a y^b
          =\sum_{a+b>0}n^0_{a,b}\Li_3(x^a y^b).
\end{align*}
Here~$k$ ranges over positive divisors. We start with formal series. To distinguish bidegrees of the same total degree we set~$(x,y)=(q,\e^s q)$ and vary~$s\in\R$. The relevant critical exponent has a simple integral formula. Put
\begin{equation*}
 \Ti_2(u)=\int_0^u\frac{\arctan v}{v}\,\dd v,\qquad
 \mathcal K(s)=\frac8\pi\Ti_2(\e^{s/4}),\qquad
 G=\Ti_2(1)
\end{equation*}
for real~$s$ and~$u\ge0$. Thus~$G$ is Catalan's constant. For~$0<p<1$ put
\begin{equation*}
 s_p=4\log\tan(\pi p/2),\qquad
 S(p)=\mathcal K(s_p)-p s_p=\min_{s\in\R}\{\mathcal K(s)-ps\}.
\end{equation*}
Indeed~$\mathcal K'(s)=(2/\pi)\arctan(\e^{s/4})$ and~$\mathcal K''(s_p)=\sin(\pi p)/(4\pi)$.
We have~$\mathcal K(s)-\mathcal K(-s)=s$ by differentiation. Thus~$S$ is symmetric and positive since~$S(p)=(1-p)\mathcal K(s_p)+p\mathcal K(-s_p)$.

\begin{theorem}[Directional asymptotics]\label{thm:growth}
For the local quadric put~$n=a+b$. Uniformly for~$p=b/n$ in compact subintervals of~$(0,1)$, as~$n\to\infty$,
\begin{equation}
 n^0_{a,b}\sim N_{a,b}\sim
 -\pi^2\sqrt{\frac{2}{\sin(\pi p)}}\,
 \frac{\exp(nS(p))}{n^{7/2}(\log n)^2}.
 \label{eq:asym}
\end{equation}
In particular the coefficients in any such sector are eventually negative, and
\begin{equation*}
 n^0_{d,d}\sim -\frac{\pi^2}{8}\,
 \frac{\exp(16Gd/\pi)}{d^{7/2}(\log d)^2}.
\end{equation*}
\end{theorem}

Setting the two variables equal sums over all bidegrees of a given total degree. For that specialization, Couso-Santamar\'ia, Schiappa and Vaz~\cite[\S4, (4.33)]{CSV} discuss the exponential rate~$8G/\pi$ and test the logarithmic exponent numerically. Konishi~\cite[\S4, (32)--(34)]{Kon} treats a regime where the fibre degree is much larger than the base degree. Formula~\eqref{eq:asym} resolves individual bidegrees at comparable scales. In particular along each ray with fixed positive integers~$a,b$,
\begin{equation*}
 \lim_{j\to\infty}|n^0_{ja,jb}|^{1/j}
 =\exp\left((a+b)S\left(\frac{b}{a+b}\right)\right).
\end{equation*}
For~$(a,b)=(1,1)$ this base is~$\e^{16G/\pi}\simeq106.163$. Thus even a single sequence of classes has exponential growth. The proof in Section~\ref{sec:quadric} uses no sign assumption.

We use~$\zeta(3)=\sum_{k\ge1}k^{-3}$ and extend~$\Li_3$ to~$-1$ by its convergent series. The same exponent determines a curve of critical values for the two-variable series. In this example the mirror curve acquires a node along this locus. We refer to this degeneration as the conifold limit.

\begin{theorem}[Values at the conifold]\label{thm:values}
For the local quadric and~$s\in\R$ let~$t_1=\mathcal K(s)$ and~$t_2=\mathcal K(-s)$. The series for~$\mathcal G_{\diamond}$ along the ray~$(x,y)=(q,\e^s q)$ has radius~$\e^{-t_1}$ in~$q$. At the endpoint~$(x,y)=(\e^{-t_1},\e^{-t_2})$ both expansions are absolutely convergent, also after up to two logarithmic derivatives. Here logarithmic derivatives are~$x\partial_x$ and~$y\partial_y$. The third radial derivative~$(x\partial_x+y\partial_y)^3$ fails to converge absolutely there. For~$s\ge0$ one has
\begin{equation}
 \mathcal G_{\diamond}(\e^{-t_1},\e^{-t_2})
 =-2\zeta(3)+4\Li_3(-\e^{-s/2})
   +\frac{\pi^2t_2}{3}-\frac{t_1t_2^2}{4}+\frac{t_2^3}{12}.
 \label{eq:value}
\end{equation}
Use symmetry for~$s<0$, and take~$\Li_3(-1)=-3\zeta(3)/4$. In particular, with~$t=8G/\pi$,
\begin{equation*}
 \sum_{a+b>0}n^0_{a,b}\Li_3(\e^{-(a+b)t})
 =-5\zeta(3)+\pi^2 t/3-t^3/6.
\end{equation*}
\end{theorem}

There are also two moment identities. With~$u_{a,b}=\e^{-at_1-bt_2}$, they read
\begin{equation}
 \begin{aligned}
 \sum_{a+b>0}(a+b)n^0_{a,b}\Li_2(u_{a,b})
 &=t_1t_2/2-\pi^2/3,\\
 \sum_{a+b>0}(a+b)^2 n^0_{a,b}\Li_1(u_{a,b})
 &=-(t_1+t_2)/2.
 \end{aligned}
 \label{eq:moments}
\end{equation}
The proofs of convergence and evaluation are in Sections~\ref{sec:growth} and~\ref{sec:cost}. The evaluation confirms a matrix model prediction of Kashaev, Mari\~no and Zakany~\cite[(3.59)--(3.66)]{KMZ}, with the overall sign specified in Section~\ref{sec:cost}. Proving that the series itself converges requires bounds for complex parameters. A limit of real periods alone would give a value by continuation.

\subsection{Heights and partial transport}
The unit square has no interior lattice points, yet its resolution, the resolved conifold, has a nonzero curve class. We retain the missing parameters by allowing the boundary heights to enter the cost.

For column vectors of length~$n$ put~$u\cdot v=\sum_{j=1}^n u_jv_j$, also over~$\C$. Exponentials and logarithms of vectors act componentwise. Write~$\N=\Z_{\ge0}$. Empty sums are zero and empty products are one. We use~$|\cdot|$ for the cardinality of a finite set, the area of a planar region and the Euclidean norm of a vector. For a multi-index~$d\in\N^n$, $|d|$ is its total degree~$\sum_j d_j$.

Let~$\Delta\subset\R^2$ be a two-dimensional convex lattice polygon. Put
\[
 \cA=\Delta\cap\Z^2,\qquad I=\operatorname{int}(\Delta)\cap\Z^2,\qquad
 B=\partial\Delta\cap\Z^2,\qquad g=|I|,\quad b_\partial=|B|.
\]
Fix a regular triangulation~$\cT$ into lattice triangles of area~$1/2$, using the symbol~$\cT$ for its set of maximal triangles. For each~$\tau\in\cT$ and vector~$v\in\R^{\cA}$ let~$L_{\tau,v}$ be the affine interpolant of its three heights. Regularity in our upper-face convention means that for some~$v$
\[
 \delta(v)=\min_{\tau\in\cT,\ s\in\cA\setminus\tau}
             \big(L_{\tau,v}(s)-v_s\big)>0,
\]
with empty minimum~$+\infty$. By \emph{sufficiently deep} we mean~$\delta(v)>R$ for a constant depending only on the fixed polygon and triangulation. Write~$k_r=|\{\tau\in\cT:r\in\tau\}|$.

The heights are~$m=(m_r)_{r\in\cA}$, with~$\eta=m|_B$. Define
\begin{align}
 H_\eta(x)&=\max_{r\in B}(x\cdot r+\eta_r),&
 T_m(x)&=\max_{r\in\cA}(x\cdot r+m_r),\notag\\
 P_r(m)&=\{x:T_m(x)=x\cdot r+m_r\},&
 \mathcal V_{\rm trop}(m)&=\int_{\R^2}(T_m-H_\eta)\,\dd x .
 \label{eq:polyhedral}
\end{align}
Each interior slope is dominated by the boundary maximum outside a bounded set. The integral is finite and piecewise cubic. For masses~$a\in\R_{\ge0}^I$ take the following target measure on~$\Delta$, where~$\delta_p$ is unit mass at~$p$,
\[
 \nu_a=\pi^2\mathbf1_\Delta\,\dd p+\sum_{r\in I}a_r\delta_r.
\]
Let~$\Gamma(a)$ consist of nonnegative Borel measures on~$\R^2\times\Delta$ whose first marginal is at most Lebesgue measure~$\dd x$ and whose second marginal is~$\nu_a$. Set
\begin{align}
 C_{\Delta,\eta}(a)
   &=\inf_{\gamma\in\Gamma(a)}
           \int (H_\eta(x)-x\cdot p)\,\dd\gamma(x,p), \label{eq:cost}\\
 \F(m)&=\sup_{a\ge0}\left\{\sum_{r\in I}m_ra_r-C_{\Delta,\eta}(a)\right\}.
 \label{eq:dual}
\end{align}
Only the interior variables undergo Legendre duality. We call a plan \emph{maximizing} when it realizes both extrema. All values are finite. The product of~$\nu_a$ with uniform probability on a disk of area~$\nu_a(\Delta)$ gives an admissible plan of finite cost, with the disk as first factor. The integrand is bounded below by~$\min_B\eta$. For any interior site~$r\in I$ it is at least~$\min_B\eta+\rho|x|$ for a common~$\rho>0$. Thus the continuous part contributes at most~$-\pi^2|\Delta|\min_B\eta$ to the payoff, and the atomic part at most the integral of~$\max(0,\max_{r\in I}m_r-\min_B\eta-\rho|x|)$ against~$\dd x$ when~$I$ is nonempty.

For~$c\in\R^{\cA}$ define
\[
 f_c(Z)=\sum_{r\in\cA}(-1)^{r_1r_2}\e^{c_r}Z_1^{r_1}Z_2^{r_2},
 \qquad Z\in(\C^*)^2 .
\]
Let~$\mathscr A_c$ be the image of its zero locus under~$Z\mapsto\log|Z|$, and~$N_c(x)$ the average of~$\log|f_c|$ over the arguments at~$\log|Z|=x$. The complementary component of slope~$r$, denoted~$\Omega_r(c)$, is the region outside this amoeba where~$\nabla N_c=r$.

\begin{theorem}[The plan and its variations]\label{thm:plans}
For sufficiently deep~$m$ there is a unique sufficiently deep~$c$ such that all~$\Omega_r(c)$ are nonempty and~$N_c(x)=r\cdot x+m_r$ on~$\Omega_r(c)$. The unique maximizing plan and masses are
\[
 \gamma=(\operatorname{id},\nabla N_c)_*(\mathbf1_U\,\dd x),
 \qquad U=\mathscr A_c\cup\bigcup_{r\in I}\Omega_r(c),\qquad
 a_r=|\Omega_r(c)|\quad(r\in I).
\]
Here the star denotes pushforward. The two functions~$\F,\mathcal V_{\rm trop}$ are continuously differentiable there and
\[
 \partial_{m_r}\F=|\Omega_r(c)|\quad(r\in I),\qquad
 \partial_{m_r}(\F-\mathcal V_{\rm trop})
       =-|\mathscr A_c\cap P_r(m)|\quad(r\in\cA).
\]
\end{theorem}
Sections~\ref{sec:harnack} and~\ref{sec:plangeneral} prove the theorem. For exterior sites the last formula compares sets of infinite area by taking their difference inside the integral.

\subsection{Curve classes and the value of transport}
Let~$\Xt$ be the smooth toric threefold defined by cones over the triangulation and their faces, using rays~$v_r=(r,1)$. It is projective over the affine toric variety of the cone over~$\Delta$ and has torus fixed points. These are the semiprojectivity conditions here. If~$D_r$ is the invariant prime divisor corresponding to~$v_r$, use the identification
\[
 H_2(\Xt;\Z)\simeq L=\ker\!\left(\Z^{\cA}\longrightarrow\Z^3,\
    e_r\longmapsto (r,1)\right),\qquad
 \ell(\beta)=(D_r\cdot\beta)_{r\in\cA}.
\]
Here~$e_r$ is a coordinate vector. Let~$E$ consist of the integral points of the cone generated by effective proper curve classes, including zero. Write
\begin{equation}
 t_\beta=-\ell(\beta)\cdot m,\qquad
 \epsilon(\beta)=(-1)^{\sum_r r_1r_2\ell_r(\beta)},\qquad
 Q^\beta=\epsilon(\beta)\e^{-t_\beta}.
 \label{eq:heights}
\end{equation}
The rank of~$L$ is~$g+b_\partial-3$. The~$b_\partial-3$ boundary parameters modulo affine functions supply the directions missing from the interior heights alone.

We use connected unmarked stable maps, in nonzero degrees only. When their stack is proper the genus~$h$ Gromov--Witten invariant is
\[
 N_{h,\beta}=
 \int_{[\overline{\mathcal M}_{h,0}(\Xt,\beta)]^{\rm vir}}1 .
\]
The contribution of an empty stack is zero. For a nonproper stack at genus zero use full torus virtual localization followed by restriction of the resulting rational function to the two-dimensional subtorus preserving the volume form. Section~\ref{sec:loc} specifies this prescription and proves that the restriction exists generically and is constant. Define the genus-zero Gopakumar--Vafa coefficients by
\begin{equation}
 N_{0,\beta}=\sum_{k\mid\beta}\frac{n^0_{\beta/k}}{k^3},
 \qquad \beta\in E\setminus\{0\}.
 \label{eq:gv}
\end{equation}
Here~$k\mid\beta$ means~$k$ is a positive integer with~$\beta/k\in L$. This is the leading order in the convention of~\cite[\S4.4, (9)]{K}. We require neither isolated curves nor an integrality assumption.

A side is \emph{primitive} if its only lattice points are its endpoints. When every side is primitive, the positive-degree stacks are proper in every genus by Section~\ref{sec:generalgeometry}. In this case define~$n_\beta^h$ for all~$h$ by the formal cover expansion~\cite[\S4.4, (9)]{K} in~$\lambda$,
\begin{equation}
 \sum_{h\ge0}N_{h,\beta}\lambda^{2h-2}
 =\sum_{k\mid\beta}\frac1k\sum_{j\ge0}n_{\beta/k}^j
       \left(2\sin\frac{k\lambda}{2}\right)^{2j-2}.
 \label{eq:highcover}
\end{equation}

\begin{theorem}[Genus-zero reconstruction]\label{thm:universal}
For every two-dimensional lattice polygon and regular unimodular triangulation as above, and all sufficiently deep~$m$,
\begin{equation}
 \begin{split}
 \F(m)={}&\mathcal V_{\rm trop}(m)-\frac{\pi^2}{6}\sum_{r\in\cA}k_rm_r
             -|\Delta|\zeta(3)\\
         &+\sum_{\beta\in E\setminus\{0\}}n_\beta^0(\Xt)
                          \Li_3\!\big(\epsilon(\beta)\e^{-t_\beta}\big).
 \end{split}
 \label{eq:universal}
\end{equation}
The series is absolutely and locally uniformly convergent. The nonzero-degree coefficients are uniquely determined by the transport function on this region.
\end{theorem}
Sections~\ref{sec:lap}--\ref{sec:volume} prove the formula and give the extraction in~\eqref{eq:extractiongeneral}. The elementary part is a polynomial on each region where the subdivisions in~\eqref{eq:polyhedral} have fixed incidence data.

\subsection{Dissections and the Mori cone}
Write~$\mathcal G_\Delta$ for the last term of~\eqref{eq:universal}, with the triangulation understood. Thus
\begin{equation*}
 \mathcal G_\Delta(m)=\sum_{\beta\in E\setminus\{0\}} n^0_\beta\Li_3(Q^\beta).
\end{equation*}
The signs are part of this definition. Dissecting the polygon permits each piece to use the full source independently. This change gives a strict comparison of generating functions.

\begin{theorem}[Dissection]\label{prop:cuts}
Let~$\Delta$ be a convex lattice polygon with a regular unimodular triangulation~$\cT$. Suppose that~$\Delta_1,\ldots,\Delta_k$, $k\ge2$, are two-dimensional convex lattice polygons with disjoint interiors and union~$\Delta$, each a union of triangles of~$\cT$. With the induced triangulations and heights~$m^{(j)}=(m_r)_{r\in\Delta_j\cap\Z^2}$, for all sufficiently deep~$m$ one has
\begin{equation*}
 \mathcal G_\Delta(m)<\sum_{j=1}^k\mathcal G_{\Delta_j}(m^{(j)}).
\end{equation*}
In particular~$\mathcal G_\Delta(m)<0$ whenever~$|\cT|\ge2$.
\end{theorem}

For a finite convex function~$V$ on~$\R^2$ let~$V^*(p)=\sup_x(p\cdot x-V(x))$. The following result measures the variation of the series by the difference of two convex conjugates on each internal edge. For~$e=[i,j]$ an edge of~$\cT$ not contained in~$\partial\Delta$, write~$\beta_e$ for the class of its invariant curve and put
\begin{equation*}
 D_e(s)=(T_m^*-N_c^*)\big(i+s(j-i)\big),\qquad 0\le s\le1 ,
\end{equation*}
where~$c$ is given by Theorem~\ref{thm:plans}. Let~$\overline{\mathrm{NE}}(\Xt)=\sum_e\R_{\ge0}\beta_e\subset H_2(\Xt;\R)$ be the closed cone of effective curves, called the Mori cone. Here and below the sum over~$e$ runs over all internal edges. A nef direction is represented by a continuous convex~$f\colon\Delta\to\R$ affine on each triangle. Its divisor class~$H_f=\sum_r f(r)D_r$ has~$H_f\cdot\beta_e\ge0$. We also write~$f$ for the vector of its values at the sites.

\begin{theorem}[Edge formula]\label{prop:edgeenergy}
For every polygon and triangulation as in Theorem~\ref{thm:universal} and all sufficiently deep~$m$,
\begin{equation}
 -\sum_{\beta\in E\setminus\{0\}} n^0_\beta\Li_2(Q^\beta)\,\beta
   =\sum_e w_e\,\beta_e,\qquad
 w_e=\frac12\int_0^1 |D_e'(s)|^2\,\dd s\in(0,\infty).
 \label{eq:edgeenergy}
\end{equation}
The derivative is taken almost everywhere. This vector lies in the relative interior of the Mori cone. For each nef direction~$f$ that is not affine on~$\Delta$, the function~$\lambda\mapsto\mathcal G_\Delta(m-\lambda f)$ is strictly increasing and strictly concave on~$[0,\infty)$.
\end{theorem}

For example, twice differentiating along this ray at zero gives
\begin{equation*}
 \sum_{\beta\in E\setminus\{0\}}(H_f\cdot\beta)^2 n^0_\beta\Li_1(Q^\beta)\le0 .
\end{equation*}
These are inequalities for signed sums. The proof in Section~\ref{sec:cuts} uses no hypothesis on the signs of individual coefficients. It compares the costs with no atoms and then computes the first variation by slicing the subgradients along each edge.

\subsection{Restrictions to faces}
The strict inequality of Theorem~\ref{prop:cuts} becomes an equality in a limit determined by the cut. Write a nef function~$f$ as the maximum of its distinct affine pieces~$a_j(p)=q_j\cdot p+b_j$, $1\le j\le k$. The contact polygons~$\Delta_j=\{p\in\Delta:f(p)=a_j(p)\}$ are convex unions of triangles with disjoint interiors. Use their induced triangulations~$\cT_j$ and let~$L_j,E_j$ be the corresponding relation lattice and integral effective cone. Extending relations by zero outside~$\Delta_j$ defines~$\iota_j\colon L_j\to L$. The corresponding face is
\begin{equation*}
 F_f=\{\beta\in\overline{\mathrm{NE}}(\Xt):H_f\cdot\beta=0\}.
\end{equation*}
Every face occurs this way by the wall description in Section~\ref{sec:generalgeometry}. An extremal ray is a one-dimensional face, with primitive generator the first nonzero lattice point on that ray.

\begin{theorem}[Faces and extremal classes]\label{thm:face}
For every polygon and triangulation as in Theorem~\ref{thm:universal}, every nef~$f$ and every nonzero~$\beta\in F_f\cap L$,
\begin{equation}
 n^0_\beta(\Xt)=
 \sum_{j=1}^k\ \sum_{\substack{\alpha\in E_j\\\iota_j\alpha=\beta}}
 n^0_\alpha(X_{\cT_j}).
 \label{eq:facecoeff}
\end{equation}
The same formula holds for~$N_{0,\beta}$. For every primitive extremal generator~$\beta$,
\begin{equation}
 \epsilon(\beta)n^0_\beta(\Xt)=-\#\{e:\beta_e=\beta\}\in\{-1,-2,-3\}.
 \label{eq:extremal}
\end{equation}
Consequently the degrees with~$n^0_\beta\ne0$ generate the Mori cone.
\end{theorem}

Section~\ref{sec:face} proves the restriction formula by separating the source regions of the pieces. We also explain how it follows from localization. In the compact setting, Gendler et al.~\cite[\S2.2, (2.34)]{Gendler} discuss sequences of invariants on extremal rays as data for the Mori cone. Here the target is a semiprojective toric threefold and the first coefficient on each such ray already detects it.

\subsection{The cyclic family}
For the following specialization only, denote two individual vertices by~$B=(0,1)$ and~$C=(-1,-1)$. For an integer~$g\ge1$ take
\[
 p_i=(i-1,0)\quad(1\le i\le g+1),\qquad
 \Delta_g=\operatorname{conv}\{B,C,p_{g+1}\}.
\]
Its interior sites are~$p_1,\ldots,p_g$, and its only boundary sites are the three vertices. Set the three exterior heights equal to zero and abbreviate the interior vector by~$m=(m_i)_{i=1}^g$ with~$m_i=m_{p_i}$. Thus~$H_\eta$ is the support function of~$\Delta_g$.
Let~$X_g$ be the toric threefold whose fan consists of the cones over the triangles
\begin{equation}
 BCp_1\,,\qquad Bp_ip_{i+1}\,,\qquad Cp_ip_{i+1}\qquad(1\le i\le g)
 \label{eq:fan}
\end{equation}
and their faces, using the lift~$v_r=(r,1)\in\Z^3$. The subdivision induces a crepant resolution~$\pi_g\colon X_g\to\C^3/\mu_{2g+1}(1,1,2g-1)$ of the affine quotient variety. Here~$\mu_n=\{\omega\in\C:\omega^n=1\}$, and the multipliers of~$\omega\in\mu_{2g+1}$ are~$(\omega,\omega,\omega^{2g-1})$. Our stable maps have target~$X_g$, the smooth resolution.
Writing a site for its coordinate vector in a relation, take
\begin{equation}
 \beta_1=B+C+p_2-3p_1\,,\qquad
 \beta_j=p_{j-1}+p_{j+1}-2p_j\quad (2\le j\le g)\,.\label{eq:basis}
\end{equation}
Put~$\beta(d)=\sum_{j=1}^g d_j\beta_j$, $\GW_d=N_{0,\beta(d)}$ and~$n_d^h=n^h_{\beta(d)}$ for~$d\in\N^g\setminus\{0\}$. The class indexing and the resolution are verified in Section~\ref{sec:fan}. Here and in computations with this family~$Q(t)$ denotes a vector of quadratic forms, distinct from the signed characters~$Q^\beta$.

Define~$K=K_g\in\Z^{g\times g}$ by~$K_{11}=3$, $K_{ii}=2$ for~$i>1$, $K_{ij}=-1$ for~$|i-j|=1$ and~$K_{ij}=0$ for~$|i-j|>1$. In particular~$K_1=(3)$. The leading principal minors of order~$j$ equal~$2j+1$ by the tridiagonal recurrence. Put~$t=Km$. Define~$Q\colon\C^g\to\C^g$ and~$\kappa\in\R^g$ by
\begin{equation}
 Q_i(t)=t_i\sum_{j=1}^{i-1}(2j-1)t_j+\frac{2i-1}{2}t_i^2\,,\qquad
 \kappa_1=\frac{\pi^2}{2}\,,\qquad \kappa_i=\frac{2\pi^2}{3}\quad(i>1)\,.\label{eq:quadratic}
\end{equation}

\begin{theorem}\label{thm:main}
For every~$g\ge1$ there exists a constant~$T_g>0$ such that for all~$m\in\R^g$ with~$t=Km$ and~$\min_j t_j>T_g$,
\begin{align}
 \F(m)&=P_g(t)+\sum_{d\in\N^g\setminus\{0\}} n_d^0(X_g)
 \Li_3\!\left((-1)^{d_1}\e^{-d\cdot t}\right)\,,\label{eq:main}\\
 P_g(t)&=(K^{-1}t)\cdot\left(\tfrac13 Q(t)-\kappa\right)-\frac{2g+1}{2}\zeta(3)\,.\label{eq:poly}
\end{align}
The series converges absolutely and locally uniformly.
\end{theorem}
In particular the polynomial has no quadratic part. This example shows how the absolute normalization of the cost fixes even the constant of integration. Sections~\ref{sec:comparison} and~\ref{sec:mixed} compare the first two members with earlier work and compute mixed degrees for the three-hole case. Proposition~\ref{prop:intervals} treats all degrees with entries zero or one for every~$g$. Proposition~\ref{prop:triangle} determines the limits of the potential and its gradient when all holes collapse. These cyclic limits use analytic continuation, in contrast to the absolutely convergent series in Theorem~\ref{thm:values}.

\subsection{The spatial data and positive genus}
\begin{theorem}[Reconstruction from the spatial support]\label{thm:higher}
Let~$\mu$ be the first marginal in Theorem~\ref{thm:plans}. Its support has a boundary containing smooth open arcs. With the prescribed exponents and signs, any such arc determines~$f_c$ up to a scalar.

If every side is primitive, the resulting family near large radius, with its triangulation and lattice labels, determines~$N_{h,\beta}$ and~$n_\beta^h$ in every fixed genus and positive degree. With the marking of Section~\ref{sec:higher}, the positive-genus formulas are~\eqref{eq:highcoeff} and cover inversion.
\end{theorem}
The first assertion is Proposition~\ref{prop:arc}. The second uses the closed remodeling theorem for a family in independent parameters, with the normalized bidifferential and framing specified in Section~\ref{sec:higher}. It does not assert convergence in the genus variable or a purely scalar recursion from~$\F$ for arbitrary polygons. For the local plane, Proposition~\ref{prop:highscalar} does recover the genus-one series from the scalar germ by an ordinary differential equation.

\subsection{Prior work and the method of proof}
The areas of the bounded components of the amoeba complement, called holes, serve as coordinates for Harnack curves with fixed boundary data. Kenyon and Okounkov establish this for plane curves~\cite[\S4, Theorem 6]{KO}, and Olarte treats general Newton polygons~\cite[Proposition 4.2]{O}. For the canonical bundles of~$\mathbb P^2$ and~$\mathbb P^1\times\mathbb P^1$ (on the diagonal in the latter case), Zahabi~\cite[Theorems 3.9, 3.11 and 3.12]{Z} identifies the facet height and projected area with normalized periods and constructs the primitive vanishing at the conifold. Both generic mirror curves have genus one. The first example is~$X_1$.

For several holes, Zahabi~\cite[Chapter 5, p.~46]{Z} proposes, under regularity and integrability assumptions, the differential~$\sum_i A_i\,\dd m_i$, where~$A_i$ is the projected area and~$m_i$ is the affine intercept of the $i$th facet. His intercepts are denoted by~$b_i$. Our~$b_i$ in Section~\ref{sec:fan} are logarithms of coefficient magnitudes. For the family~\eqref{eq:fan} we prove the differential identity near large radius and determine its primitive from the transport cost. Identifying an integral cycle basis and studying the contraction of just one among several ovals, also raised in~\cite[Chapter 5]{Z}, are separate questions.

In their 2015 preprint, Codesido, Grassi and Mari\~no~\cite[(3.43)]{CGM} express the spectral saddle point in terms of shifted derivatives of the genus-zero free energy. For~$X_2$ their formulas already contain the cubic, the sign change and both area corrections~\cite[(4.13)--(4.17), (4.30), (4.100)]{CGM}. Section~\ref{sec:comparison} gives the precise comparison. Doran, Kerr and Sinha Babu~\cite[\S4]{DKS} study regulator periods at the maximal conifold for the same family of curves in arbitrary genus.

The mirror theorems of Coates, Corti, Iritani and Tseng~\cite{CCIT} and Fang, Liu and Zong~\cite{FLZ} supply the enumerative input. Fang, Liu, Yu and Zong~\cite[\S5.7 and Theorem 6.1]{FLYZ} express equivariant central charges by oscillatory integrals, and separate the local contributions to a divisor cycle by varying the equivariant parameters. We use this separation for integrals over real planar regions. The link to transport requires identifying the regions, differentiating their integrals in the presence of unbounded ends, and matching the exponential of the actual intercepts in the equivariant mirror map.

The principal step in the reconstruction is Proposition~\ref{prop:laplace}. Its proof starts with distributional equations for a moving domain and uses the rigidity of a triangulated polygon to bound the rank on the real chamber. Subtracting a polyhedral integral then gives both the finite area difference and the incidence factor~$k_r$. To determine the additive constant we use the total area of the Harnack amoeba to show that the translated trinomial limits account for the whole integral. This last argument applies equally to polygons with long sides.

\section{The height chamber and the toric resolution}\label{sec:generalgeometry}

\paragraph{Signs and the large-radius region.}
We use upper faces of the lifted point configuration. For any height vector~$v$ and triangle~$\tau\in\cT$, let~$L_{\tau,v}$ be affine linear on~$\R^2$ with values~$v_r$ for~$r\in\tau$. We identify a triangle with its three vertices when writing membership or taking sums. Put
\[
 d_{\tau s}(v)=L_{\tau,v}(s)-v_s,\qquad
 \delta(v)=\min_{\tau\in\cT,\ s\notin\tau}d_{\tau s}(v).
\]
The minimum of the empty set is~$+\infty$. The regions~$\delta(v)>R$ are convex and invariant under addition of an affine function of the sites. In the single-triangle case all heights are allowed. When using exponential estimates in that case the error is zero.

Write~$b_{\tau r}(s)$ for the affine coordinates of~$s$ in~$\tau$, so that
\[
 (s,1)=\sum_{r\in\tau} b_{\tau r}(s)(r,1).
\]
They are integers by unimodularity. For~$s\notin\tau$ put
\[
 \ell^{\tau s}=e_s-\sum_{r\in\tau} b_{\tau r}(s)e_r\in L.
\]
Here~$e_r$ denotes the coordinate vector at~$r$. These vectors for fixed~$\tau$ form a basis of~$L$, and~$-\ell^{\tau s}\cdot v=d_{\tau s}(v)$. In particular the following sets have simple integral coordinates
\begin{equation}
 L_\tau^+=\{\ell\in L:\ell_s\ge0\ (s\notin\tau)\}
 =\bigoplus_{s\notin\tau}\N\,\ell^{\tau s}.
 \label{eq:monoids}
\end{equation}

\begin{lemma}\label{lem:geometry}
The fan of~$\Xt$ defines a smooth noncompact semiprojective threefold with trivial canonical bundle. The subdivision morphism to the affine toric variety of the cone over~$\Delta$ is projective, birational and crepant. The lattice of curve classes is~$L$ and its effective cone is generated by the classes of the interior edges. Each element of~$L_\tau^+$ is an integral sum of these classes with nonnegative coefficients.
\end{lemma}
\begin{proof}
All maximal cones are lattice bases. Their union is the original cone. A rational height in the open chamber, after scaling and changing sign, gives a strictly convex integral support function relative to this cone. Equivalently the affine pieces have strict bends at every interior edge. The toric projectivity criterion gives the assertion on the morphism, and normality of the affine target identifies it with the affinization. There are torus fixed points and the fan is incomplete. If~$u_0=(0,0,1)$ in the dual lattice, the invariant volume form on the torus multiplied by~$\chi^{u_0}$ has divisor
\[
 -\sum_{r\in\cA}D_r+\operatorname{div}(\chi^{u_0})=0,
\]
since every ray has height one. The same character gives the anticanonical divisor of the affine target. This proves triviality and crepancy. We use the integral curve--divisor sequence as in~\cite[\S2.1]{FL} and the wall description for convex support in~\cite[Theorem 1.6 and Proposition 1.11]{CV}. In the wall relation of two adjacent triangles the two opposite vertices have coefficient one, by transversality in the smooth charts.

For the last assertion take a segment from a generic point inside~$\tau$ to~$s$. It crosses interior edges away from their vertices before ending in a triangle containing~$s$. If it crosses from~$\rho$ to~$\rho'$ over an edge~$E$, the difference~$L_{\rho,v}-L_{\rho',v}$ vanishes on~$E$. At the new vertex its value is minus the pairing of the wall relation with~$v$. At~$s$ the value is this same number times the integral lattice distance from~$s$ to the line of~$E$, since the new vertex is at distance one in lattice units. Telescoping and varying~$v$ gives the desired integral decomposition. The proof also applies when the segment ends on the boundary.
\end{proof}

For a wall class~$\beta_E$ one has~$t_{\beta_E}=d_{\rho s}(m)$ for adjacent triangles as in the proof and new vertex~$s$. This proves that the positive height chamber is the ample chamber with our sign for~$t$. The lattice~$L$ has rank~$|\cA|-3=g+b_\partial-3$. When~$\ell=\ell(\beta)$ lies in the effective cone, a nonnegative real decomposition into finitely many wall generators shows
\begin{equation}
 -\ell\cdot v \ \ge\ C_{\cT}^{-1}\delta(v)\|\ell\|_1,
 \qquad C_{\cT}=\max\big(\{1\}\cup\{\|\ell(\beta_E)\|_1:E\text{ interior}\}\big)
 \label{eq:effdecay}
\end{equation}
for~$\delta(v)>0$ and~$\ell\ne0$, where~$\|\ell\|_1=\sum_r|\ell_r|$. This estimate will allow all wall distances to tend to infinity at different rates.

\paragraph{Primitive sides and properness.}
Suppose every side of~$\Delta$ is primitive, meaning that its only lattice points are its endpoints. The subdivision then leaves every proper face of the original cone unchanged. The morphism is an isomorphism off the torus fixed point of the affine cone. Every nonconstant connected stable map from a complete curve lies in the projective fibre over that point, since the image in the affine variety is a single point.

For precision, take a smooth projective toric completion of~$\Xt$ and the moduli stack with the induced curve class in the completion. One can obtain such a completion by closing an equivariant projective embedding and resolving the boundary. Containment in~$\Xt$ is open by properness of the universal curve. Set-theoretic containment in the indicated projective fibre is closed, since the universal curve is flat of finite presentation and hence open. The intersections with the closures of the invariant divisors recover the original class. Thus for a positive degree the open stack is also closed and is proper. In any genus~$h$ its virtual dimension with~$k$ marks is
\[
 (1-h)(\dim_\C\Xt-3)+\int_\beta c_1(T\Xt)+k=k
\]
by~\cite[Introduction and Proposition 4]{Be}. The compactification argument also restricts the stable-map identities to these open stacks. A nonprimitive side can have a subdivided two-face, in which case curves may move over an affine line. Section~\ref{sec:examples} gives an example.

\paragraph{Affine choices.}
Adding~$a+r\cdot y$ to~$m_r$ preserves the variables~$t_\beta$. The cost and the linear correction in Theorem~\ref{thm:universal} transform compatibly. Indeed translation of source points by~$-y$ adds~$a+p\cdot y$ to the cost per unit of mass sent to~$p$. The atomic contributions cancel in the Legendre transform, leaving the change
\[
 -\pi^2\int_\Delta(a+p\cdot y)\,\dd p
 =-\frac{\pi^2}{6}\sum_{r\in\cA}k_r(a+r\cdot y).
\]
The equality follows by integrating on each unimodular triangle. The translation leaves~$\mathcal V_{\rm trop}$ unchanged. There is also freedom in the signs. Multiplying the coefficient signs by~$(-1)^{a'+r\cdot y'}$ with~$a'\in\Z$, $y'\in\Z^2$ leaves~$\epsilon(\beta)$ unchanged by the relations defining~$L$.

\section{Harnack curves and their affine intercepts}\label{sec:harnack}

We first work with the logarithms~$c_r$ of coefficient magnitudes. Write
\[
 a_r^{\,f}=(-1)^{r_1r_2}\e^{c_r},\qquad
 f_c(Z)=\sum_{r\in\cA}a_r^{\,f}Z^r,\qquad Z^r=Z_1^{r_1}Z_2^{r_2}.
\]
The superscript distinguishes these signed coefficients from atomic masses.
The amoeba~$\mathscr A_c$ is the image of the zero set in~$(\C^*)^2$ by
$\operatorname{Log} Z=(\log|Z_1|,\log|Z_2|)$. Its Ronkin function is
\begin{equation}
 N_c(x)=\frac{1}{(2\pi)^2}\int_{[0,2\pi]^2}
       \log|f_c(\e^{x+\ii\theta})|\,\dd\theta .
 \label{eq:ronkingeneral}
\end{equation}

\subsection{A uniform chamber}
A smooth simple Harnack curve here means a smooth real curve in the toric surface of~$\Delta$, meeting the boundary transversally in real points, with~$g+1$ real components. One component meets the toric divisors in disjoint arcs in their cyclic order, all intersections with each divisor lying on its arc. See~\cite[Definition 2.1]{O}. The smooth projective model has genus~$g$ by the lattice genus formula, equivalently by adjunction on a smooth toric refinement. Indeed the curve has self-intersection~$2|\Delta|$ and meets the anticanonical boundary in~$b_\partial$ points, so~$2g-2=2|\Delta|-b_\partial$ by Pick's formula. Here and below~$|\Delta|$ is ordinary Euclidean area.

\begin{lemma}\label{lem:chamber}
For all~$c$ with~$\delta(c)$ sufficiently large, the curve of~$f_c$ is smooth simple Harnack. If~$\delta(c)<\infty$, for each~$p\in\cA$ there is a torus on which its term dominates the sum of the moduli of the other terms by a factor at least~$C^{-1}\exp(\delta(c)/C)$, with~$C$ depending only on the triangulation. For the single triangle the dominance factor can be taken arbitrarily large.
\end{lemma}
\begin{proof}
Put~$n=|\cA|$. At~$x$ let~$S$ consist of indices for which~$c_r+r\cdot x$ is within~$M$ of the maximum~$T_c(x)$. Choose a triangle~$\tau$ containing the barycentre of~$S$. The value at the barycentre of~$L_{\tau,c}+(\,\cdot\,)\cdot x$ is at most~$T_c(x)$. If~$S$ has even one point outside~$\tau$, its average height after adding the linear function is therefore at most~$T_c(x)-\delta(c)/n$. Thus~$S\subset\tau$ if~$\delta(c)>nM$.

At a singular zero the vector sum of the monomial values times~$(r,1)$ vanishes. Normalize by the largest modulus. The contribution of the terms outside~$S$ has norm at most~$C_1\e^{-M}$. Inside~$S$ the vectors are independent, and at least one coefficient has modulus one. Taking~$M$ sufficiently large excludes cancellation, uniformly since there are finitely many subsets. For a side polynomial take~$x$ far out along the outward normal, with any fixed tangential coordinate. Its near-maximal exponents are contained in an elementary boundary segment by the same argument. This excludes multiple roots on the side. Nonzero vertex coefficients keep the curve off the torus fixed points of the surface.

On a fixed ray~$\lambda c^*$ with~$\delta(c^*)>0$, the sign distribution above gives a Harnack curve for large~$\lambda$ by combinatorial patchworking~\cite[\S2.4]{O}, with the lower heights there equal to~$-c^*$. The smoothness and transversality just proved hold on a connected convex region. Along any segment there the compact real curves form a smooth proper family with transverse marked boundary intersections. Lifting the parameter vector field tangent to these marked sections and integrating on the compact family preserves the real components and the order of the markings. This extends the assertion from the ray to the whole region.

For the dominance assertion, let~$v_\tau(c)$ be the unique point where the three terms of~$\tau$ have the same logarithmic modulus. The other terms there are lower by~$d_{\tau s}(c)$.

Lower the single height~$c_p$ by~$\delta(c)/C_2$, keeping all other heights fixed. Choose~$C_2$ larger than twice the maximum absolute coefficient in the finitely many linear forms~$d_{\tau s}$. All inequalities are still strict. Take a vertex~$v_\tau$ for the modified heights, with~$\tau$ incident to~$p$. Restoring~$c_p$ at this point makes its term exceed each other term by a factor at least~$\exp(\delta(c)/C_2)$. For one triangle we can lower the height by any amount.
\end{proof}

\subsection{The intercept map}\label{sec:intercepts}
Write~$N=N_c$. We recall precisely the Harnack facts we use.
The Ronkin function is finite and convex. On a complementary component of~$\mathscr A_c$ it is affine, with slope the pair of winding numbers on the coordinate circles. The components are convex and the slopes are distinct lattice points of~$\Delta$~\cite[\S2.3]{O}. By Lemma~\ref{lem:chamber} each~$p\in\cA$ occurs, since the dominating term gives the winding numbers by homotopy. Denote that component by~$\Omega_p(c)$ and its intercept by~$m_p(c)$, so
\[
 N_c(x)=p\cdot x+m_p(c)\qquad (x\in\Omega_p(c)).
\]
By~\cite[Theorem 1, Lemma 1, Corollaries 2 and 3, \S\S4--5]{MR},
\begin{equation}
 |\mathscr A_c|=\pi^2|\Delta|,
 \qquad \operatorname{MA}(N_c)=\pi^{-2}\mathbf1_{\mathscr A_c}\,\dd x .
 \label{eq:maximal}
\end{equation}
The Monge--Amp\`ere measure of a convex function assigns to a Borel set the area of the union of its subdifferentials there. For any finite convex function~$f$, $\partial f(x)=\{p:f(y)\ge f(x)+p\cdot(y-x)\ \text{for all }y\}$. We use~$\operatorname{MA}$ in this real sense. The second equality in~\eqref{eq:maximal} also follows by comparing the lower bound of~\cite[Corollary 2]{MR} with the total mass.

The smooth curve modulo conjugation maps homeomorphically by~$\operatorname{Log}$ to the amoeba, with the real locus mapping onto its boundary~\cite[Lemma 5 and Corollary 3]{MR}. Consequently each finite boundary point has a unique preimage, which is real. Locally the real locus maps to a smooth embedded arc, since the logarithm of the absolute value is a diffeomorphism on each real orthant. These arcs separate the interior of the amoeba from its complement. In particular the boundary has area zero and the amoeba is the closure of its interior.

In particular~$\Omega_p(c)$ is the interior of the contact set of~$N_c$ with the plane~$x\mapsto p\cdot x+m_p(c)$. Indeed the contact set is convex and contains~$\Omega_p(c)$. Its interior cannot intersect the amoeba, since it would then contain an open piece of the amoeba, contradicting~\eqref{eq:maximal} on a region of affinity. Connectedness gives the assertion.

\begin{lemma}\label{lem:intercepts}
For~$\delta(c)$ sufficiently large, the intercepts are given by the absolutely convergent series
\begin{equation}
 \begin{split}
 m_p(c)&=c_p+G_p(c),\\
 G_p(c)&=
 \sum_{\substack{\ell\in L,\ \ell_p<0\\\ell_s\ge0\ (s\ne p)}}
 \frac{(-1)^{-\ell_p-1}(-\ell_p-1)!}{\prod_{s\ne p}\ell_s!}
 \,\epsilon(\ell)\,\e^{\ell\cdot c}.
 \end{split}
 \label{eq:flatgeneral}
\end{equation}
Here~$\epsilon(\ell)$ denotes the sign of the class with relation~$\ell$. The function~$G$ and its derivatives of any fixed order are~$O(\e^{-\delta(c)})$. For every sufficiently deep~$m$ there is a unique sufficiently deep~$c$ with~$m=m(c)$, and it depends real analytically on~$m$.
\end{lemma}
\begin{proof}
On a dominating torus divide~$f_c$ by the term at~$p$ and write the quotient as~$1+V$. In the expansion of~$\log(1+V)$ the real part of the constant Laurent coefficient gives the intercept correction. In degree~$n>0$ the multiplicities~$\ell_s$ off~$p$ satisfy~$\sum_{s\ne p}\ell_s=n$ and~$\sum_{s\ne p}\ell_s s=np$. With~$\ell_p=-n$ the multinomial expansion gives~\eqref{eq:flatgeneral}. In particular the intercept at an extreme point is the log coefficient magnitude.

Fix~$\tau$ containing~$p$. In~\eqref{eq:flatgeneral} each~$\ell$ belongs to~$L_\tau^+$. For~$N_\tau(\ell)=\sum_{s\notin\tau}\ell_s$ one has
\[
 \ell\cdot c\le-N_\tau(\ell)\delta(c),\qquad
 \|\ell\|_1\le C_3 N_\tau(\ell)
\]
by~\eqref{eq:monoids}. There are only polynomially many terms at fixed~$N_\tau$, and the factorial quotient is bounded by~$|\cA|^{-\ell_p}$. This proves the estimates including derivatives, by normal convergence on the corresponding complex tube. For~$\delta(m)$ sufficiently large the map~$c\mapsto m-G(c)$ is a contraction of the closed unit ball about~$m$ in the maximum norm into itself. Every solution with~$\delta(c)$ sufficiently large lies in this ball. The analytic inverse function theorem completes the proof.
\end{proof}

In particular, for any relation~$\ell$ the signed variable in flat coordinates is obtained by multiplying~$\epsilon(\ell)\exp(\ell\cdot c)$ by~$\exp(\ell\cdot G)$. This includes contributions from lattice points in the relative interiors of sides.

\subsection{Continuity at the real boundary}\label{sec:motiongeneral}
We record a local fact that permits differentiation over unbounded regions in Section~\ref{sec:lap}. Let~$x_0\in\partial\Omega_p(c^0)$ and write the real preimage as~$(s_1\e^{x_{0,1}},s_2\e^{x_{0,2}})$ with~$s_j=\pm1$. In a neighbourhood of~$(x_0,c^0)$ one has, up to the boundary,
\begin{equation}
 \mathbf1_{\Omega_p(c)}(x)=
 \mathbf1_{\{F(x,c)>0\}},\qquad
 F(x,c)=s_0\sum_{r\in\cA}a_r^{\,f}s_1^{r_1}s_2^{r_2}\e^{r\cdot x},
 \label{eq:realboundary}
\end{equation}
for one fixed sign~$s_0$. Here~$\nabla_x F\ne0$ on the zero set after shrinking the neighbourhood.

Indeed all nearby real preimages at nearby parameters are in the same orthant by compactness over a compact logarithmic box and uniqueness at~$x_0$. The real implicit function theorem therefore gives the entire nearby boundary as one moving graph. On the complementary side take a test torus staying zero-free. Its winding numbers are locally constant. On the amoeba side choose a regular value of the log map there, possible by Sard's theorem. A transverse zero persists under perturbation. These two tests fix the sides of the graph. Away from the boundary, zero-free tori persist, and an interior point stays interior since nearby boundaries would otherwise limit to a real preimage there. For the last assertion one may take a small connected ball disjoint from all nearby boundaries and containing a regular test value.

It follows that the amoeba indicators and all the complementary indicators converge almost everywhere as~$c\to c^0$. By~\eqref{eq:maximal} the amoeba indicators also converge in~$L^1$: the intersection with the fixed amoeba has area tending to its full area by dominated convergence. When~$p\in I$ the components~$\Omega_p$ remain bounded uniformly on compact parameter neighbourhoods, since they lie in
\[
 P_p(m)=\{x:p\cdot x+m_p=T_m(x)\}.
\]
Indeed~$N_c\ge T_m$ by convexity, and the linear growth of the support function relative to an interior slope is strictly positive in every direction.

\section{The optimal plan and its first variation}\label{sec:plangeneral}

We keep the relation~$m=m(c)$ from Lemma~\ref{lem:intercepts} and write~$\Omega_p=\Omega_p(c)$. All sets and gradients used to define densities may be changed on null sets.

\subsection{A calibration by convex duality}\label{sec:calibration}
The convex conjugate~$N^*(p)=\sup_x(p\cdot x-N(x))$ is bounded on~$\Delta$. In fact
\[
 T_m(x)\le N(x)\le \log|\cA|+\max_r(c_r+r\cdot x),
 \qquad N^*(r)=-m_r\quad(r\in\cA).
\]
The lower bound on~$N$ gives the upper bound on~$N^*$, and testing~$x=0$ gives the other bound. All subgradients of~$N$ belong to~$\Delta$, by the upper growth estimate along rays. Outside~$\mathscr A_c$ the equality~$N=T_m$ holds. Thus~$N-T_m$ is integrable, since it is bounded and the amoeba has finite area. Also~$T_m-H_\eta$ has bounded support by the strict interior condition on the other slopes.

\begin{lemma}\label{lem:push}
One has
\[
 (\nabla N)_*(\mathbf1_{\mathscr A_c}\,\dd x)=\pi^2\mathbf1_\Delta\,\dd p .
\]
\end{lemma}
\begin{proof}
For~$p\in\operatorname{int}\Delta$ the minimum of~$N(x)-p\cdot x$ is attained by coercivity, and for almost every such~$p$ its unique minimizer is~$\nabla N^*(p)$ by differentiability almost everywhere. Thus~$(\nabla N^*)_*(\mathbf1_\Delta\,\dd p)=\operatorname{MA}(N)$ by the definition of that measure. By~\eqref{eq:maximal} this image gives zero mass to the nondifferentiability set of~$N$. The two gradient maps are inverse on the resulting sets of full measure by subgradient duality. This gives the assertion.
\end{proof}

\begin{proof}[Proof of the optimality assertion of Theorem~\ref{thm:plans}]
Put~$U=\mathscr A_c\cup\bigcup_{p\in I}\Omega_p$ and~$A_p=|\Omega_p|$ for~$p\in I$. The plan on the graph of~$\nabla N$ over~$U$ has first marginal~$\mathbf1_U\,\dd x$ and second marginal~$\nu_A$ by Lemma~\ref{lem:push}. For any admissible plan the pointwise inequality
\[
 H_\eta(x)-x\cdot p\ \ge\ -(N(x)-H_\eta(x))-N^*(p)
\]
can be integrated using~$N-H_\eta\ge0$ and domination by~$\dd x$. Rearranging and optimizing yields
\begin{equation}
 \F(m)\le\int_{\R^2}(N-H_\eta)\,\dd x+
 \pi^2\int_\Delta N^*(p)\,\dd p .
 \label{eq:dualplan}
\end{equation}
On the proposed graph equality holds in Fenchel's inequality. On the unused set~$N=H_\eta$, so~\eqref{eq:dualplan} is an equality at finite cost.

We also record uniqueness. Equality requires the source density to be one wherever~$N>H_\eta$, and the plan to lie on the gradient graph since the source is absolutely continuous. On each~$\Omega_p$, $p\in I$, equality with~$H_\eta$ is impossible because the gradient is interior. Points of the amoeba at which~$N=H_\eta$ and~$N$ is differentiable have gradient in~$B$, hence form a null set by Lemma~\ref{lem:push}. Off~$U$ all gradients belong to~$B$, which has zero target mass. This proves uniqueness of the plan. For fixed masses the infimum, if finite, is attained as well. Indeed the cost is bounded below by~$\min_{r\in B}m_r$, and on any compact subpolygon of the interior it grows at least as~$\rho|x|+\min_{r\in B}m_r$ for some~$\rho>0$. The omitted target mass can be made arbitrarily small. These estimates give tightness of a minimizing sequence. Weak limits preserve the marginal inequality by testing against nonnegative continuous functions of compact support, and lower semicontinuity gives attainment. This also proves uniqueness of the maximizing masses.
\end{proof}

\subsection{Variations of boundary as well as interior heights}
Write~$S_p=\{x:H_\eta(x)=p\cdot x+m_p\}$ for~$p\in B$. Let
\[
 \mathcal D_p(m)=\int_{\R^2}
     \big(\mathbf1_{\Omega_p}-\mathbf1_{P_p(m)}\big)\,\dd x
   =-|\mathscr A_c\cap P_p(m)|,\qquad p\in\cA .
\]
This is an integral of a difference even when both sets have infinite area. The equality follows because each complementary region is in its own cell and ties of affine functions are null. In particular
\[
 \mathcal D_p\le0,\qquad
 \sum_{p\in\cA}\mathcal D_p=-\pi^2|\Delta|.
\]
The functions~$\mathcal D_p$ are continuous by the~$L^1$ statement in Section~\ref{sec:motiongeneral} and pointwise convergence of cell indicators off the ties.

\begin{proof}[Proof of the variation assertion of Theorem~\ref{thm:plans}]
Regard each admissible pair of masses and plan as defining a payoff
$\sum_{p\in I}m_pa_p+\int(x\cdot q-H_\eta(x))\,\dd\gamma(x,q)$.
Its dependence on the parameters is finite up to the fixed value of its cost at a reference point, since the change of~$H_\eta$ is bounded by the norm of the increment. For an increment~$v$ of all heights, use the maximizer at~$m$ for a lower bound on~$\F(m+v)-\F(m)$ and the maximizer at~$m+v$ for an upper bound. Write~$v_B$ for the restriction to~$B$. Both bounds take the form
\[
 \sum_{p\in I}v_p A_p-\int_U(H_{\eta+v_B}-H_\eta)\,\dd x
\]
with the masses and source set evaluated at the corresponding parameter. These masses and source indicators are continuous in~$\R^I$ and~$L^1$, respectively, by Section~\ref{sec:motiongeneral}. The two bounds differ by~$o(\|v\|)$. Off the ties the maximum in~$H_\eta$ is locally a fixed term. Dominated convergence on the fixed set of finite area gives
\[
 \partial_{m_p}\F=
 \begin{cases}
 |\Omega_p|,&p\in I,\\
 -|S_p\cap U|,&p\in B.
 \end{cases}
\]
Differentiating~$\mathcal V_{\rm trop}$ under the integral on a common bounded support gives~$|P_p|$ for~$p\in I$ and~$-|S_p\setminus P_p|$ for~$p\in B$. In the latter case~$P_p\subset S_p$, and~$S_p\setminus U=\Omega_p$ up to ties. Subtraction proves
\begin{equation}
 \partial_{m_p}\big(\F-\mathcal V_{\rm trop}\big)=\mathcal D_p
 \qquad(p\in\cA).
 \label{eq:difference}
\end{equation}
The cell integrals for the derivatives of~$\mathcal V_{\rm trop}$ vary continuously by the same bounded support argument. Thus both functions are continuously differentiable.
\end{proof}

The first term~$\mathcal V_{\rm trop}$ is piecewise homogeneous cubic. To see this, subdivide each bounded interior cell by the cells of~$H_\eta$. On each part the integrand is affine in~$(x,m)$ and all vertices are linear in~$m$ for fixed incidence data. Triangulating these parts and using the affine vertex rule for integration proves the assertion. The subdivision induced by the boundary maximum can change inside a single chamber of~$\cT$. Formula~\eqref{eq:difference} does not require a choice of such a finer chamber.

\subsection{Recovering the mirror equation}
The support in the following statement is the closed support of a measure. We require exact data, with no assertion about stability under measurement error.

\begin{prop}\label{prop:arc}
Let~$\mu$ be the first marginal of the maximizing plan. The set~$\partial\operatorname{supp}\mu$ contains a smooth open arc. On any such arc~$J$ the real vector space
\[
 \left\{(b_r)_{r\in\cA}:\ \sum_{r\in\cA} b_r\e^{r\cdot x}=0
                         \text{ for every }x\in J\right\}
\]
is one-dimensional. For every nonzero vector in this space~$|b_r|=C\e^{c_r}$ with~$C>0$ independent of~$r$.
\end{prop}
\begin{proof}
The source support is~$\overline U$. The exterior complementary components are nonempty, and every finite point of their boundaries separates one of them from an open part of the amoeba by~\eqref{eq:realboundary}. Thus the boundary of the support consists of such real arcs. Along a connected arc the signs of the real preimage are constant. Replacing the two variables of~$f_c$ by their products with those signs gives a polynomial vanishing at~$\e^x$ on~$J$.

By~\cite[Lemma 3 and Theorem 1]{MR} the Laurent polynomial is irreducible over~$\C$. Any second nonzero polynomial supported in~$\Delta$ and vanishing on the arc shares that factor, since distinct irreducible curves have finite intersection in the torus. The Newton polygon of a product is the Minkowski sum of the Newton polygons of its factors, as is seen by maximizing in a generic direction. A translate of a bounded full-dimensional polygon can be contained in itself only for the zero translation. Thus the quotient is a constant. This proves the assertion also over~$\R$.
\end{proof}

Consequently~$|\cA|-1$ suitably chosen sample points on the arc suffice, since the row vectors~$(\e^{r\cdot x})_{r\in\cA}$ span a space of that dimension. Taking absolute values in a null vector and restoring the prescribed signs determines~$f_c$ up to a scalar. This proves the reconstruction at a single value of the heights in Theorem~\ref{thm:higher}.

\section{Laplace integrals of complementary regions}\label{sec:lap}

The derivative in~\eqref{eq:difference} subtracts a polyhedral area from a complementary area. To compute it we first take the same exponential weight on both sets. This makes the two integrals separately finite and distinguishes the contributions from different triangles.

Our proof uses the method of separating vertices by their exponential rates in Fang, Liu, Yu and Zong~\cite[\S5.7, (34) and Proposition 5.7]{FLYZ}. They compute oscillatory integrals on mirror cycles of toric divisors. Here the domains are specified by the real transport problem. We derive the equations for these domains and determine the coefficients directly. In particular we will not need to identify the lifted real boundary with a prescribed integral cycle.

\subsection{Convergence and the real differential equations}
For~$p\in\cA$ let
\[
 C_p=\{y:(r-p)\cdot y\le0\ \text{for all }r\in\cA\},\qquad
 U_p=\{\xi\in\R^2:\xi\cdot y>0\ \text{for }0\ne y\in C_p\}.
\]
The first cone is the recession cone of~$P_p(m)$. It contains no line since~$\Delta$ has dimension two. Thus~$U_p$ is open and nonempty, and equals~$\R^2$ for an interior point. For~$\operatorname{Re}u\in U_p$ define
\[
 \mathscr M_p(u;c)=\int_{\Omega_p(c)}\e^{-u\cdot x}\,\dd x,\qquad
 \mathscr P_p(u;m)=\int_{P_p(m)}\e^{-u\cdot x}\,\dd x.
\]
These integrals are absolutely convergent, holomorphic in~$u$, and continuous in the heights. Indeed, along any unbounded sequence in the cells with heights in a compact set, any limit of~$x/|x|$ belongs to~$C_p$. Thus on these cells the exponential has an integrable majorant locally uniform in the parameters. Use also Section~\ref{sec:motiongeneral}. For a fixed~$\xi\in U_p$,
\begin{equation}
 \lim_{\lambda\downarrow0}
 \big(\mathscr M_p(\lambda\xi;c)-\mathscr P_p(\lambda\xi;m)\big)
 =\mathcal D_p(m),\qquad m=m(c).
 \label{eq:finitepart}
\end{equation}
In fact~$\xi\cdot x$ is bounded below on the cell, and~$P_p\setminus\Omega_p$ has finite area. This proof uses a separate convergence cone for each~$p$.

To compare with the mirror integrals in~\cite[Definition 5.1, Proposition 5.2]{FLYZ}, for~$u_1\ne0$ Stokes' formula gives
\begin{equation}
 \mathscr M_p(u;c)=
 -\int_{\partial\Omega_p(c)} \e^{-u\cdot x}x_2\,
        \dd\big(x_1+(u_2/u_1)x_2\big)
 \label{eq:stokes}
\end{equation}
with positive boundary orientation. Indeed the exterior derivative of the integrand is~$-\e^{-u\cdot x}\dd x_1\wedge\dd x_2$. The boundary term on a circle of radius~$R$ tends to zero by exponential decay. The length of the boundary of a convex set inside the disk is at most~$2\pi R$, by inclusion and the perimeter formula for convex bodies applied to the intersection with the disk. Thus the original boundary integral converges as well. Equation~\eqref{eq:stokes} concerns real logarithms. Complex logarithms on a lift require choices of phase.

For the next lemma write~$A_r=a_r^{\,f}$, $\partial_r=\partial/\partial A_r$ on this open real orthant, and~$\theta_r=A_r\partial_r=\partial/\partial c_r$. For a multi-index~$\nu$ set~$\partial^\nu=\prod_r\partial_r^{\nu_r}$. Use~$\ell^\pm_r=\max(\pm\ell_r,0)$.
\begin{lemma}\label{lem:boxreal}
As a distribution in the coefficients, $M=\mathscr M_p(u;c)$ satisfies the Gel'fand--Kapranov--Zelevinsky equations
\begin{equation}
 (\partial^{\ell^+}-\partial^{\ell^-})M=0\quad(\ell\in L),
 \qquad \sum_r (r,1)\theta_r M=(u,0)M.
 \label{eq:gkz}
\end{equation}
\end{lemma}
\begin{proof}
The Euler equations follow by adding a constant or a linear function~$r\cdot y$ to the heights. In the latter case the region translates by~$-y$, giving the multiplier~$\e^{u\cdot y}$.

First multiply the integrand by a compactly supported smooth function of~$x$ alone. Consider the indicator as a distribution jointly in~$x$ and~$A$. It is locally constant away from the moving boundary. Near that boundary the defining function~$F$ in~\eqref{eq:realboundary} is linear in~$A$ and a submersion in~$x$. For~$|\nu|=\sum_r\nu_r=k>0$ the derivative of the indicator is
\[
 \delta_0^{(k-1)}(F)\,s_0^k
 \prod_{j=1}^2 (s_j\e^{x_j})^{\sum_r r_j\nu_r},
\]
where~$\delta_0$ is the one-dimensional Dirac distribution. This follows by smoothing the step function and using~$F$ as one coordinate before passing to the limit. The two derivatives in the box have equal order and equal summed exponents. The local identities therefore agree on overlaps, even if different boundary arcs use different orthants. For~$\ell=0$ the identity is tautological.

Integrating the joint distribution with the cutoff and exponential preserves the box equations. Let the cutoffs tend to one, bounded by one. The majorant above gives convergence locally in~$L^1$ of the coefficient variables, hence in distributions. No derivative of a truncating boundary at infinity is needed.
\end{proof}

\subsection{The rank on the real chamber}
We include a rank argument to apply~\eqref{eq:gkz} directly to the preceding distributions. For the equivariant system in complex mirror coordinates see~\cite[Lemma 3.7]{FLYZ}. Let~$F_2=|\cT|=2|\Delta|$ be the number of triangles.

\begin{lemma}\label{lem:realrank}
For fixed~$u$ all distribution solutions of~\eqref{eq:gkz} on a sufficiently deep chamber are smooth. The space of such complex-valued solutions has dimension at most~$F_2$. The depth threshold can be chosen independently of~$u$.
\end{lemma}
\begin{proof}
We first work with highest derivatives in the logarithms~$c_r$, replacing~$\theta_r$ by an indeterminate~$X_r$. In addition to the Euler symbols~$\sum_r(r,1)X_r$ we obtain, in a limit, every squarefree monomial whose indices do not form a face of the triangulation. To see this take such a subset~$S$, choose a triangle~$\tau$ containing its barycentre and write
\[
 \sum_{r\in S}(r,1)=\sum_{i\in\tau}n_i(i,1).
\]
The~$n_i$ are nonnegative integers by unimodularity. The equality gives a box equation even if its sides have common derivatives, by differentiating the equation with common factors removed. Multiply by~$\prod_{r\in S} A_r$ and use
$A_r^k\partial_r^k=\prod_{j=0}^{k-1}(\theta_r-j)$. The symbol is
\[
 \prod_{r\in S}X_r-\frac{\prod_{r\in S} A_r}
  {\prod_{i\in\tau}A_i^{n_i}}\prod_{i\in\tau}X_i^{n_i}.
\]
The modulus of the quotient is~$\exp(-\sum_{s\in S\setminus\tau}d_{\tau s}(c))\le\e^{-\delta(c)}$.
Only degrees at most three will be needed.

Let~$n=|\cA|$ and let~$e$ count all edges of the triangulation. In the graded quotient by the limiting symbols the dimensions in degrees zero and one are~$1$ and~$n-3$. Any monomial with a repeated variable whose support is a face reduces to a sum of monomials with larger support. Indeed multiply a linear combination of the Euler forms by the monomial with one repeated factor removed, choosing the linear form on the lifted lattice equal to one at that vertex and zero at the other vertices of the support. The lifts of a face are independent. It follows that degree two is spanned by edges and degree three by triangles.

For degree two, at each vertex~$p$ the two relations
\[
 \sum_{r:\,pr\text{ an edge}}(r-p)X_pX_r=0
\]
hold. The matrix of these~$2n$ scalar relations has rank~$2n-3$. A row dependence is a family of vectors~$v_p\in\C^2$ satisfying~$(v_p-v_r)\cdot(p-r)=0$ on every edge. On a single triangle these are precisely the restrictions of~$v(x)=a+Bx$ with~$B$ skew-symmetric: the symmetric part of its affine interpolant vanishes on three distinct edge directions. Such a field is fixed by its values at two distinct points, so propagation across edges gives a single field on the entire triangulation. This proves the rank statement. Hence the degree-two dimension is at most~$e-2n+3=g$, using Euler's formula~$n-e+F_2=1$ and~$F_2=2g+b_\partial-2$.

In degree three multiply the Euler forms by the two variables of an edge, using a linear function vanishing on both lifted vertices. Only incident triangles survive, with nonzero coefficients for their opposite vertices. Boundary triangles vanish first and then all triangles vanish by connectedness across edges. This proves that the degree-three quotient is zero.

Choose spanning monomials in degrees zero to two complementary to these limiting relations. For each degree through three the relations used are rows of a finite matrix obtained by multiplying symbols by monomials. Its required nonzero minors persist for sufficiently large~$\delta(c)$. At the operator level take the corresponding derivatives of the equations. Derivatives falling on coefficients lower the order. Solving from smaller orders to larger ones expresses every derivative through order three as a smooth linear combination of the selected derivatives, with the same minors in the denominators. This argument applies to distributions. The vector~$J$ of selected derivatives therefore satisfies
\[
 \theta_r J=B_r(c,u)J
\]
with smooth matrices, and has length at most~$1+n-3+g=F_2$.

For clarity, on a small rectangle solve the ordinary matrix equation in the first variable with initial matrix the identity. Multiplying~$J$ by the inverse fundamental matrix gives a distribution independent of that variable. In the remaining equations for this distribution average the new smooth coefficient matrices against a smooth function of the first variable of integral one. The result is a system of the same kind in one fewer variable. Induction proves smoothness. Uniqueness along paths in the connected chamber bounds the dimension by the length of~$J$.
\end{proof}

\subsection{Solutions indexed by triangles}
For each~$\tau\in\cT$, define the vector~$w^\tau=w^\tau(u)$ supported on~$\tau$ by
\begin{equation}
 \sum_{r\in\tau}w_r^\tau(r,1)=(u,0).
 \label{eq:weight}
\end{equation}
Thus~$w^\tau\cdot c=-u\cdot v_\tau(c)$. In this section take~$u$ in a ball about zero so small that~$|w_r^\tau|<1/2$ for all indices. Set
\begin{equation}
 \Psi_\tau(u;c)=
 \e^{w^\tau\cdot c}
 \sum_{\ell\in L_\tau^+}\epsilon(\ell)\e^{\ell\cdot c}
 \prod_{r\in\cA}
 \frac{\Gamma(1+w_r^\tau)}{\Gamma(1+w_r^\tau+\ell_r)}.
 \label{eq:gamma}
\end{equation}
Reciprocal Gamma functions at their zeros are interpreted by continuity.

\begin{lemma}\label{lem:gammabasis}
For generic real~$u$ near zero the functions in~\eqref{eq:gamma} form a basis of the solutions of~\eqref{eq:gkz} on a sufficiently deep chamber. The series after removal of the exponential prefactor are holomorphic in~$u$ on the ball, and are~$1+O(\e^{-\delta(c)})$ there.
\end{lemma}
\begin{proof}
For~$|w|\le1/2$ and integer~$k>0$ the Gamma ratios with index~$k$ and~$-k$ are bounded respectively by~$2^k/k!$ and~$k!$ by the product formulas. In every relation the positive and negative parts sum to the same number~$l$. The factorial ratio is at most the multinomial bound~$|\cA|^l$. As in Lemma~\ref{lem:intercepts}, $l\le C_3 N_\tau(\ell)$ and the exponential decay dominates this bound, also after any fixed number of height derivatives.

The Euler equations follow termwise. We may extend the summation formally to all~$L$, since a negative entry off~$\tau$ gives zero. Applying~$\partial^\nu$ replaces the exponent~$w^\tau+\ell$ by~$w^\tau+\ell-\nu$ and subtracts~$\nu_r$ in the denominator Gamma arguments. It also changes the sign to~$\prod_r(-1)^{r_1r_2(\ell_r-\nu_r)}$ because we differentiate with respect to signed coefficients. This rule holds at zeros of the reciprocal Gamma function by the Gamma recursion. For~$\nu=\ell_0^\pm$ the two shifted index sets coincide by reindexing by~$\ell_0\in L$. This proves the boxes.

Fix a strictly inducing height~$c^*$ and put~$v_\tau^*=v_\tau(c^*)$. The points~$v_\tau^*$ are distinct, since at each one precisely the terms of~$\tau$ are maximal. Excluding finitely many real lines in~$u$ makes the rates~$-u\cdot v_\tau^*$ distinct. Along~$c=\lambda c^*$ as~$\lambda\to\infty$ the corresponding leading exponentials prove linear independence, by successively taking the largest rate. Lemma~\ref{lem:realrank} completes the proof.
\end{proof}

\subsection{The connection coefficients}
\begin{prop}\label{prop:laplace}
Fix~$p\in\cA$. For~$\delta(c)$ sufficiently large and~$u$ sufficiently small with~$\operatorname{Re}u\in U_p$, away from the displayed poles,
\begin{equation}
 \mathscr M_p(u;c)=
 \sum_{\tau=\{p,i,j\}\ni p}
 \frac{\Gamma(1-w_i^\tau)\Gamma(1-w_j^\tau)}
      {w_i^\tau w_j^\tau\,\Gamma(1-w_i^\tau-w_j^\tau)}
 \,\Psi_\tau(u;c).
 \label{eq:laplace}
\end{equation}
The sum is over triangles of~$\cT$, each taken once. The right side has removable singularities inside the stated domain of convergence of the left side.
\end{prop}
\begin{proof}
By Lemmas~\ref{lem:boxreal}--\ref{lem:gammabasis}, for generic real~$u\in U_p$ the expansion has the form~$\mathscr M_p=\sum_\tau a_\tau(u)\Psi_\tau$. The coefficients are meromorphic on the intersection of the ball with~$\operatorname{Re}u\in U_p$. Indeed fix one generic real parameter and choose~$F_2$ heights deep enough that the matrix of the values of the basis is invertible there. Such a choice exists by independence as functions. Cramer's rule defines meromorphic coefficients, and gives the expansion for all generic real parameters where the determinant is nonzero. For each fixed height the identity after multiplication by this determinant extends holomorphically from a real open set. The tube intersected with the ball is convex. In particular the same meromorphic coefficients work in the distinct real sectors used below.

\paragraph{Excluding the other triangles.}
Use the ray of Lemma~\ref{lem:gammabasis}. Write~$P=P_p(c^*)$ and let~$h_p(u)=\max_{y\in P}(-u\cdot y)$ for real~$u\in U_p$. The vertices of~$P$ are exactly the~$v_\tau^*$ with~$p\in\tau$. This follows from the upper triangulation since a vertex of the cell has three affinely independent maximizing terms. At~$c=\lambda c^*$ the corresponding vertices of~$P_p(m(c))$ are~$\lambda v_\tau^*+o(1)$ by Lemma~\ref{lem:intercepts}. For fixed real~$u\in U_p$,
\begin{equation}
 0\le \mathscr M_p(u;\lambda c^*)\le
 C(u)(1+\lambda)^2\e^{\lambda h_p(u)} .
 \label{eq:rates}
\end{equation}
To see the bound, write the cell as its bounded vertex hull plus~$C_p$. The part where~$-u\cdot x$ is within~$k+1$ of its maximum lies in a disk of radius~$O_u(1+\lambda+k)$ by strict positivity on the unit vectors of~$C_p$. Summing over integer strips of width one proves~\eqref{eq:rates}.

A vertex~$v_\rho^*$ from a triangle not containing~$p$ lies strictly outside~$P$. Strict separation gives a real~$u$ with~$-u\cdot v_\rho^*>h_p(u)$, initially possibly on the boundary of the dual cone. Perturb into~$U_p$ and rescale to be small. The inequality persists on an open set by the finite vertex description. At generic points there, every coefficient whose rate exceeds~$h_p(u)$ must vanish: otherwise the largest rate with nonzero coefficient contradicts~\eqref{eq:rates}. Meromorphic uniqueness now gives~$a_\rho=0$ identically.

\paragraph{Exposing one incident triangle.}
Let~$\tau=\{p,i,j\}$. Choose small generic real~$u$ with~$w_i^\tau<0$ and~$w_j^\tau<0$. Then
$u=w_i^\tau(i-p)+w_j^\tau(j-p)$ lies in~$U_p$, and~$-u\cdot x$ is uniquely maximized on~$P$ at~$v_\tau^*$. After translating by~$\lambda v_\tau^*$ use coordinates
\[
 y=x-\lambda v_\tau^*,\qquad
 X=\e^{(i-p)\cdot y},\qquad Y=\e^{(j-p)\cdot y}.
\]
The area element is~$\dd X\,\dd Y/(XY)$ by unimodularity. Since~$\Omega_p\subset P_p(m)$, both~$X,Y$ are at most~$\e^{o(1)}$ throughout the translated domain. After division by the term at~$p$ and a change of the two angular origins, the Laurent polynomial tends on each fixed torus to~$1+X\e^{\ii\theta}+Y\e^{\ii\phi}$. The other coefficients tend to zero with their angular derivatives.

The indicator of the translated component tends almost everywhere to~$\mathbf1_{\{X+Y<1\}}$. Indeed strict dominance gives order~$p$ there. If one of the other terms strictly dominates, the order is different. In the remaining open region the three lengths satisfy strict triangle inequalities, so there is a transverse angular zero which persists for large~$\lambda$. Only the equality lines are omitted. These tests also show almost everywhere convergence of the translated amoeba indicators to the trinomial amoeba.

Divide~$\mathscr M_p$ by~$\exp(-\lambda u\cdot v_\tau^*)$. The integrand in the new variables is dominated by the integrable function~$X^{-w_i^\tau-1}Y^{-w_j^\tau-1}$ on~$(0,2)^2$, extended by zero. The limit is
\[
 \int_{X+Y<1,\ X,Y>0}X^{-w_i^\tau-1}Y^{-w_j^\tau-1}\,\dd X\,\dd Y
 =\frac{\Gamma(-w_i^\tau)\Gamma(-w_j^\tau)}
        {\Gamma(1-w_i^\tau-w_j^\tau)}.
\]
By the strict inequalities of rates this is~$a_\tau(u)$. Meromorphic continuation from this open set gives~\eqref{eq:laplace}. Holomorphy of the integral proves the removability assertion.
\end{proof}

\begin{lemma}\label{lem:brion}
Under the same conditions, with~$m=m(c)$,
\begin{equation}
 \mathscr P_p(u;m)=
 \sum_{\tau=\{p,i,j\}\ni p}
 \frac{\exp(w^\tau(u)\cdot m)}{w_i^\tau(u)w_j^\tau(u)} .
 \label{eq:brion}
\end{equation}
\end{lemma}
\begin{proof}
For a convex polygon with no lines in its recession cone, the exponential integral is the sum over vertices~$v$ of
\[
 \e^{-u\cdot v}\frac{|\det(d_1,d_2)|}{(u\cdot d_1)(u\cdot d_2)}
\]
where~$d_1,d_2$ point along the two outgoing edges. To verify this for generic real~$u$, choose~$a$ with~$u\cdot a=1$ and integrate the divergence of~$-a\e^{-u\cdot x}$. An edge with outward unit normal~$n$ and outgoing direction~$d$ contributes at~$v$ the term~$-\e^{-u\cdot v}(a\cdot n)|d|/(u\cdot d)$ by the one-dimensional integral. At infinity the truncation terms vanish. Adding the two terms at~$v$ gives the displayed determinant by resolving~$a$ along the two outgoing vectors. At~$v_\tau(m)$ these vectors can be taken dual to~$p-i,p-j$. Their determinant has absolute value one and their pairings with~$u$ are~$-w_i^\tau,-w_j^\tau$. This gives~\eqref{eq:brion} and the complex formula follows by continuation.
\end{proof}

\section{Equivariant localization and the area series}\label{sec:loc}

For a lattice point~$p$ on the boundary, the divisor~$D_p$ is noncompact.
Moreover, a positive degree can have a nonproper space of stable maps.
We therefore start with localization for the full three-dimensional torus.
Two features of the calculation are important. The linear term of each
fixed-point series uses the \emph{equivariant} mirror map. Subtraction
of the polyhedral integral removes its exponential, including the scalar
part of that map. The remaining quadratic term has precisely the weights
of a divisor insertion. For boundary divisors we will use the existence of
the real area limit to prove independence of the two remaining equivariant
parameters.

\subsection{The localized invariants}

Write~$T=(\C^*)^3$ for the dense torus of~$\Xt$ and use the ray generators
$v_r=(r,1)$, $r\in\cA$. We evaluate characters on the complexified
cocharacter space~$\C^3$. The character~$(0,0,1)$ gives the weight of
the holomorphic volume form under pullback. Its kernel~$T'$ is the
Calabi--Yau torus, with parameter plane~$\{(\xi,0):\xi\in\C^2\}$.
Let~$D_r^T$ be the equivariant class of the invariant divisor~$D_r$,
with the lift given by its invariant section. For a triangle~$\tau\in\cT$
write~$x_\tau$ for its torus fixed point. Define linear functions
$a_r^\tau$ on~$\C^3$ by
\[
 a_r^\tau(v)=0\quad(r\notin\tau),\qquad
 \sum_{r\in\tau}a_r^\tau(v)v_r=v .
\]
In the smooth chart at~$x_\tau$ the coordinate functions are the
characters dual to the three generators. Consequently
\[
 D_r^T|_{x_\tau}=a_r^\tau,\qquad
 e_T(T_{x_\tau}\Xt)=\prod_{r\in\tau}a_r^\tau,\qquad
 a_r^\tau(\xi,0)=w_r^\tau(\xi).
\]
Here~$e_T$ denotes the equivariant Euler class. We use the localized
cohomology obtained from~$H_T^*(\Xt;\C)$ by passing to the fraction
field of~$H_T^*(\mathrm{pt};\C)$. Its pairing is
\begin{equation}
 (A,B)_T=\sum_{\tau\in\cT}
 \frac{A|_{x_\tau} B|_{x_\tau}}{\prod_{r\in\tau}a_r^\tau}.
 \label{eq:locpair}
\end{equation}
Restriction identifies this space with one copy of the field at each
fixed point, so the pairing is perfect \cite[\S2.8, (2.7)]{FLZ}.

In this section~$E$ denotes the integral points of the Mori cone in~$L$.
We use connected domains and set the contribution of an empty moduli
space to zero. For~$\beta\in E\setminus\{0\}$ and~$n\ge0$, let
$M_n=\overline{\mathcal M}_{0,n}(\Xt,\beta)$ be the stack of genus-zero
stable maps with~$n$ markings. Its fixed locus~$M_n^T$ is proper.
Indeed the nonconstant components of a fixed map cover compact invariant
curves, with branching allowed only over the fixed points. Contracted
components map to fixed points. There are finitely many choices of
degrees on the edges for fixed~$\beta$, by intersection with an ample
class, and the remaining moduli are proper moduli of stable curves up to
finite groups. This is the localization setting of
\cite[\S3.1]{FLZ} and \cite[\S2.2, arXiv p.~4]{CCIT}. With~$\iota\colon M_n^T\to M_n$
the inclusion, define the primary brackets by
\[
 \langle A_1,\ldots,A_n\rangle^T_{0,n,\beta}
 =\int_{[M_n^T]^{\rm vir}}
   \frac{\iota^*(\prod_{j=1}^n\operatorname{ev}_j^* A_j)}
        {e_T(N^{\rm vir})},
 \qquad
 N_{0,\beta}^T=\langle\,\rangle^T_{0,0,\beta}.
\]
The maps~$\operatorname{ev}_j$ evaluate at the markings. The fixed part of
the obstruction theory gives the virtual class in the integral, and the
moving part gives the virtual normal bundle~$N^{\rm vir}$.
The virtual dimension is~$n$, so~$N_{0,\beta}^T$ is a homogeneous rational
function of degree zero. If~$M_0$ is proper, localization gives the usual
virtual degree.

Define the class~$V_\beta$ in localized cohomology by
\[
 (V_\beta,A)_T=\langle A\rangle^T_{0,1,\beta}
 \qquad\text{for all localized classes } A.
\]
The equivariant divisor equation gives
\begin{equation}
 (V_\beta,D_p^T)_T=\ell_p(\beta) N_{0,\beta}^T .
 \label{eq:locdiv}
\end{equation}
Indeed the forgetful map~$\varpi\colon M_1\to M_0$ is the proper
universal curve. The virtual class pulls back under this map and the
evaluation pullback of~$D_p^T$ has fibre degree~$D_p\cdot\beta$.
Thus the divisor equation applies before integration on the base,
\[
 \varpi_*\big(\operatorname{ev}_1^*D_p^T\cap[M_1]^{\rm vir}\big)
   =\ell_p(\beta)[M_0]^{\rm vir}.
\]
This proper pushforward commutes with localization, giving the
equivariant equation used here \cite[\S\S3.1, 3.6 and 3.9.3]{FLZ}.
A change of lift by an equivariant parameter has fibre degree zero.
In particular~\eqref{eq:locdiv} does not require a compactly supported
lift of~$D_p$.

Our convention for~$N_{0,\beta}$ is the restriction of~$N_{0,\beta}^T$
to the parameter plane of~$T'$, as a rational function. We will prove
that this restriction exists at the generic point and belongs to~$\mathbb Q$.
This specifies the invariant for nonproper~$M_0$ without integrating a
zero-cycle on a nonproper space.

\subsection{Divisor lifts and the signed mirror coordinates}

Set~$b=\operatorname{rank}L$. Choose an integral basis
$H_1,\ldots,H_b$ of~$L^\vee$ in the interior of the nef cone. For~$b>0$
take a primitive lattice point in the interior, extend it to a lattice
basis and add large positive multiples of the first element to the
others. The case~$b=0$ uses the empty basis and has no positive degrees.
For each~$\tau$ the classes~$D_r$ with~$r\notin\tau$ form an integral
basis of~$L^\vee$. In fact projection of a relation to its entries off
$\tau$ is an isomorphism of lattices by unimodularity. In this basis
the coordinates of~$H_a$ are nonnegative by the description of the nef
cone as the intersection of the cones generated by the divisors off
each chart \cite[\S2.5]{FLZ}. This verifies the basis condition in
\cite[\S3.9.1, (3.15)]{FLZ}, without requiring the Mori cone to be
simplicial.

Write~$\gamma_1,\ldots,\gamma_b$ for the dual basis of~$L$ and set
$d_a(\beta)=H_a\cdot\beta$. The vector~$d(\beta)$ identifies~$E$ with
a submonoid of~$\N^b$. We use~$\ell_r(\beta)$ for the~$r$th entry of
the relation of any~$\beta\in L$, including the basis elements.
Choose~$\delta_r\in\{0,1\}$ congruent to~$r_1r_2$ modulo two and put
$C_r=c_r+\pi\ii\delta_r$. For any coefficient vector~$s$ put
$P^T(s)=\sum_{r\in\cA}s_rD_r^T$. Define complex coordinates~$z_a$ by
choosing the logarithms
\begin{equation}
 \log z_a=\sum_{r\in\cA}\ell_r(\gamma_a) C_r,\qquad
 Z^\beta:=z^{d(\beta)}
   =\eps(\beta)\exp\!\big(\ell(\beta)\cdot c\big).
 \label{eq:locz}
\end{equation}
Products of powers are denoted by multi-indices. The first equality
fixes a branch even when the monomial in the second equality is
negative.

Choose a reference triangle~$\tau_*$ and take the lifts~$H_a^T$
represented by the divisors off~$\tau_*$, so that they vanish at~$x_{\tau_*}$.
The ordinary class of~$P^T(C)$ pairs with~$\gamma_a$ by~$\log z_a$.
The difference between two equivariant lifts of this ordinary class is
a multiple of the unit with coefficient in~$H^2_T(\mathrm{pt};\C)$.
Explicitly, an affine function of~$r$ is the restriction of a linear
functional on the~$v_r$, and its combination of the~$D_r^T$ evaluates
to that same functional at every fixed point. Thus
\[
 P^T(C)=t_0\,1+\sum_{a=1}^b H_a^T\log z_a,\qquad
 t_0=P^T(C)|_{x_{\tau_*}} .
\]
This is an allowed scalar input for the equivariant mirror theorem.
Changing that input by~$\alpha$ multiplies the small~$I$-function by
$\exp(\alpha/\hbar)$, where~$\hbar$ is the loop variable.
The same change of the unit coordinate on the Gromov--Witten side
gives this factor by the string equation. In particular one may first
use zero scalar input and then multiply by the displayed exponential
with~$\alpha=t_0$.

\subsection{The first two coefficients}

For an integer~$n$ define the following rational functions, expanded
at~$\hbar=\infty$,
\[
 R_n(D,\hbar)=
 \begin{cases}
  \displaystyle\prod_{j=1}^{n}(D+j\hbar)^{-1}, & n\ge0,\\[4pt]
  \displaystyle\prod_{j=n+1}^{0}(D+j\hbar), & n<0 .
 \end{cases}
\]
With the notation of~\eqref{eq:locz} set
\begin{align}
 S(z,\hbar)
  &=\sum_{\beta\in E} Z^\beta
       \prod_{r\in\cA} R_{\ell_r(\beta)}(D_r^T,\hbar),
   \qquad
 I_T=\exp\!\big(P^T(C)/\hbar\big)S(z,\hbar).
 \label{eq:locI}
\end{align}
This is the equivariant small~$I$-function of
\cite[Definition 3.9]{FLZ}. To check the degrees, recall that the index
set there is a union over charts \cite[\S2.5]{FLZ}. Smoothness makes
the chart lattice equal to~$L$. In the chart~$\tau$ the inequalities
are~$\ell_r(\beta)\ge0$ for~$r\notin\tau$, and they imply nonnegative
pairing with every nef class. Conversely, for a degree outside the
union every chart misses at least one ray of negative charge.
The corresponding factor~$D_r^T$ vanishes there. This permits the sum
over~$E$ as in \cite[Remark 30]{CCIT}. In particular, after restriction
to~$x_\tau$ the only terms needed are the ones with nonnegative charges
off~$\tau$.

Since~$\sum_r\ell_r(\beta)=0$, powers of~$\hbar$ from the factors
$\hbar^{-\ell_r(\beta)}$ cancel. Each negative charge contributes at
least one further power of~$\hbar^{-1}$, and every nonzero degree has
such a charge. Write
\[
 S=1+\hbar^{-1}S_1+\hbar^{-2}S_2+O(\hbar^{-3}).
\]
If~$\ell_r=-n<0$ is the sole negative charge, the linear coefficient
of the product in~\eqref{eq:locI} is
\[
 D_r^T\frac{(-1)^{n-1}(n-1)!}{\prod_{s\ne r}\ell_s!}.
\]
By~\eqref{eq:flatgeneral} this gives~$S_1=P^T(G)$, where~$G=m-c$
on the real chamber. We use the same letter~$G$ for its series in the
variables~$z$. In particular the mirror input, denoted here by~$\Theta$,
is
\begin{equation}
 \Theta=[\hbar^{-1}]I_T=P^T(C+G),\qquad
 \Theta|_{x_{\tau_*}}=t_0+P^T(G)|_{x_{\tau_*}}.
 \label{eq:loctheta}
\end{equation}
The last expression is the coordinate~$\tau_0$ of
\cite[Theorem 3.11, (3.16)]{FLZ}. It can receive contributions from
the three divisors in the reference chart. Dropping those terms would
alter the fixed-point exponentials.

The associated flat monomials come from the ordinary part of~$\Theta$.
Define~$q_a$ by
\begin{equation}
 q_a=z_a\exp\!\big(\ell(\gamma_a)\cdot G\big),\qquad
 Q^\beta=q^{d(\beta)}
   =Z^\beta\exp\!\big(\ell(\beta)\cdot G\big)
   =\eps(\beta)\e^{-t_\beta}.
 \label{eq:locq}
\end{equation}
Here the last equality is on the real chamber. In particular the sign
is already included in the flat monomial. The variables~$z$ in this
section correspond to the variables called~$q$ in~\cite{FLZ}.

Let~$\psi$ denote the equivariant first Chern class of the cotangent
line at the indicated marking. In a bracket, each power of~$\psi$ in
the expansion of a fraction is inserted at that marking. For a
localized class~$A$, the equivariant small~$J$-function of
\cite[Definition 3.3 and \S3.9.3]{FLZ} is specified by
\[
 (J_T(\Theta,\hbar),A)_T=(1,A)_T+
 \sum_{\substack{\beta\in E,\ n\ge0\\(\beta,n)\ne(0,0)}}
 \frac{1}{n!}
 \left\langle 1,\frac{A}{\hbar-\psi},
       \underbrace{\Theta,\ldots,\Theta}_{n}\right\rangle^T_{0,2+n,\beta}.
\]
For~$\beta=0$ the brackets here use localization on
$\Xt\times\overline{\mathcal M}_{0,2+n}$. Applying the divisor and
string equations gives
\begin{equation}
 \big(\e^{-\Theta/\hbar}J_T(\Theta,\hbar),A\big)_T
 =(1,A)_T+
 \sum_{\beta\in E\setminus\{0\}} Q^\beta
 \left\langle\frac{A}{\hbar(\hbar-\psi)}\right\rangle^T_{0,1,\beta}.
 \label{eq:locJ}
\end{equation}
Indeed the divisor equation in the two-point expression for
the small~$J$-function moves the exponential of the input outside and
gives the degree weight~$Q^\beta$. For positive degree, forgetting
the insertion~$1$ by the string equation changes the remaining
two-point bracket with~$A/(\hbar-\psi)$ into the one-point bracket
displayed above. The degree-zero part before removal of the exponential
is~$\exp(\Theta/\hbar)$. This also explains the use of Novikov
variables set to~$1$ in~\cite[\S3.9.3]{FLZ}. One first sums the
divisor insertions at a fixed degree and then uses~\eqref{eq:locq}
as the degree weight.

We apply the equivariant mirror theorem of Coates, Corti, Iritani and
Tseng \cite[Theorem 31]{CCIT} in the form of
\cite[Theorem 3.11]{FLZ}. The target~$\Xt$ is smooth and
semiprojective, the anticanonical class vanishes and there are no
twisted sectors. In the normalization of~\cite{FLZ} with leading
term~$1$ and factors~$D+j\hbar$ in the positive-degree denominators,
the theorem gives~$I_T=J_T(\Theta,\hbar)$.

The coefficient of~$\hbar^{-2}$ now gives the class identity
\begin{equation}
 W(z):= S_2-\tfrac12 S_1^2
      =\sum_{\beta\in E\setminus\{0\}} V_\beta Q^\beta .
 \label{eq:locW}
\end{equation}
Indeed~$\exp(-\Theta/\hbar)I_T=\exp(-S_1/\hbar)S$.
The operations so far are formal in the monomials~$Z^\beta$.
Since~$G(0)=0$, the inverse of~\eqref{eq:locq} exists formally,
with~$z_a=q_a$ times a unit of constant term one. The units have
support in~$d(E)$ by successive substitution. Thus we can read
each~$V_\beta$ as a coefficient of~$W(z(q))$.
In particular its restrictions at all fixed points are homogeneous
quadratic polynomials in the full torus parameters. This follows
directly from the product in~\eqref{eq:locI}, since the coefficient
of~$\hbar^{-j}$ in each degree is polynomial of degree~$j$ in the
divisor classes. Polynomiality here is a consequence of the mirror
identity, even though we defined~$V_\beta$ using a localized pairing.

\subsection{Restriction to the Calabi--Yau torus}

For each triangle~$\tau=\{p,i,j\}$ the factor~$a_p^\tau$ cancels in
the~$D_p^T$ pairing~\eqref{eq:locpair}. Triangles missing~$p$ give
zero. The remaining denominator~$a_i^\tau a_j^\tau$ is nonzero at a
generic point of the plane of~$T'$, since~$i-p,j-p$ form a basis of
the plane lattice. Thus~\eqref{eq:locdiv} has a well-defined restriction
on its left. For every~$\beta\ne0$ at least one~$\ell_p(\beta)$
is nonzero. Using this~$p$ proves that the rational restriction
\[
 \mathfrak N_\beta(\xi):=N_{0,\beta}^T(\xi,0)
\]
exists. Returning to~\eqref{eq:locdiv} for an arbitrary~$p$, we get
\begin{equation}
 \sum_{\tau=\{p,i,j\}\in\cT}
  \frac{V_\beta|_{x_\tau}(\xi,0)}
       {w_i^\tau(\xi)w_j^\tau(\xi)}
  =\ell_p(\beta)\mathfrak N_\beta(\xi).
 \label{eq:locCY}
\end{equation}
Each triangle containing~$p$ occurs once. The possible poles on this
plane lie on a fixed finite union of weight lines, independent of
$\beta$. We have taken the restriction of the total localized invariant.
No assertion about specializing individual fixed-map contributions
is needed.

\subsection{Uniform expansion of the Laplace formula}

At a fixed point the product in~\eqref{eq:locI} is particularly simple.
For~$n\in\Z$ define
\[
 F_n(w)=\frac{\Gamma(1+w)}{\Gamma(1+w+n)} .
\]
At a pole of the denominator we use the entire reciprocal gamma
function. We have~$R_n(D,\hbar)=\hbar^{-n}F_n(D/\hbar)$.
Taking~$v=(\xi,0)$, $\hbar^{-1}=\lambda$ and using
$\sum_r\ell_r(\beta)=0$, we get the fixed-point expression for
the series in~\eqref{eq:laplace},
\begin{equation}
 \Psi_\tau(\lambda\xi)
 =\e^{\lambda w^\tau(\xi)\cdot c}
   \sum_{\beta\in E} Z^\beta
       \prod_{r\in\cA} F_{\ell_r(\beta)}(\lambda w_r^\tau(\xi)).
 \label{eq:locPsi}
\end{equation}
Here~$w^\tau=(w_r^\tau)_{r\in\cA}$. Equivalently this is the restriction
of~$\exp(-\pi\ii P^T(\delta)/\hbar) I_T$. The phase is removed from
the exponential prefactor while remaining in~$Z^\beta$. By
\eqref{eq:loctheta} the corresponding exponential on the~$J$-side
is exactly~$\exp(\lambda w^\tau(\xi)\cdot m)$.

We give bounds near~$\lambda=0$ to justify extracting the finite part.
For~$|w|\le1/2$ and~$n\ge0$ the finite products give
\[
 |F_n(w)|\le \frac{2^n}{n!},\qquad |F_{-n}(w)|\le n! .
\]
Put~$s(\beta)=\sum_{\ell_r>0}\ell_r=\sum_{\ell_r<0}|\ell_r|$ and
$|d|=\sum_a d_a$ for~$d\in\N^b$. The product in~\eqref{eq:locPsi}
has absolute value at most
\[
 2^{s(\beta)}
 \frac{\prod_{\ell_r<0}|\ell_r|!}{\prod_{\ell_r>0}\ell_r!}
 \le (2|\cA|)^{s(\beta)},\qquad
 s(\beta)\le C_0|d(\beta)|
\]
for a constant~$C_0$, by the multinomial theorem and linearity of the
charges in~$d$. For bounded~$\xi$ a common disc in~$\lambda$ makes all
the arguments satisfy~$|w|\le1/2$. Thus the series after removal of
the prefactor converges normally in this disc and a sufficiently small
polydisc in~$z$. The same estimate applies to~$G$ by the single-negative
formula. It follows that~\eqref{eq:locq} is a holomorphic change of
variables near the origin with derivative the identity. The series
in~\eqref{eq:locW} converges normally in a smaller polydisc in~$q$ at
each fixed point, by Taylor expansion of~$W(z(q))$.

We explain why this argument applies over the whole deep chamber.
The individual coordinates~$z_a$ need not all be small in a fixed
nef basis. Only the effective monomials matter. The same product bound applies with~$w_r^\tau(\xi)$ replaced by~$a_r^\tau(v)$ for bounded full-torus parameters~$v$, after shrinking the disc in~$\lambda$. By Cauchy's estimates
at the polydisc just used, for some~$M>1$,
\[
 \sup_{\|v\|\le1}\big|(V_\beta|_{x_\tau})(v)\big|
 \le M^{1+|d(\beta)|}
 \qquad(\tau\in\cT,\ \beta\in E\setminus\{0\}).
\]
Here one may apply the estimates separately to the finitely many
coefficients of the quadratic polynomial in~$v$. Take~$\rho>0$
sufficiently small and suppose
$|Z^\beta|\le\rho^{|d(\beta)|}$ for all~$\beta\in E$.
This is a depth condition on finitely many generators of the cone,
since both logarithms and~$|d(\beta)|$ are additive on~$E$.
The product estimate proves normal convergence of~\eqref{eq:locPsi}
after removal of the prefactor. The sum of absolute terms of each~$G_r$
is~$O(\rho)$ since~$d(E)\subset\N^b$. As
$\sum_r|\ell_r(\beta)|=2s(\beta)$, substituting~\eqref{eq:locq}
and expanding the exponential gives an absolute majorant
$(\rho\exp(C_1\rho))^{|d(\beta)|}$ for~$Q^\beta$, with~$C_1$
independent of~$\beta$. Thus the right side of~\eqref{eq:locW} can
be expanded and regrouped absolutely in~$Z^\beta$ and the formal
identity holds there. The same estimates allow any fixed number of
logarithmic derivatives after shrinking~$\rho$, since these cost only
polynomial factors in~$|d(\beta)|$.

For~$p\in\cA$ let~$k_p$ be the number of triangles incident to~$p$.
Take a real direction~$\xi$ in the open cone of convergence for the
Laplace integrals of the two regions in~\eqref{eq:laplace} and
\eqref{eq:brion}. Thus~$\xi$ is strictly positive on the nonzero
recession directions when the regions are unbounded. Avoid the finitely
many weight lines above and any exceptional directions in those two
formulas. For~$\lambda\to0^+$, equations~\eqref{eq:locW} and
\eqref{eq:locPsi} give
\begin{equation}
 \Psi_\tau(\lambda\xi)
 =\e^{\lambda w^\tau(\xi)\cdot m}
    \big(1+\lambda^2 W(z)|_{x_\tau}(\xi,0)+O(\lambda^3)\big).
 \label{eq:locTaylor}
\end{equation}
The error inside the parentheses is uniform on smaller polydiscs and
bounded sets of directions by Cauchy's estimates. We keep the
exponential outside this estimate since the intercepts need not be
bounded near large radius.

For~$\tau=\{p,i,j\}$ abbreviate~$a=w_i^\tau(\xi)$ and~$b'=w_j^\tau(\xi)$.
The other factor in~\eqref{eq:laplace} is
\[
 \frac{\Gamma(1-\lambda a)\Gamma(1-\lambda b')}
      {\lambda^2ab'\,\Gamma(1-\lambda(a+b'))}
 =\frac{1}{\lambda^2ab'}-\frac{\pi^2}{6}+O(\lambda).
\]
Indeed the linear terms of the logarithms cancel and the quadratic
term of the logarithm of the gamma ratio is~$-\zeta(2)\lambda^2ab'$.
All estimates after division are uniform on compact sets away from
the weight lines. For fixed~$m$ the term
$\exp(\lambda w^\tau(\xi)\cdot m)/(\lambda^2ab')$ cancels exactly
against the corresponding term of~\eqref{eq:brion}. Using the
regularized area limit and~\eqref{eq:locCY} now yields
\begin{equation}
 \mathcal D_p
 =-\frac{k_p\pi^2}{6}
  +\sum_{\beta\in E\setminus\{0\}}\ell_p(\beta)\mathfrak N_\beta(\xi)\,Q^\beta .
 \label{eq:locdir}
\end{equation}

\begin{prop}\label{prop:locareas}
For every~$\beta\in E\setminus\{0\}$ the rational function~$\mathfrak N_\beta$
is a constant~$N_{0,\beta}\in\mathbb Q$. Throughout a sufficiently
deep large-radius chamber, for every~$p\in\cA$,
\begin{equation}
 \mathcal D_p
 =-\frac{k_p\pi^2}{6}
  +\sum_{\beta\in E\setminus\{0\}}
     \ell_p(\beta)N_{0,\beta}\,\eps(\beta)\e^{-t_\beta}.
 \label{eq:derivseries}
\end{equation}
The series with coefficients~$N_{0,\beta}$, with or without the
factor~$\ell_p(\beta)$, converge absolutely and locally uniformly
in the flat monomials near large radius.
\end{prop}

\begin{proof}
Fix~$p$ and two admissible directions in its cone. The left side of
\eqref{eq:locdir} is the same for both. The two right sides are
convergent series in~$q$ by~\eqref{eq:locW} and~\eqref{eq:locCY}.
Their equality holds on an open set of real flat coordinates. Indeed
the real linear map~$c\mapsto(\ell(\gamma_a)\cdot c)_a$ has rank~$b$,
the sign in each coordinate is fixed, and~\eqref{eq:locq} is locally
invertible over the reals. In particular, choosing all~$|z_a|$ small
gives heights deep in the chamber since every nonzero effective
degree pairs positively with the chosen ample classes. We may vary
these heights in a neighborhood inside the polydisc of convergence.
Hence the holomorphic series agree by uniqueness on a real open set, for example
by applying the one-variable identity theorem in each coordinate.
Since~$\beta\mapsto d(\beta)$ is injective, each coefficient
$\ell_p(\beta)\mathfrak N_\beta(\xi)$ is independent of the direction there.

For a given nonzero~$\beta$ choose~$p$ with~$\ell_p(\beta)\ne0$.
The admissible directions for this single~$p$ are Zariski dense in
the parameter plane. The rational function~$\mathfrak N_\beta$ is therefore
constant, and its value is rational since the original localized
invariants have rational coefficients. In particular no common cone
of convergence for all the boundary points is required. This proves
\eqref{eq:derivseries}. Finally
$1\le\sum_{p\in\cA}|\ell_p(\beta)|$ bounds the absolute series without
the divisor factor by a finite sum of the absolute series just obtained.
\end{proof}

\section{The absolute constant and the genus-zero formula}\label{sec:volume}

The first variations determine the transport value up to a constant. In the crystal model, Ooguri and Yamazaki~\cite[(12)--(13), (19)]{OY} subtract the exterior linear pieces to regularize the Ronkin integral. For a dimer model with transverse flux, Semenyakin~\cite[(3.24)--(3.25)]{S} includes boundary terms and subtracts a reference value to obtain a Seiberg--Witten prepotential. We use the absolute normalization of~\cite[\S3.3.1, (3.23)]{Z} with the prescribed exterior maximum~$H_\eta$. The next calculation extends the dilation argument of~\cite[\S3.3.2, (3.28)--(3.29)]{Z} to moving boundary data.

\subsection{A dilation identity}
Set
\[
 u_c=N_c-T_{m(c)},\qquad U(c)=\int_{\R^2} u_c(x)\,\dd x,\qquad
 \mathcal R_\Delta=\F-\mathcal V_{\rm trop}.
\]
We have proved that~$u_c$ is supported on the amoeba and is nonnegative and bounded. In particular
\begin{equation}
 0\le u_c\le\log|\cA|+\|m(c)-c\|_\infty .
 \label{eq:boundU}
\end{equation}
Subtracting the maximum with the actual intercepts~$m(c)$ keeps the entire integrand zero in all complementary regions.

\begin{lemma}\label{lem:volume}
For~$m=m(c)$ in the indicated chamber,
\begin{equation}
 \mathcal R_\Delta(m)=\sum_{p\in\cA}m_p\mathcal D_p(m)-2U(c).
 \label{eq:volume}
\end{equation}
\end{lemma}
\begin{proof}
On the amoeba inside the cell~$P_p(m)$,
\[
 x\cdot\nabla u_c-u_c=N_c^*(\nabla N_c)+m_p
\]
almost everywhere. Off the amoeba the left side vanishes almost everywhere. Thus~$x\cdot\nabla u_c$ is integrable by the bounds of Section~\ref{sec:plangeneral}. Integrate by parts with a smooth cutoff equal to one in the disk of radius~$R$ and zero outside the disk of radius~$2R$, with derivative~$O(1/R)$. Local Lipschitz continuity is sufficient, and the error is bounded by a constant times~$\int_{|x|\ge R}u_c$. It follows from Lemma~\ref{lem:push} that
\[
 -3U(c)=\pi^2\int_\Delta N_c^*(p)\,\dd p-\sum_p m_p\mathcal D_p(m).
\]
Equality in~\eqref{eq:dualplan} gives~$\mathcal R_\Delta=U+\pi^2\int_\Delta N_c^*$. Combining the two equalities proves the lemma.
\end{proof}

\subsection{The contribution of a unimodular triangle}
Zahabi~\cite[\S3.7.2, Appendix C]{Z} uses a translated honeycomb model at the corners of two families. The same model occurs at each triangle here. We give its normalization explicitly. For any angular variable~$\theta$, write~$\av_\theta$ for the average over~$[0,2\pi]$.

\begin{lemma}\label{lem:corner}
Let~$N_\triangle(s,y)=\av_\theta\av_\phi\log|1+\e^{s+\ii\theta}+\e^{y+\ii\phi}|$. Then
\begin{equation}
 \int_{\R^2}\big(N_\triangle(s,y)-\max\{0,s,y\}\big)\,\dd y\,\dd s
 =\frac{\zeta(3)}4\,.\label{eq:corner}
\end{equation}
\end{lemma}
\begin{proof}
Fix~$s\ne0$ and put~$L_s=\log|1+\e^{s+\ii\theta}|$. Use~$\mathbb E$ for angular averaging in~$\theta$. Jensen's formula gives~$a:=\mathbb E L_s=\max\{0,s\}$ and~$N_\triangle=\mathbb E\max\{L_s,y\}$. For real~$\ell$ the function
\begin{equation*}
 \max\{\ell,y\}-\max\{a,y\}-\mathbf1_{\{y<a\}}(\ell-a)
\end{equation*}
is nonnegative, vanishes outside the interval between~$a$ and~$\ell$, and integrates in~$y$ to~$(\ell-a)^2/2$. Substituting~$L_s$ for~$\ell$, averaging and applying Tonelli's theorem gives the integral in~$y$ in~\eqref{eq:corner} as~$\tfrac12\mathbb E(L_s-a)^2$. The logarithm series and orthogonality give
\begin{equation*}
 L_s-a=\sum_{k\ge1}\frac{(-1)^{k-1}\e^{-k|s|}}{k}\cos(k\theta)\,,\qquad
 \tfrac12\mathbb E(L_s-a)^2=\tfrac14\sum_{k\ge1}\frac{\e^{-2k|s|}}{k^2}\,.
\end{equation*}
The omitted slice~$s=0$ has measure zero. The integral over~$s$ of each exponential is~$1/k$, proving~\eqref{eq:corner}.
\end{proof}

\begin{prop}\label{prop:excess}
For~$\delta(c^*)>0$ one has
\begin{equation}
 \lim_{\lambda\to+\infty} U(\lambda c^*)=\frac{|\cT|}{4}\zeta(3).
 \label{eq:excess}
\end{equation}
\end{prop}
\begin{proof}
Translate to each~$\lambda v_\tau(c^*)$ in turn, without changing the area element. As in Proposition~\ref{prop:laplace}, after a unimodular change of variables the amoeba indicators converge almost everywhere to that of the trinomial. We claim that the translated functions~$u_{\lambda c^*}$ converge almost everywhere to the corresponding integrand of Lemma~\ref{lem:corner}.

For the maximum term this follows from exponential suppression of the other monomials and~$m(\lambda c^*)-\lambda c^*=o(1)$. For the angular mean, off the trinomial amoeba the convergence of the logarithm is uniform on a fixed torus. For strictly admissible triangle lengths the two zeros on the torus are transverse. Near each zero use the real and imaginary parts of the divided polynomial as coordinates. The changes of variables have Jacobian and inverse Jacobian uniformly bounded for all large~$\lambda$, by smooth convergence and the inverse function theorem. Thus the integral of the absolute logarithm on modulus less than~$\rho$ is~$O(\rho^2(1+|\log\rho|))$ uniformly. Away from these zeros use a truncated logarithm and then let~$\rho$ decrease to zero. Only the three curves of equality of lengths are excluded. The division by a monomial adds the same affine term to the two functions being subtracted. This proves the claim.

For fixed~$R$ the disks of radius~$R$ about the translated vertices are disjoint for large~$\lambda$. On them apply dominated convergence both to the indicators and to~$u_{\lambda c^*}$, using~\eqref{eq:boundU}. Each limiting amoeba has area~$\pi^2/2$ by~\eqref{eq:maximal} for a unimodular triangle. Since
\[
 \sum_{\tau\in\cT}\frac{\pi^2}{2}=\pi^2|\Delta|=|\mathscr A_{\lambda c^*}|,
\]
the upper limit of the area outside these disks tends to zero as~$R\to\infty$. The same holds for the integral of~$u_{\lambda c^*}$ outside them by~\eqref{eq:boundU}. This controls all unbounded ends, including those associated to nonprimitive sides. The local integrals give~\eqref{eq:excess}.
\end{proof}

\subsection{Integration and coefficient recovery}
\begin{proof}[Proof of Theorem~\ref{thm:universal}]
By~\eqref{eq:difference} and~\eqref{eq:derivseries}, since~$\partial_{m_p} Q^\beta=\ell_p(\beta)Q^\beta$, there is a single constant~$C$ on the connected region~$\delta(m)>R$ for sufficiently large~$R$ such that
\begin{equation}
 \mathcal R_\Delta(m)=
 -\frac{\pi^2}{6}\sum_p k_pm_p+
 \sum_{\beta\in E\setminus\{0\}}N_{0,\beta}Q^\beta+C.
 \label{eq:gwgeneral}
\end{equation}
Termwise differentiation is justified by Proposition~\ref{prop:locareas}. On the path~$m=m(\lambda c^*)$ all the series of positive degree in this formula and in~\eqref{eq:derivseries} are exponentially small in~$\lambda$. Indeed one can factor out a common exponentially decreasing bound from the positive degrees by~\eqref{eq:effdecay}, leaving an absolutely convergent majorant at a fixed sufficiently large depth. The estimate persists after multiplication by~$O(\lambda)$, which bounds~$m$. Thus~\eqref{eq:volume} and Proposition~\ref{prop:excess} give
\[
 C=-\frac{|\cT|}{2}\zeta(3)=-|\Delta|\zeta(3).
\]
For a single triangle~$E=\{0\}$ and the same computation is exact.

For positive integral~$\beta$ the cover formula in Section~\ref{sec:main} inverts as
\[
 n_\beta^0=\sum_{k\mid\beta}\frac{\mu(k)}{k^3}N_{0,\beta/k},
\]
where~$\mu$ is the arithmetic M\"obius function, $\sum_{k\mid n}\mu(k)=\mathbf1_{\{n=1\}}$ for~$n\ge1$. In particular~$\sum_\beta |n^0_\beta Q^\beta|$ over nonzero degrees is bounded by~$\zeta(3)\sum_{\beta\ne0}|N_{0,\beta}Q^\beta|$ where all~$|Q^\beta|<1$ for nonzero degrees. The trilogarithms cost at most another factor~$\zeta(3)$ in this estimate. Rearranging the absolutely convergent series proves~\eqref{eq:universal} since~$(Q^{\beta/k})^k=Q^\beta$. This completes the proof.
\end{proof}

For a direct extraction from the transport values, take the integral ample basis of Section~\ref{sec:loc}, with dual classes~$\gamma_a$. Put~$y_a=\exp(-t_{\gamma_a})$, $d(\beta)_a$ equal to the corresponding ample degree and~$y^{d(\beta)}=\prod_a y_a^{d(\beta)_a}$. The following function of the positive~$y_a$ extends to a holomorphic germ at zero by~\eqref{eq:gwgeneral},
\begin{equation}
 \mathcal S(y)=\F(m)-\mathcal V_{\rm trop}(m)
     +\frac{\pi^2}{6}\sum_p k_p m_p+|\Delta|\zeta(3).
 \label{eq:extractiongeneral}
\end{equation}
It is independent of the affine lift~$m$. For~$\beta\ne0$,
\[
 N_{0,\beta}=\eps(\beta)[y^{d(\beta)}]\mathcal S(y).
\]
Here brackets denote coefficient extraction. Thus the moving exterior heights enter the same extraction as the interior masses. Fixing the exterior data would generally restrict this germ to a subspace of insufficient dimension.

\section{Dissection and variation along nef rays}\label{sec:cuts}
In the transport problem we can remove the atoms by including every site in the maximum that defines the cost. This has two advantages. The resulting target can be divided without ambiguity along any edges of the triangulation, and its density stays fixed as we vary the heights.

\subsection{Transport to the continuous part}
For a convex polygon~$\Delta$ and a maximum~$H$ of finitely many affine functions with slopes in~$\Delta$ including its vertices, put
\begin{equation*}
 C^0_\Delta(H)=\inf_{\gamma\in\Gamma(0)}
 \int(H(x)-x\cdot p)\,\dd\gamma(x,p).
\end{equation*}
Thus the second marginal is~$\pi^2\mathbf1_\Delta\,\dd p$ and the first is bounded by~$\dd x$. We will also use this definition for affine images of lattice polygons.

\begin{lemma}\label{lem:scale}
Let~$b\in\R^2$, $L\in\mathrm{GL}_2(\R)$, $\Delta'=b+L\Delta$ and~$d=|\det L|$. For
$H'(x)=b\cdot x+d H(L^{\mathsf T}x/d)$,
\begin{equation*}
 C^0_{\Delta'}(H')=d^2 C^0_\Delta(H).
\end{equation*}
\end{lemma}
\begin{proof}
Push forward~$d\gamma$ by~$(x,p)\mapsto(dL^{-\mathsf T}x,b+Lp)$.
Both absolute Jacobians equal~$d$, so this is a bijection of admissible plans. Each unit of mass costs~$d$ times as much.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:cuts}]
Increase the depth threshold if necessary to include the finitely many induced triangulations. The continuous part of the plan in Theorem~\ref{thm:plans} minimizes~$C^0_\Delta(T_m)$. Indeed the same Ronkin function~$N=N_c$ dominates~$T_m$, equals it off the amoeba, and sends area on the amoeba to~$\pi^2\,\dd p$ by its gradient. Applying~\eqref{eq:dualplan} with~$T_m$ in place of~$H_\eta$ and zero atomic masses gives
\begin{equation*}
 -C^0_\Delta(T_m)=\int_{\R^2}(N-T_m)\,\dd x+\pi^2\int_\Delta N^*\,\dd p.
\end{equation*}
Every minimizer fills the amoeba with density one. In fact equality forces this on~$\{N>T_m\}$, and at differentiability points with~$N=T_m$ the gradient of~$N$ belongs to the finite site set, a null event on the amoeba by Lemma~\ref{lem:push}.

Comparing with the attained value in~\eqref{eq:dualplan} and using~\eqref{eq:universal} now gives
\begin{equation}
 \mathcal G_\Delta(m)=\frac{\pi^2}{6}\sum_{r\in\cA}k_rm_r+|\Delta|\zeta(3)-C^0_\Delta(T_m).
 \label{eq:dissectcost}
\end{equation}
The first two terms are additive over the pieces. Restrict the minimizing plan by target to each piece. Boundaries have zero target measure. Each restriction is feasible for the corresponding continuous cost, and replacing~$T_m$ by the maximum over sites in that piece can only decrease the integrand. This gives the weak inequality.

Equality would require a minimizing plan on each piece supported where its maximum agrees with~$T_m$. Choose a piece with a side containing an internal cut segment. After a unimodular coordinate change and subtraction of a common affine function, take this side to lie at second exponent zero, with the piece in the upper half-plane. The piece's simple Harnack curve meets the side divisor transversely. Thus in monomial coordinates~$(Z,W)$ it has points with~$W\to0$ and~$Z$ tending to a nonzero root of the side polynomial. Along their logarithms the maximum on the piece stays bounded, whereas a site across the cut has negative second exponent and forces~$T_m$ to tend to infinity. The two maxima differ strictly on an open set meeting the piece's amoeba. This intersection has positive area since the amoeba is the closure of its interior by Section~\ref{sec:intercepts}. This contradicts saturation. Finally, a unimodular triangle has no nonzero degrees, so the dissection into all triangles gives strict negativity.
\end{proof}

\subsection{The derivative as a sum over edges}\label{sec:edgeenergy}
For a nef variation we construct a trial potential by adding a piecewise affine function to the conjugate. Over an open triangle this only translates the corresponding source region. Over an open edge it increases the lengths of the normal slices. We compute this increase and then use the varied potential as a competitor for the new transport problem.

\begin{proof}[Proof of Theorem~\ref{prop:edgeenergy}] Write~$N=N_c$, $T=T_m$ and put
\begin{equation*}
 R=N^*,\qquad P=T^*,\qquad D=P-R \quad\text{on }\Delta .
\end{equation*}
The function~$P$ is the convex interpolant of~$-m$ on~$\cT$. Indeed its conjugate is the maximum of the affine terms at the sites, since each triangle is the convex hull of its vertices. We extend functions on~$\Delta$ by~$+\infty$ outside it when taking conjugates.

By Section~\ref{sec:plangeneral}, $R$ is finite, $D\ge0$ and~$D$ vanishes at every site. The integrable function~$N-T$ is Lipschitz since its two terms have bounded slopes. Hence it tends uniformly to zero at infinity. If~$p$ lies on a side, translating~$x$ along the outward normal can only increase $p\cdot x-T(x)$. Taking the supremum along such translates gives $R(p)=P(p)$. Thus~$D$ vanishes on~$\partial\Delta$ and is continuous there by upper semicontinuity and nonnegativity. It is continuous in the interior by convexity of~$R,P$.

Also~$N$ is differentiable everywhere. For either coordinate, integrate first over its argument. By Jensen's formula the resulting function of the corresponding log radius has slopes between the smallest and largest exponents in that coordinate. For a fixed pair of radii only finitely many values of the other argument can give a root on the circle, since every logarithmic fibre of the Harnack curve is finite by Section~\ref{sec:intercepts}. Thus dominated convergence gives both partial derivatives, which suffices by convexity. Consequently~$D_e$ is strictly positive on~$(0,1)$. Indeed equality at one interior point would make~$R$ affine on the entire edge by convexity. A subgradient at that point would then give two different maximizers in the conjugate~$N=R^*$.

\emph{First variation.} For a nef direction~$f$ define
\begin{equation*}
 E_f(\lambda)=\int_{\R^2}\big((R+\lambda f)^*-(P+\lambda f)^*\big)\,\dd x,
 \qquad \lambda\ge0.
\end{equation*}
The conjugate of~$P+\lambda f$ is~$T_{m-\lambda f}$ since the maximum on each triangle is attained at a vertex. We claim
\begin{equation}
 E_f'(0+)=\int_{\R^2}\big(f(\nabla T)-f(\nabla N)\big)\,\dd x
 =\left.\frac{\dd}{\dd\lambda}\mathcal G_\Delta(m-\lambda f)\right|_{0}.
 \label{eq:edgevariation}
\end{equation}
For the last equality, the integral is confined to the amoeba. Use Lemma~\ref{lem:push}, Theorem~\ref{thm:plans} and $\int_\Delta f\,\dd p=\sum_r k_rf(r)/6$ in~\eqref{eq:universal}.

For the first equality the pointwise derivative holds almost everywhere by uniqueness of the maximizers on the compact polygon. To justify integration, at each~$x$ choose a triangle~$\tau$ containing all sites within a fixed small tolerance of the maximum defining~$T(x)$, as in the barycentre argument of Lemma~\ref{lem:chamber}. Write the affine piece of~$f$ there as~$a_\tau(p)=q_\tau\cdot p+b_\tau$. For small~$\lambda>0$, uniformly in~$x$, maximizers of~$T(x-\lambda q_\tau)$ remain in~$\tau$ since there are finitely many gradients and a fixed tolerance. As~$f\ge a_\tau$ with equality on~$\tau$, the integrand of~$E_f(\lambda)$ is between zero and~$(N-T)(x-\lambda q_\tau)$. Thus the absolute difference quotient is bounded by
\begin{equation*}
 2\|f\|_\infty\left(\mathbf1_{\mathscr A_c}(x)+ \sum_{\tau\in\cT}\mathbf1_{\mathscr A_c}(x-\lambda q_\tau)\right).
\end{equation*}
These majorants converge in~$L^1$ by continuity of translation, which proves the claim.

\emph{Slicing the conjugates.} Set~$V_u=(1-u)P+uR$ for~$0\le u\le1$. Differentiating the conjugate of~$V_u+\lambda f$ in~$u$ and integrating yields
\begin{equation*}
 E_f(\lambda)=\int_0^1\int_{\R^2}
 D\big(\nabla(V_u+\lambda f)^*(x)\big)\,\dd x\,\dd u .
\end{equation*}
Indeed for each~$u$ the maximizer is unique almost everywhere, and the conjugate is Lipschitz in~$u$ with constant~$\|D\|_\infty$. The fundamental theorem of calculus and Tonelli's theorem apply.

For each~$u$ partition the inner integral by the location of the maximizer. Sites and boundary points contribute zero. In an open triangle adding~$\lambda f$ translates the subgradients by $\lambda q_\tau$, leaving that contribution unchanged. Consider an open internal edge~$e$ of Euclidean length~$l$. Choose orthonormal tangent and normal coordinates. Let~$b_e$ be the nonnegative jump of the normal derivative of~$f$ in the increasing normal direction. Let~$\psi$ denote the restriction of~$V_u$ to~$e$ in arclength~$y$. At an interior point the tangential projection of the subgradient is~$\partial\psi(y)$. Adding~$\lambda f$ adds the segment joining the two adjacent gradients of~$\lambda f$ to that subgradient. Both facts follow by taking support functions, since for finite convex functions at interior points the directional derivative is the support function of the subgradient. Indeed the lower bound follows from a supporting plane and the reverse bound by passing to a limit of locally bounded subgradients along the direction.

For almost every tangential dual coordinate~$a$ the maximizer of $ay-\psi(y)$ is unique. If it lies in the open edge, the corresponding normal slice of the subgradient is an interval, possibly a point. After shifting~$a$ by the constant tangential derivative of~$\lambda f$ the interval grows in length by~$\lambda b_e$. The measure~$\dd a$ pushed to the open edge by the maximizer equals the second derivative measure~$\psi''$. Indeed the inverse image of~$(y_1,y_2)$ has length $\psi'_-(y_2)-\psi'_+(y_1)$ for~$0<y_1<y_2<l$. Thus Fubini's theorem gives the increase of the edge contribution as
\begin{equation*}
 \lambda b_e\int_{(0,l)}D_e(y/l)\,\dd\psi''(y)   =\lambda u\,\frac{b_e}{l}\int_{(0,1)}D_e\,\dd(-D_e'').
\end{equation*}
Here~$P$ is affine on the edge. This calculation uses ordinary planar area, counting each dual point once up to the null set of nonunique maximizers.

\emph{Normalization of the edge contribution.} The class~$H_f=\sum_r f(r)D_r$ pairs with~$\beta_e$ by~$b_e/l$. Indeed the wall relation measures the excess at the opposite vertex over the affine extension from the other triangle, and its altitude is~$1/l$ by unimodularity. For~$f=P$ every jump is positive and $E_f(\lambda)$ is finite for small positive~$\lambda$ by the bound above. Thus all edge integrals are finite. They equal $\int_0^1 |D_e'|^2\,\dd s$ by integration by parts. To see this, truncate to~$[a,b]$ with differentiable endpoints tending to~$0,1$. The endpoint term~$D_e(a)D_e'(a)-D_e(b)D_e'(b)$ is nonnegative eventually by concavity, so~$D_e'\in L^2$. The endpoint term tends to zero since $0\le aD_e'(a)\le D_e(a)$ near zero and $D_e(a)^2/a\le\int_0^a|D_e'|^2\,\dd s$, and likewise at one. Strict positivity follows from that of~$D_e$ in the interior.

Integration in~$u$ now gives $E_f(\lambda)=E_f(0)+\lambda\sum_e (H_f\cdot\beta_e)w_e$. By~\eqref{eq:edgevariation} and termwise differentiation, justified by the exponential bounds of Section~\ref{sec:loc}, this proves \eqref{eq:edgeenergy} after pairing with all nef classes, which span by Lemma~\ref{lem:geometry}. The wall classes generate the Mori cone, so the strictly positive weights give a point in its relative interior.

\emph{Concavity.} All heights~$m-\lambda f$ with~$\lambda\ge0$ stay deep since~$f(s)\ge L_{\tau,f}(s)$ for every triangle~$\tau$ and site~$s$. In~\eqref{eq:dualplan} use the trial potential $(R+\lambda f)^*$, which dominates~$T_{m-\lambda f}$ and whose conjugate has the required site values~$-m_r+\lambda f(r)$. Subtracting the tropical term and the remaining elementary terms in~\eqref{eq:universal}, the variation of~$\pi^2\int_\Delta(R+\lambda f)$ cancels the variation of the linear correction. Thus
\begin{equation*}
 \mathcal G_\Delta(m-\lambda f)-\mathcal G_\Delta(m) \le E_f(\lambda)-E_f(0)=\lambda E_f'(0+).
\end{equation*}
Applying this bound at every point of the ray gives nonpositive second derivative by analyticity. The first derivative is strictly positive whenever at least one jump is positive. In this case the ray function is bounded in absolute value by
\begin{equation*}
 \zeta(3)\sum_{\beta\in E\setminus\{0\}} |n^0_\beta Q^\beta(m)|,
\end{equation*}
since each character is multiplied by~$\e^{-\lambda H_f\cdot\beta}\le1$. If concavity were not strict, the function would be affine on an interval and hence on the whole ray by real analyticity. A bounded affine function cannot be strictly increasing there.
\end{proof}

\subsection{Separation along a face}\label{sec:face}
For the dissection associated to~$f$, each piece has a preferred translation in the source plane. Under a large multiple of the nef variation these translations separate the pieces. To realize the limit by admissible plans we first control their unbounded supports.

\begin{proof}[Proof of Theorem~\ref{thm:face}]
Choose~$m$ sufficiently deep for the polygon and all its pieces. Let~$T_j(x)=\max_{r\in\Delta_j\cap\Z^2}(r\cdot x+m_r)$. We claim
\begin{equation}
 \lim_{\lambda\to\infty}
 \left(C^0_\Delta(T_{m-\lambda f})+\lambda\pi^2\int_\Delta f\,\dd p\right)
 =\sum_{j=1}^k C^0_{\Delta_j}(T_j).
 \label{eq:facecost}
\end{equation}
For a target~$p\in\Delta_j$ the cost at~$x+\lambda q_j$ is at least
\begin{equation*}
 T_j(x)-x\cdot p-\lambda f(p).
\end{equation*}
This follows by using only the sites of~$\Delta_j$ in the maximum. Restricting any feasible plan by target and translating each source back by~$\lambda q_j$ proves the lower bound.

For the reverse inequality, on each piece choose a finite-cost plan arbitrarily close to optimal. We can require the source to have compact support. Indeed write its density as~$\rho\le1$ and remove the portion outside a growing disk, with discarded target measure~$\sigma$. Fix a disk~$B_*$ with area greater than twice the total mass of the plan. Redistribute~$\sigma$ by taking its product with the probability measure proportional to~$\mathbf1_{B_*}(1-\rho)\,\dd x$ in the source. The available capacity exceeds the discarded mass. The cost on~$B_*\times\Delta_j$ is bounded and the removed cost is bounded below by~$\min_r m_r$ times the mass removed. The increase therefore tends to zero.

Fix these compactly supported plans. Their source translates by~$\lambda q_j$ are disjoint for large~$\lambda$, since distinct active affine pieces have distinct gradients. Moreover on each original source support we have
\begin{equation*}
 T_{m-\lambda f}(x+\lambda q_j)=T_j(x)-\lambda b_j
\end{equation*}
for all sufficiently large~$\lambda$. Each of the finitely many sites outside~$\Delta_j$ incurs the strictly positive penalty~$\lambda(f(r)-a_j(r))$ relative to the affine extension. Thus the sum of the translated plans attains the claimed upper bound up to arbitrarily small error. This proves~\eqref{eq:facecost}.

The linear correction in~\eqref{eq:dissectcost} changes by~$-\lambda\pi^2\int_\Delta f\,\dd p$. Consequently
\begin{equation}
 \lim_{\lambda\to\infty}\mathcal G_\Delta(m-\lambda f)
 =\sum_{j=1}^k\mathcal G_{\Delta_j}(m^{(j)}).
 \label{eq:facelimit}
\end{equation}
On the left, absolute convergence and~$H_f\cdot\beta\ge0$ leave exactly the characters on~$F_f$. On the right, an internal edge of a piece has the same wall relation in the full triangulation, and~$f$ is affine across it. Hence~$\iota_j(E_j)\subset F_f\cap L$ by Lemma~\ref{lem:geometry}. The signs agree by~\eqref{eq:heights}. Comparing the coefficients in~\eqref{eq:facelimit} as~$m$ varies gives the assertion for Gromov--Witten invariants. Indeed all terms use the same ample degrees as in~\eqref{eq:extractiongeneral}, with distinct global classes giving distinct monomials. The maps~$\iota_j$ have saturated image, since a relation supported in a piece restricts to a relation there. Divisibility is therefore preserved in both directions. Cover inversion gives~\eqref{eq:facecoeff}.

\emph{Extremal rays.} Choose~$f$ exposing the ray of~$\beta$. Such a supporting functional exists since the Mori cone is polyhedral. A functional on~$L$ is represented by site values, and nonnegativity on the walls says precisely that their affine interpolant is convex. The two triangles adjacent to an internal edge belong to the same contact polygon exactly when its wall class pairs to zero with~$H_f$. Each of these classes equals~$\beta$, since both opposite sites have coefficient one in the wall relation.

Every piece with an internal edge has rank one. Indeed its internal wall classes span~$L_j\otimes\R$ by Lemma~\ref{lem:geometry}, and inject into the line of~$\beta$. Thus it has four lattice sites. With four boundary sites it consists of two unimodular triangles. As detailed in Section~\ref{sec:strips}, the square contributes~$n^0_\beta=1$ with sign~$-1$ and the width-one triangle contributes~$n^0_\beta=-1$ with sign~$+1$. With three boundary sites the fourth site is interior. Translate it to zero and take two consecutive boundary vectors as a lattice basis. Unimodularity of the three triangles forces the remaining vector to be~$(-1,-1)$. This is the local plane, with three internal edges and primitive invariant~$3$ of sign~$-1$ by Section~\ref{sec:comparison}. The sign is unchanged by affine lattice transformations, since~$r_1r_2$ modulo two then changes by an affine function.

In each case the signed contribution is minus the number of internal edges of the piece. A square or local plane relation has support spanning the plane, so it belongs to only one piece. A width-one relation is supported on three collinear sites on a side. At most two pieces contain that segment, one on either side. At least one edge generates the ray. This proves~\eqref{eq:extremal} and the cone assertion.
\end{proof}

\paragraph{Comparison with localization.}
There is also a fixed-map proof of~\eqref{eq:facecoeff}. In the localization description of Section~\ref{sec:loc}, every covered edge has nonnegative~$H_f$-degree. If their total degree against~$H_f$ is zero, each such edge joins fixed points in one piece of the cut diagram. Connectedness keeps the entire map in the toric open subvariety for that piece, where the tangent bundle and obstruction theory restrict unchanged. Summing the full torus contributions and then restricting to the Calabi--Yau torus gives the same identity. In the topological vertex formalism the partitions on cut edges must be empty. The disconnected partition function then factors, and its logarithm adds the connected contributions. See Li, Liu, Liu and Zhou~\cite[Proposition~7.4 and Corollary~7.6]{LLLZ} and Konishi~\cite[Definitions~2.3--2.4, \S2.5.1 and (8)--(9)]{K}. Thus the face formula has an independent enumerative explanation. The transport comparison also gives strict inequality before the limiting separation.

\section{Boundary terms and a mixed curve class}\label{sec:examples}

We first compute the full transport value for two polygons without interior sites. The sign of the exponential variable changes between the examples, as does the sign of the curve count. We then use a polygon with one interior site to separate two curve degrees. Throughout this section write~$\mathcal F$ for the value of the transport dual at the specified heights, including the boundary data.

\subsection{The resolved conifold and a triangle of width one}\label{sec:strips}

Fix~$t>0$ and put~$r=\e^{-t}$. In the table, the entries of~$\ell(\beta)$ follow the displayed order of~$\cA$, and~$\beta$ is the primitive effective generator. In each row the polygon is the convex hull of~$\cA$.
\[
\begin{array}{c|c|c|c}
 \cA & f(X,Y) & \ell(\beta) & Q^\beta\\ \hline
 (0,0),(1,0),(0,1),(1,1)&1+X+Y(1-rX)&(1,-1,-1,1)&-r\\
 (0,0),(1,0),(0,1),(2,0)&(1+X)(1+rX)+Y&(1,-2,0,1)&r
\end{array}
\]
In both rows~$\cT$ joins~$(1,0)$ to~$(0,1)$ and consists of two unimodular triangles. The wall relation gives the indicated charges. The two rays outside the wall give homogeneous coordinates on~$\mathbb P^1$, and the charges on the wall give the degrees of the two line bundles. Thus the first threefold is the resolved conifold~$\operatorname{Tot}(\mathcal O(-1)^{\oplus2})$ and the second is~$\operatorname{Tot}(K_{\mathbb P^1})\times\C$.

\paragraph{Intercepts and areas.}
Write~$f=A(X)+Y B_0(X)$ and use~$(s,v)=(\log|X|,\log|Y|)$. For~$X=\e^{s+\ii\theta}$ define
\[
 Z(s,\theta)=\log|A(X)|-\log|B_0(X)|,\qquad
 \mu(s)=\av_\theta Z(s,\theta),\qquad b_0(s)=\av_\theta\log|B_0(X)|.
\]
Here~$\av_\theta$ is the normalized circular average. Jensen's formula gives the Ronkin function
\[
 N(s,v)=b_0(s)+\av_\theta\max\{Z(s,\theta),v\}.
\]
The vertical amoeba slice is the range of~$Z$, with the maximum at~$\theta=0$ and minimum at~$\theta=\pi$ by monotonicity in~$\cos\theta$. We allow infinite endpoints at zeros or poles. Above and below this slice the two affine pieces in~$v$ are~$b_0+v$ and~$b_0+\mu$. By the one-variable Jensen formula each factor~$1\pm aX$ with~$a>0$ contributes~$\max(0,s+\log a)$ to its mean log modulus. Hence in both examples
\[
 m=(0,0,0,-t),\qquad H_\eta=T_m=b_0+\max\{\mu,v\},\qquad \mathcal V_{\rm trop}=0.
\]
These formulas hold even for small~$t>0$. Indeed the width of the vertical amoeba slice is the sum for~$a=0,t$ of~$\log((1+\e^{-|s-a|})/(1-\e^{-|s-a|}))$. Each summand integrates to~$4\sum_{j\ge1,\ j\ {\rm odd}}j^{-2}=\pi^2/2$. The total is the maximal area~$\pi^2$. Thus~\eqref{eq:maximal} and the plan calculation apply over this entire range. In the triangle the log coefficient at~$(1,0)$ is~$\log(1+r)$, whereas its intercept is zero.

Let~$p_*$ denote the last site and set~$\sigma=-1$ in the square and~$\sigma=1$ in the triangle, so that~$Q^\beta=\sigma r$. On~$s>t$ the cell of~$p_*$ lies above~$\mu$ in the square and below~$\mu$ in the triangle. The distance to the corresponding endpoint of the amoeba, at~$s=t+h$ with~$h>0$, is
\[
 -\log(1-\e^{-h})-\sigma\log(1-\sigma r\e^{-h}).
\]
Integrating its negative gives
\begin{equation}
 \mathcal D_{p_*}=-\frac{\pi^2}{6}-\sigma\Li_2(\sigma r),
 \qquad \Li_2(w)=\sum_{j\ge1}\frac{w^j}{j^2}\quad (|w|<1).
 \label{eq:stripgap}
\end{equation}
For example, the middle base site of the triangle has~$0<s<t$ and its signed area difference is
\[
 \mathcal D_{(1,0)}
 =\int_0^t\big(\log(1-\e^{-s})+\log(1-\e^{s-t})\big)\,\dd s
 =-\frac{\pi^2}{3}+2\Li_2(r).
\]

\paragraph{The absolute constant.}
To check the constant independently of differentiation, put~$U=N-T_m$ and~$V=\int_{\R^2}U\,\dd s\,\dd v$. For almost every~$s$,
\[
 \int_\R U(s,v)\,\dd v=\tfrac12\av_\theta(Z-\mu)^2.
\]
Indeed one may subtract~$(Z-\mu)\mathbf1_{\{v<\mu\}}$ from~$\max(Z,v)-\max(\mu,v)$ before averaging. The resulting nonnegative triangle has area~$(Z-\mu)^2/2$. The Fourier series of the logarithms gives
\[
 Z-\mu=\sum_{j\ge1}\frac{(-1)^{j-1}}j
 \left(\e^{-j|s|}+\sigma^{j-1}\e^{-j|s-t|}\right)\cos(j\theta)
 \qquad(s\ne0,t).
\]
By Parseval and Tonelli, each squared amplitude enters~$V$ with factor~$1/4$. Each diagonal exponential integrates to~$1/j$ after squaring, and
\[
 \int_\R\e^{-j(|s|+|s-t|)}\,\dd s=(t+1/j)r^j.
 \qquad
 V=\tfrac12\big(\zeta(3)+\sigma t\Li_2(\sigma r)+\sigma\Li_3(\sigma r)\big).
\]
In particular~$U\ge0$ is integrable. With~$x=(s,v)$, the value of the plan of Theorem~\ref{thm:plans} is the integral of~$x\cdot\nabla N-H_\eta$ over the amoeba. There are no interior masses. On the amoeba this integrand equals~$x\cdot\nabla U-m_p$ on the cell~$P_p(m)$, and off the amoeba~$U$ vanishes. Since~$\int x\cdot\nabla U=-2V$ by integration with radial cutoffs, we get
\begin{align}
 \mathcal F&=-2V+\sum_{p\in\cA}m_p\mathcal D_p
 =-2V-t\mathcal D_{p_*}\notag\\
 &=\frac{\pi^2t}{6}-\zeta(3)-\sigma\Li_3(\sigma r).
 \label{eq:stripvalue}
\end{align}
For the cutoff argument, a smooth cutoff at radius~$R$ contributes an error bounded by a constant times~$\int_{|x|\ge R}U$, which tends to zero. The cell term is integrable by~\eqref{eq:stripgap}.

\paragraph{The two multiple-cover contributions.}
We verify the enumerative coefficients in~\eqref{eq:stripvalue}. For~$d\ge1$ let~$\pi$ and~$u$ be the universal curve projection and universal map over~$M_d=\overline{\mathcal M}_{0,0}(\mathbb P^1,d)$. For the conifold the Aspinwall--Morrison formula in the stable-map convention of~\cite[Introduction, (7) and \S4.1]{FP} gives
\[
 N_{0,d\beta}=\int_{M_d} c_{2d-2}\!\left(R^1\pi_*u^*\mathcal O(-1)^{\oplus2}\right)=d^{-3}.
\]
For the triangle the moduli space is~$M_d\times\C$. Indeed a section of the pulled-back negative line bundle vanishes on all positive-degree components and hence on the whole connected curve. The map to~$\C$ is constant, with arbitrary value. This nonproper moduli space requires the equivariant convention.

Scale the two normal directions~$K_{\mathbb P^1}$ and~$\C$ with nonzero weights~$w$ and~$-w$, fixing the base. Write~$\C_w$ for the one-dimensional representation of weight~$w$ and~$e_{\rm eq}$ for the equivariant Euler class. The fixed locus is~$M_d$ and the translation direction contributes the denominator~$-w$. Twisting the Euler sequence
\[
 0\longrightarrow K_{\mathbb P^1}\longrightarrow\mathcal O(-1)^{\oplus2}
 \longrightarrow\mathcal O\longrightarrow0
\]
by~$\C_w$, pulling back and taking cohomology gives
\[
 0\longrightarrow\C_w\longrightarrow
 (R^1\pi_*u^*K_{\mathbb P^1})\otimes\C_w
 \longrightarrow(R^1\pi_*u^*\mathcal O(-1)^{\oplus2})\otimes\C_w
 \longrightarrow0.
\]
Here the first term denotes the constant line bundle, since a genus-zero tree has~$H^0(\mathcal O)=\C$ and~$H^1(\mathcal O)=0$. Thus
\[
 N_{0,d\beta}=\int_{M_d}\frac{e_{\rm eq}((R^1\pi_*u^*K_{\mathbb P^1})\otimes\C_w)}{-w}
 =-d^{-3}.
\]
The quotient bundle has rank~$\dim M_d=2d-2$, so only its ordinary top Chern class contributes. Equivalently, one can keep the base torus action throughout, using the natural equivariant Euler sequence. The pushforward of the top Euler class then has degree zero on a point, hence is independent of all weights. This explains the minus sign for the triangle. In both examples~$k_{p_*}=1$ and~$\operatorname{Area}(\Delta)=1$, in agreement with~\eqref{eq:universal}.

\paragraph{Bounds from disjoint pairs.}
In a regular unimodular triangulation choose a collection of internal edges such that no triangle occurs twice among the adjacent pairs, and each pair has convex union. In unimodular coordinates with endpoints~$(0,0),(1,0)$ and first opposite site~$(0,1)$, the other opposite site is~$(h,-1)$ for an integer~$h$. The segment between the two opposite sites crosses the line of the edge at~$(h/2,0)$, so convexity is equivalent to~$0\le h\le2$. The union is a unit square up to an affine lattice transformation if~$h=1$ and a width-one triangle if~$h=0,2$. Let~$\mathcal E_s,\mathcal E_t$ be the respective sets of chosen edges and put~$r_e=\e^{-t_{\beta_e}}$. At sufficiently deep heights,
\begin{equation}
 -\mathcal G_\Delta(m)\ \ge\
 \sum_{e\in\mathcal E_s}-\Li_3(-r_e)+
 \sum_{e\in\mathcal E_t}\Li_3(r_e).
 \label{eq:pairbound}
\end{equation}
Indeed, keep the chosen pairs together and take all remaining triangles separately in Theorem~\ref{prop:cuts}. Each pair has the same wall relation as in the full triangulation. An affine unimodular change preserves the sign in~\eqref{eq:heights}, since modulo two it changes~$r_1r_2$ by an affine function of the sites. Thus~\eqref{eq:stripvalue} gives the stated contributions, with strict inequality for more than one piece. Both types give positive terms.

\subsection{One hole and two rulings}\label{sec:rulings}

Let~$e_1,e_2$ be the coordinate vectors of~$\Z^2$. Triangulate the diamond with vertices~$\pm e_1,\pm e_2$ by joining them to~$0$. The four triangles are unimodular. Projecting the star of the central ray gives the fan of~$S=\mathbb P^1\times\mathbb P^1$, the surface denoted by~$S_0$ in Section~\ref{sec:resultsquad}, and the height-one lifts give~$\Xt=\operatorname{Tot}(K_S)$ with zero section~$D_0=S$. The two rulings~$\beta_1,\beta_2$ have relations~$e_i+(-e_i)-2(0)$, where the parentheses denote sites. Both signs~$\eps(\beta_i)$ are positive.

For~$M>\delta\ge0$ choose
\[
 m_0=M,\quad m_{\pm e_1}=0,\quad m_{\pm e_2}=\delta,\qquad
 t_1=t_{\beta_1}=2M,\quad t_2=t_{\beta_2}=2(M-\delta).
\]
The cell~$P_0(m)$ is the rectangle~$|s|\le M$, $|v|\le M-\delta$. The boundary function is~$H_\eta(s,v)=\max(|s|,\delta+|v|)$, so integration of sublevel areas gives
\[
 \mathcal V_{\rm trop}=\int_\delta^M4h(h-\delta)\,\dd h
 =\frac{t_1t_2^2}{4}-\frac{t_2^3}{12}.
\]
Interchanging the rulings gives the other chamber. Put~$q_i=Q^{\beta_i}=\e^{-t_i}$ and~$N_{a,b}=N_{0,a\beta_1+b\beta_2}$ in this example. Since~$k_0=4$ and each boundary site belongs to two triangles, Theorem~\ref{thm:universal} gives for sufficiently large~$t_2$
\[
 \mathcal F=\frac{t_1t_2^2}{4}-\frac{t_2^3}{12}
 -\frac{2\pi^2}{3}(M+\delta)-2\zeta(3)
 +\sum_{\substack{a,b\ge0\\a+b>0}} N_{a,b}\,q_1^a q_2^b.
\]
For example, cutting the diamond along the horizontal diameter gives two width-one triangles. Cutting along the vertical diameter exchanges the rulings. Hence~\eqref{eq:pairbound} gives
\begin{equation*}
 \mathcal G_{\diamond}(q_1,q_2)<-2\max\{\Li_3(q_1),\Li_3(q_2)\}
\end{equation*}
for sufficiently large~$t_1,t_2$. The cuts reuse triangles, so this argument does not add the bounds.

Both pieces of the horizontal cut contribute to the class~$\beta_1$. Each has primitive invariant~$-1$, so~\eqref{eq:facecoeff} gives~$n^0_{1,0}=-2$. Indeed~$f(p)=|p_2|$ exposes the first ruling. We check the first mixed term in two ways.

\paragraph{The area equation.}
Use the mirror polynomial~$\e^{c_0}+X+X^{-1}+\e^\delta(Y+Y^{-1})$, where~$c_0$ is the central log coefficient. Put~$z_1=\e^{-2c_0}$, $z_2=\e^{2\delta-2c_0}$. For small~$z_1,z_2$ the central hole has area
\[
 A=\int_{\R^2}\mathbf1_{\{2\cosh s+2\e^\delta\cosh v<\e^{c_0}\}}\,\dd s\,\dd v.
\]
Indeed strict dominance holds inside, and equality gives a zero at both arguments~$\pi$, enclosing the component. Set~$\theta_i=z_i\partial_{z_i}$ and~$\Theta=\theta_1+\theta_2$. Then
\[
 \big(\theta_i^2-z_i(4\Theta^2+2\Theta)\big)A=0\qquad(i=1,2).
\]
To see this, replace the two cosh terms by~$a_i\e^{s_i}+b_i\e^{-s_i}$ with~$(s_1,s_2)=(s,v)$ and positive~$a_i,b_i$. Write~$C=\e^{c_0}$. Translating the variables gives~$z_i=a_i b_i/C^2$. Differentiating the indicator twice gives~$\partial_{a_i}\partial_{b_i}A=\partial_C^2 A$, since~$\e^{s_i}\e^{-s_i}=1$. The boundary is compact and regular for~$C>2\sum_i\sqrt{a_i b_i}$, so the distributional derivatives may be computed in local boundary coordinates. This gives the displayed equations by the chain rule.

Write~$\tau_i=\log q_i=\log z_i+u$, where~$u=-2(M-c_0)$. The intercept~$M$ is the Ronkin average at~$(0,0)$. Expand its logarithm there and keep the constant Laurent monomials. Modulo~$(z_1^2,z_2^2)$ the quadratic and quartic terms give
\[
 u=2z_1+2z_2+12z_1z_2,\qquad q_i=z_i+2z_1z_2.
\]
Indeed the mixed quartic monomial has~$4!$ orderings and multiplier~$2/4$. By~\eqref{eq:derivseries}, $A=\tau_1\tau_2-2\pi^2/3+R(q_1,q_2)$ with~$R$ analytic and~$R(0,0)=0$. Denote the first area operator by~$L_1=\theta_1^2-z_1(4\Theta^2+2\Theta)$. In the same quotient~$L_1\tau_i=0$ and
\[
 L_1(\tau_1\tau_2)=2(\theta_1\tau_1)(\theta_1\tau_2)-8z_1(\Theta\tau_1)(\Theta\tau_2)
 =-4z_1-8z_1z_2.
\]
The operators preserve the ideal, also with logarithms adjoined. The linear terms of~$R$ are therefore~$4z_1+4z_2$ by the two equations. Since~$L_1(4z_2)=-24z_1z_2$, the mixed coefficient in~$z$ is~$32$. Returning to~$q$ gives
\[
 R=4q_1+4q_2+16q_1q_2\pmod{(q_1^2,q_2^2)}.
\]
The central charge in degree~$(1,1)$ is~$-4$, so~$N_{1,1}=n^0_{\beta_1+\beta_2}=-4$. This agrees with the base and fibre entry of~\cite[\S8.3, Table~9]{CKYZ}.

\paragraph{The stable maps.}
Every degree~$(1,1)$ map lies in~$S$ by negativity of~$K_S$. Its domain maps isomorphically onto either a smooth divisor of bidegree~$(1,1)$ or two intersecting rulings. There are at most two nonconstant components, so a genus-zero tree without markings has no stable contracted components. The universal divisor over~$|\mathcal O_S(1,1)|=\mathbb P^3$ thus parametrizes the stable maps with degree one over their moduli space. The latter is smooth, since the pullback of~$TS$ has vanishing first cohomology on each such tree. There are no automorphisms.

The obstruction bundle~$E$ on this family has fibre~$H^1(C,K_S|_C)$ at a divisor~$C$, by the splitting of the tangent bundle of~$\Xt$ along its zero section. On~$S\times\mathbb P^3$ the universal divisor sequence twisted by~$K_S$ has first two terms~$\mathcal O_S(-3,-3)\boxtimes\mathcal O(-1)$ and~$K_S\boxtimes\mathcal O$. Taking cohomology along~$S$ gives
\[
 0\longrightarrow E\longrightarrow\mathcal O_{\mathbb P^3}(-1)^{\oplus4}
 \longrightarrow\mathcal O_{\mathbb P^3}\longrightarrow0.
\]
Thus the virtual degree is~$\int_{\mathbb P^3}c_3(E)=-4$, accounting for the coefficient~$16$ in the area.

\section{Growth and critical values on the local quadric}\label{sec:quadric}
We return to the diamond in Section~\ref{sec:rulings}. Its single atomic mass decreases to zero as the real oval contracts. The intercept at that point gives a candidate for the radius of the series at each ratio of the two variables. We prove it is the radius by controlling the inverse coordinate for complex ratios. A second coefficient extraction then separates individual bidegrees. Finally we evaluate the limiting cost by an affine change of polygon.

\subsection{The radial function from the area of a hole}\label{sec:area}
Put~$r=\e^{s/2}>0$ and~$c_*=2+2r$. For~$c>c_*$ set
\begin{align*}
 M(c,r)&=\av_{\theta,\phi}\log(c-2\cos\theta-2r\cos\phi),\\
 A(c,r)&=\big|\{(u,v)\in\R^2:2\cosh u+2r\cosh v<c\}\big|,
 \qquad q=\e^{-2M(c,r)} .
\end{align*}
The average uses normalized angular measure on each circle. For the mirror
$c-X-X^{-1}-r(Y+Y^{-1})$ these are the central Ronkin intercept and the central hole area. Strict dominance holds inside the displayed region, and the positive real zero bounds it. Changing signs of the arguments leaves both quantities unchanged. At~$c=c_*$ the real oval contracts to~$(X,Y)=(1,1)$, an ordinary node since the quadratic part in logarithmic coordinates is~$-u^2-rv^2$. For large~$c$, differentiating the formula of Section~\ref{sec:rulings} in~$M$ and using Theorem~\ref{thm:plans} gives
\begin{equation}
 A=(2M)(2M-s)-2\pi^2/3-2\sum_{n\ge1} n B_n(\e^s)q^n,\qquad
 B_n(v)=\sum_{a+b=n}N_{a,b}v^b .
 \label{eq:A}
\end{equation}
Here~$n$ runs over positive integers, and~$a,b$ are nonnegative. The four boundary intercepts are~$0,0,\log r,\log r$ at~$\pm e_1,\pm e_2$, respectively. The two signs of the curve variables are positive. The first term is the area of the central rectangle. Each of the four incident triangles subtracts~$\pi^2/6$. This calculation holds for either ordering of the rulings, since the derivative of the tropical volume is the area of the rectangle in both cases.

The critical intercept is~$M_*=\lim_{c\downarrow c_*}M(c,r)=\mathcal K(s)/2$. In fact averaging first over~$\theta$ by Jensen's formula gives
\begin{equation*}
 M_*=\frac4\pi\int_0^{\pi/2}\operatorname{arsinh}(\sqrt r\sin v)\,\dd v .
\end{equation*}
Differentiating the integral with respect to~$\sqrt r$ gives~$\arctan(\sqrt r)/\sqrt r$ before the prefactor, and the integral vanishes at~$r=0$. This recovers the period in~\cite[(3.64), Appendix B]{KMZ}. Write~$q_*(s)=\e^{-\mathcal K(s)}$.

\begin{lemma}\label{lem:Y}
Put~$D=c^2-4(1-r)^2$ and write a prime for~$\partial_c$ at fixed~$r$. As a germ near~$q=0$,
\begin{equation}
 Y(q,r^2):=1-\sum_{n\ge1}n^3 B_n(r^2)q^n
      =\frac{c}{D(D-16r)M'(c,r)^3}.
 \label{eq:Y}
\end{equation}
\end{lemma}
\begin{proof}
Let~$H(x)=\pi^{-1}\int_0^1[\xi(1-\xi)(1-x\xi)]^{-1/2}\dd\xi$.
For~$\lambda=16r/D$,
\begin{equation*}
 M'=D^{-1/2}H(\lambda),\qquad
 A'=4\pi D^{-1/2} H(1-\lambda).
\end{equation*}
Indeed let the ordered roots be~$a_1=-2,a_2=2,a_3=c-2r,a_4=c+2r$.
The derivative of~$M$ is~$1/\pi$ times the integral of
$\dd t/\sqrt{|\prod_j(t-a_j)|}$ from~$a_1$ to~$a_2$, by angular integration. That of~$A$ is four times the integral from~$a_2$ to~$a_3$, by putting~$t=2\cosh u$ in the first quadrant. The substitution
$\xi=(a_3-a_1)(t-a_2)/((a_3-a_2)(t-a_1))$
maps the middle interval to~$(0,1)$ and the first to~$(-\infty,0)$, where one further sets~$\xi=-v/(1-v)$.

Expansion under the integral gives the Gauss equation
$(x(1-x)H')'=H/4$ in its argument. The second solution~$H(1-x)$ has leading term~$\pi^{-1}\log(1/x)$ as~$x\downarrow0$, by integrating near~$\xi=1$. More precisely, reduction of order gives
\begin{equation*}
 H(1-x)=H(x)\left(c_0+c_1\int_{1/2}^x\frac{\dd y}{y(1-y)H(y)^2}\right).
\end{equation*}
This integral is~$\log x$ plus a holomorphic function near zero. Thus
\begin{equation*}
 \frac{\dd}{\dd x}\frac{H(1-x)}{H(x)}
 =-\frac{1}{\pi x(1-x)H(x)^2}.
\end{equation*}
Differentiating~$A_M=4\pi H(1-\lambda)/H(\lambda)$ now gives
$A_{MM}/8$ equal to the right side of~\eqref{eq:Y}. The left side follows from~\eqref{eq:A}.
\end{proof}
The algebraic discriminant here is~$D(D-16r)/c^4$. Compare the radial sum of the Yukawa couplings in~\cite[(4.14)--(4.16)]{HM} at~$(z_1,z_2)=(c^{-2},r^2c^{-2})$ with the sign reversed and divided by~$(cM')^3$.

\subsection{Inversion for complex parameters}\label{sec:complex}
The parameters in~\eqref{eq:Y} are~$q$ and~$r^2$. To use Cauchy's formula twice we need a radius bound for all arguments of~$r^2$ and a strict improvement away from the positive axis. For complex~$r\ne0$ put
\begin{equation*}
 J_r=[-2,2]+r[-2,2]\subset\C,\qquad
 W(c,r)=\exp\av_{\theta,\phi}\log(c-2\cos\theta-2r\cos\phi)
 \quad(c\notin J_r).
\end{equation*}
Continue the branch from~$W\sim c$ at infinity. The winding number along any loop in the exterior is the same about all points of the connected set~$J_r$. Hence the exponential is single valued. Its logarithmic derivative~$M'$ never vanishes there. Indeed all~$c-2\cos\theta-2r\cos\phi$ lie in an open half-plane through zero by strict separation, and the reciprocals lie in the conjugate half-plane. The log modulus extends continuously to~$J_r$, jointly with~$r$. To see this, the mass within distance~$\epsilon$ of any point is~$O(\sqrt\epsilon)$ uniformly, by fixing~$\phi$ and integrating the arcsine density. Summing over dyadic annuli gives uniform integrability of the logarithmic singularity.

\begin{lemma}\label{lem:arc}
For~$\sigma=\log|r|^2$ and~$c\in J_r$,
\begin{equation*}
 \log|W(c,r)|\le \mathcal K(\sigma)/2 .
\end{equation*}
The inequality is strict for nonreal~$r$. For positive~$r$ equality occurs only at~$c=\pm(2+2r)$.
\end{lemma}
\begin{proof}
Let~$X$ have density~$\rho(x)=(\pi\sqrt{4-x^2})^{-1}$ on~$(-2,2)$, extended by zero. For~$a>0$ the function
$\mathbb E\log(a+|u-X|)$ is even and strictly increasing for~$0<u<2$.
Indeed its derivative is
\begin{equation*}
 \int_0^\infty \frac{\rho(u-t)-\rho(u+t)}{t+a}\,\dd t .
\end{equation*}
With denominator~$t$ this integral is zero. It is the principal value of the arcsine transform, as follows by taking real parts of
$\mathbb E(z-X)^{-1}=1/\sqrt{z^2-4}$ from the upper half-plane. This transform follows by the substitution~$X=2\cos\theta$ and residues. The density difference is negative on~$(0,2-u)$ and nonnegative thereafter. The increasing multiplier~$t/(t+a)$ therefore makes the integral strictly positive.

For~$c=u+rv$ with~$u,v\in[-2,2]$, bound the log modulus by
$\mathbb E\log(|u-X|+|r|\,|v-X'|)$ with~$X'$ an independent copy. The triangle inequality is strict almost surely for nonreal~$r$. Applying the preceding observation twice gives the maximum at~$u=v=2$. For positive~$r$, equality requires the two endpoints to have matching signs.
\end{proof}

Write~$W_{\max}(r)=\max_{c\in J_r}|W(c,r)|$. For every~$|w|>W_{\max}(r)$ there is exactly one exterior solution of~$W(c,r)=w$. Indeed solutions over compact subsets of this exterior range stay in a compact subset of~$\C\setminus J_r$ by continuity and the behavior at infinity. Their number is locally constant by nonvanishing of~$M'$, and is one for large~$|w|$. Since~$W$ is odd in~$c$ and even in~$r$ by symmetry, the right side of~\eqref{eq:Y} defines a holomorphic function of~$q=w^{-2}$ on~$|q|<W_{\max}(r)^{-2}$, including zero. The germ agrees for all complex~$r\ne0$ by analytic continuation of the coefficients at infinity. The factors~$D,D-16r$ can vanish only at points~$\pm2\pm2r$ of~$J_r$.

In particular for~$s$ real in a compact interval and~$v=\e^{s+\ii\theta}$, the radius in~$q$ is at least~$q_*(s)$, and exceeds it uniformly when~$\epsilon\le|\theta|\le\pi$, for any~$\epsilon>0$. Continuity of~$W_{\max}(r)$ follows from the fixed compact parametrization of~$J_r$. For positive~$r$ the inverse also continues across the circle except possibly at~$q=q_*(s)$. Indeed near a point of that circle different from~$q_*(s)$, the exterior solutions cannot approach~$J_r$ by Lemma~\ref{lem:arc}. At the two endpoints the limiting values of~$W$ are~$\pm\e^{\mathcal K(s)/2}$, by dominated convergence of the bounded arguments. The implicit function theorem thus gives the extension, also for nearby complex parameters.

\subsection{Two coefficient extractions}\label{sec:growth}
\begin{lemma}\label{lem:transfer}
For~$s$ in a small complex neighbourhood of any compact real interval, with~$\mathcal K$ continued from that interval,
\begin{equation}
 B_n(\e^s)=-\frac{\pi^2\e^{n\mathcal K(s)}}{n^3(\log n)^2}(1+o(1))
 \label{eq:transfer}
\end{equation}
uniformly as~$n\to\infty$.
\end{lemma}
\begin{proof}
Set~$z=q/q_*(s)$, $w=1-z$, $h=c-c_*$ and~$\alpha=1/(2\pi\sqrt r)$,
where~$r=\e^{s/2}$. Use the branches continued from positive~$h,r$.
From the logarithmic expansion in Lemma~\ref{lem:Y}, as~$h\to0$ in any fixed sector~$|\arg h|\le\pi-\epsilon$,
\begin{equation*}
 M'=\tfrac{\alpha}{2}\log(1/h)+O(1),\qquad
 w=1-\e^{-2(M-M_*)}=\alpha h\log(1/h)+O(h).
\end{equation*}
The integration constant~$M_*=\mathcal K(s)/2$ continues holomorphically, since the logarithmic expansion is integrable, with coefficients analytic near each positive~$r$. All estimates are uniform on compact parameter sets after shrinking the neighbourhood.

For a fixed~$0<\epsilon<\pi/4$ and~$|\arg w|\le\pi-2\epsilon$, let~$L=\log(1/w)$. For a sufficiently large fixed~$C$, on the circle about~$h_0=w/(\alpha L)$ of radius~$C|h_0|\log|L|/|L|$ we have~$\log(1/h)=L+O(\log|L|)$. Choose the parameter neighbourhood so~$|\arg\alpha|<\epsilon/2$. For small~$|w|$ this circle lies in the preceding sector. Comparing with the linear equation~$\alpha L h=w$ by Rouch\'e's theorem gives a single simple root
\begin{equation*}
 h=\frac{w}{\alpha L}\left(1+O\left(\frac{\log|L|}{|L|}\right)\right).
\end{equation*}
It is the required branch by real inversion and then continuation. Formula~\eqref{eq:Y}, with~$D-16r=h(2c_*+h)$, gives
\begin{equation}
 Y(q_*(s)z,\e^s)=\frac{\pi^2}{wL^2}
 \left(1+O\left(\frac{\log|L|}{|L|}\right)\right).
 \label{eq:local}
\end{equation}

These functions are holomorphic in a common indented disc~$|z|<1+\eta$, $z\ne1$, $|\arg(1-z)|<\pi-2\epsilon$ for some~$\eta>0$. Indeed on the closed unit disc outside a smaller neighbourhood of~$1$ the exterior inverses of Section~\ref{sec:complex} extend to an open neighbourhood by compactness and the implicit function theorem, using the germ at zero there. Take finitely many overlapping patches. They agree with one another and the sectorial root on the inside overlaps for real parameters, hence also after a small complex perturbation by uniqueness. Shrinking~$\eta$ and the parameter neighbourhood gives the assertion.

For precision, apply Cauchy's coefficient formula on a contour indented around~$1$ at distance~$1/n$, with straight sides
$\arg(1-z)=\pm\omega$, $\pi/2<\omega<\pi-2\epsilon$, out to a circle of radius~$1+\eta/2$ about zero. In the variable~$u=n(1-z)$, on~$1\le |u|\le(\log n)^2$, \eqref{eq:local} divided by~$n/(\log n)^2$ equals~$(\pi^2+o(1))/u$ uniformly. The Cauchy kernel tends to~$\e^u$ and decays exponentially in~$|u|$ on the straight sides. The longer parts give~$o((\log n)^{-2})$ by the same decay and the bound~$O(1/|1-z|)$ near~$1$. The limiting Hankel integral of~$\e^u/u$ divided by~$2\pi\ii$ is one by residues. This proves~\eqref{eq:transfer} by~\eqref{eq:Y}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growth}]
Take~$s=s_p$ in Cauchy's formula
\begin{equation*}
 N_{a,b}=\frac{\e^{-bs}}{2\pi}\int_{-\pi}^{\pi}
 B_n(\e^{s+\ii\theta})\e^{-\ii b\theta}\,\dd\theta .
\end{equation*}
Outside a fixed small interval around zero, the strict radius improvement and Cauchy's estimate for~\eqref{eq:Y} give an exponentially smaller contribution. Inside, Lemma~\ref{lem:transfer} applies and
\begin{equation*}
 \mathcal K(s+\ii\theta)-\mathcal K(s)-\ii p\theta
 =-\tfrac12 \mathcal K''(s)\theta^2+O(|\theta|^3).
\end{equation*}
The real part is at most~$-c_0\theta^2$ for a uniform~$c_0>0$. Scaling by~$\sqrt n$ and integrating the Gaussian gives the factor
$(2\pi n\mathcal K''(s))^{-1/2}$. This proves~\eqref{eq:asym} for~$N_{a,b}$. In M\"obius inversion all terms with cover index~$k\ge2$ have the same~$p$ and total degree at most~$n/2$. They contribute~$O(n\e^{nS(p)/2})$ by the uniform bound just obtained, enlarged to cover bounded degrees. This proves the claim for~$n^0_{a,b}$.
\end{proof}

\begin{proof}[Convergence in Theorem~\ref{thm:values}]
The radius follows from~\eqref{eq:transfer}. At a fixed real~$s$, put~$p_0=\mathcal K'(s)$. On a compact interval about~$p_0$ inside~$(0,1)$ one has
$S(p)+ps-\mathcal K(s)\le-c_1(p-p_0)^2$ for some~$c_1>0$, by strict concavity and~$S''(p)=-1/\mathcal K''(s_p)$. Hence summing~\eqref{eq:asym} over those~$b$ gives a bound~$O(n^{-3}(\log n)^{-2})$ on the sum of~$|N_{a,b}|\e^{bs-n\mathcal K(s)}$, since the Gaussian sum is~$O(\sqrt n)$.

For the two tails use the uniform bound on the circle~$|v|=\e^{s'}$ in Section~\ref{sec:complex}. For any fixed~$\eta'>0$, a Cauchy estimate first in~$q$ and then in~$v$ gives
\begin{equation*}
 |N_{a,b}|\le C_{s',\eta'}\exp\{n(\mathcal K(s')+\eta')-bs'\}.
\end{equation*}
Take~$s'$ slightly above~$s$ for the upper tail in~$p$, slightly below for the lower, then~$\eta'$ sufficiently small. Both weighted tails are exponentially small, even at the axes. The bound is summable after multiplication by~$n^2$. M\"obius inversion and the cover expansion preserve this absolute summability. Indeed~$x^a y^b\le\rho^n$ for~$\rho=\max(x,y)<1$ at the endpoint, and the extra cover sum after two derivatives is bounded by~$\sum_{k\ge1}k^{-1}\rho^{k-1}$. This proves the claimed convergence. The order two is sharp. Indeed~\eqref{eq:transfer} shows that~$\sum_n n^3|B_n(\e^s)|q_*(s)^n$ diverges by comparison with~$\sum_{n\ge2}(\log n)^{-2}$. Thus the third radial logarithmic derivative fails to be absolutely summable in either expansion.
\end{proof}

\subsection{The cost at the conifold}\label{sec:cost}
\begin{proof}[Evaluation in Theorem~\ref{thm:values}]
Let~$\delta=s/2=\log r\ge0$. On the diamond with vertices~$\pm e_1,\pm e_2$, the boundary maximum is~$H(u,v)=\max(|u|,\delta+|v|)$. For~$c>c_*$ the mirror in Section~\ref{sec:area} stays smooth, since a torus singularity requires~$c=\pm2\pm2r$. Its boundary intersections remain transverse since every side is primitive. Hence the simple Harnack property persists from large~$c$ by smooth deformation of the compactified real curve with its boundary points, as in the proof of Lemma~\ref{lem:chamber}. The calibration in Section~\ref{sec:calibration} therefore applies. Along this real path~$\partial_M\F=A$, by comparison of optimizing plans at neighbouring intercepts and continuity of the areas. In particular
\begin{equation}
 \F(M)=P(M,\delta)+\mathcal G_{\diamond}(\e^{-2M},\e^{-2M+2\delta}),\qquad
 P=\frac{u v^2}{4}-\frac{v^3}{12}-\frac{2\pi^2}{3}(M+\delta)-2\zeta(3),
 \label{eq:diamond}
\end{equation}
where~$u=2M$, $v=2(M-\delta)$. Indeed this is the formula of Section~\ref{sec:rulings} at large~$c$. Both sides are real analytic for~$c>c_*$ by the area integral, Lemma~\ref{lem:Y} and the convergence part of Theorem~\ref{thm:values}.

At~$M=M_*$ the optimal value is~$-C^0_\Delta(H)$. To see this without assuming smoothness at the node, take~$M\downarrow M_*$. The maximizing mass~$A$ tends to zero. The restriction of each maximizing plan to its continuous targets is feasible for~$C^0_\Delta(H)$. Its remaining payoff is at most~$MA$ since~$H\ge0$ and the atom is at the origin. The reverse bound follows by taking zero mass. The finite convex value is continuous in~$M$.

Use the affine map from the unit square to the diamond given by
\begin{equation*}
 (0,0)\mapsto e_1,\quad (1,0)\mapsto e_2,\quad
 (0,1)\mapsto -e_2,\quad (1,1)\mapsto -e_1 .
\end{equation*}
Its absolute determinant is two. By Lemma~\ref{lem:scale} the square has heights~$(0,\delta/2,\delta/2,0)$. Subtracting the affine function~$\delta(p_1+p_2)/2$ gives~$(0,0,0,-\delta)$. Restoring it adds~$\pi^2\delta/2$ to the cost by translation of the source. The resolved conifold formula~\eqref{eq:stripvalue} gives
\begin{equation*}
 -C^0_\Delta(H)
 =4\left(\pi^2\delta/6-\zeta(3)+\Li_3(-\e^{-\delta})-\pi^2\delta/2\right).
\end{equation*}
The value at~$\delta=0$ follows by continuity, since the cost changes by at most the total mass times the uniform change of the maximum. At~$M_*$, $(u,v)=(t_1,t_2)$. Subtracting~$P$ in~\eqref{eq:diamond} proves~\eqref{eq:value}.

Finally~$A\to0$ and~$A_M=A'/M'\to0$ since~$A'\to\pi/\sqrt r$ while~$M'$ diverges by Lemma~\ref{lem:Y}. Take the limit in~\eqref{eq:A} and in its derivative at fixed~$s$, using the absolute summability just proved. This gives~\eqref{eq:moments} after summing the covers.
\end{proof}

\paragraph{Truncation at the critical point.}
The convergence of the second moment is particularly slow. For~$j=0,1,2$ and an integer cutoff~$D\ge1$ write
\begin{equation*}
 L_j(D,s)=\sum_{a+b>D}(a+b)^j n^0_{a,b}\Li_{3-j}(u_{a,b})
\end{equation*}
with the endpoint weights of~\eqref{eq:moments}. For each fixed real~$s$ we have
\begin{equation}
 L_j(D,s)\sim
 \begin{cases}
 -\pi^2 D^{j-2}/\big((2-j)(\log D)^2\big),&j=0,1,\\
 -\pi^2/\log D,&j=2 .
 \end{cases}
 \label{eq:quadtail}
\end{equation}
Indeed, truncating in total degree after expanding the covers gives the tail~$\sum_{n>D}n^j B_n(\e^s)q_*(s)^n$. Its asymptotics follow by~\eqref{eq:transfer} and integral comparison. The difference comes from covers with~$a+b\le D<k(a+b)$. For these~$k\ge2$ and~$(k-1)(a+b)>D/2$. With~$\rho=\max(\e^{-t_1},\e^{-t_2})<1$ we have~$u_{a,b}^{k-1}\le\rho^{D/4}\rho^{(k-1)/2}$. Summing the geometric majorant against~$(a+b)^j|n^0_{a,b}|u_{a,b}$ gives an exponentially small difference.

\paragraph{Comparison with the matrix model.}
Assume~$s\ge0$. We use the arXiv numbering of Kashaev, Mari\~no and Zakany~\cite{KMZ}. Their variables are~$\xi=-s/4$, $m=\e^{4\xi}$ and~$t=t_2=-C_1(\xi)$, exchanging the rulings. By their (3.43)--(3.44) the large-radius normalization is
\begin{equation*}
 F_0(t,m)=t^3/6-(\log m)t^2/4+\mathcal G_{\diamond}(\e^{-t},m\e^{-t}).
\end{equation*}
To check the normalization to all orders, put~$z=r^2/c^2$ in their (3.45)--(3.46). With~$\lambda$ as in Lemma~\ref{lem:Y} and their elliptic integral~$\mathbf K(x)=\pi H(x)/2$, the identity
$H(\lambda/(\lambda-1))=\sqrt{1-\lambda}\,H(\lambda)$ follows by reflecting the integration variable. The derivatives become~$t_z=-cM'/z$ and~$\partial_z\partial_t F_0=-cA'/(4z)$ at fixed mass. Hence~$\partial_t F_0=A/2+\pi^2/3$ by matching the large-radius polynomial. Equation~\eqref{eq:A} and the zero constant term of the large-radius instanton sum give the stated normalization.

At the conifold, \eqref{eq:value} gives precisely
\begin{equation*}
 F_0(t,m)-\pi^2t/3=-16\pi^4 A_0(\xi),\qquad
 A_0(\xi)=\frac{\zeta(3)-2\Li_3(-\e^{2\xi})}{8\pi^4}.
\end{equation*}
This is the prediction obtained by setting their (3.59) to zero as in (3.65) and using (3.23). Solving for~$A_0$ gives the opposite overall sign to the one printed in (3.66) of arXiv v2. Also~$\partial_t F_0=\pi^2/3$ at fixed~$m$ there by~\eqref{eq:A}, as predicted in (3.61). For~$s=0$, the cost is~$7\zeta(3)$, twice the nodal Ronkin volume found by Zahabi~\cite[Proposition 3.19]{Z}.

\section{Cyclic resolutions and their area polynomials}\label{sec:fan}
We specialize to~$\Delta_g$ of Section~\ref{sec:main}. Here~$B$ and~$C$ denote the two individual vertices specified there. The full boundary set is~$\{B,C,p_{g+1}\}$. The three exterior heights are zero. From here through Section~\ref{sec:mixed} we use~$m$ for the vector of interior heights and~$b$ for the vector of interior log coefficient magnitudes. The general toric symbols~$L,E,Q^\beta$ will be used through their coordinates in the Mori basis. In particular~$Q(t)$ below is the vector of quadratic forms in~\eqref{eq:quadratic}.

\subsection{The fan and the intersection numbers}
For~$r\in\mathcal A$ use~$D_r$ also for its class in~$H^2(X_g;\Z)$, and put~$E_i=D_{p_i}$ for~$1\le i\le g$. We write~$\int_{E_i}\alpha=\int_{E_i}\iota_i^*\alpha$ for the inclusion~$\iota_i\colon E_i\hookrightarrow X_g$. These~$E_i$ are compact since their rays lie over interior points.

\begin{lemma}\label{lem:fan}
The fan~\eqref{eq:fan} gives a smooth noncompact semiprojective Calabi--Yau threefold~$X_g$ and a crepant resolution~$\pi_g$ with integral Mori basis~\eqref{eq:basis}. In particular, $E_i\cdot\beta_j=-K_{ij}$. If~$H_j\in H^2(X_g;\Z)$ are defined by~$H_j\cdot\beta_k=\delta_{jk}$ (Kronecker delta), then for~$u\in\C^g$,
\begin{equation}
 L(u):=\sum_{j=1}^g u_jH_j\,,\qquad \frac12\int_{E_i}L(u)^2=Q_i(u)\,.\label{eq:intersection}
\end{equation}
\end{lemma}
\begin{proof}
The lifted vertices of each small triangle have determinant of absolute value one. The three outer lifts span a sublattice of index~$2g+1$. In their ordered basis~$(B,C,p_{g+1})$, the lift of~$p_1$ has coordinates~$(g,g,1)/(2g+1)$. Its class generates the quotient lattice, and multiplying by~$-2$ gives the specified weights modulo~$2g+1$. The three sides are primitive. The triangles in~\eqref{eq:fan} form a regular triangulation. Indeed the wall relations given below pair strictly negatively with any heights~$m$ with~$Km>0$ and zero boundary heights. This is the strict upper convexity test across every interior edge. Thus Lemma~\ref{lem:geometry} applies. The lattice calculation identifies the affine cone with the specified quotient. Its action preserves the volume form since the weights sum to~$2g+1$.

We first work with integral relations on the rays. Those in~\eqref{eq:basis} form a basis by eliminating the coefficients of~$p_{g+1},\ldots,p_2$ in that order, leaving the independent triple~$B,C,p_1$. The wall relations at the interior edges~$Bp_i$ and~$Cp_i$ are both~$\beta_i$, while~$p_ip_{i+1}$ gives
\begin{equation}
 B+C-(2i+1)p_i+(2i-1)p_{i+1}=\sum_{j=1}^i(2j-1)\beta_j\,.\label{eq:wall}
\end{equation}
In each case the two opposite rays have coefficient one. This is the normalization by intersection with the wall curve, since the corresponding divisors meet it transversely once in smooth charts.

We can now use the integral identification in~\cite[\S2.1]{FL} stated in Section~\ref{sec:main}. The coefficients at~$p_i$ give~$E_i\cdot\beta_j=-K_{ij}$. Since the support is convex and full-dimensional, the wall criterion in~\cite[Theorem 1.6 and Proposition 1.11]{CV} gives the asserted Mori cone. Every nonnegative integral combination of the basis curves is an effective cycle.

The star of~$p_1$ gives a smooth complete surface fan with three rays, so~$E_1\simeq\mathbb P^2$. The restriction of~$L(u)$ has degree~$u_1$ on a line. For~$i>1$ the smooth complete surface~$E_i$ has four rays, hence Picard rank two. Take~$F=D_B|_{E_i}$ and~$S=D_{p_{i+1}}|_{E_i}$. They meet once, and the coefficients in~$\beta_i$ and~\eqref{eq:wall} give~$F^2=0$ and~$S^2=2i-1$. The intersection matrix is nonsingular. Pairing with~$F,S$ now gives
\begin{equation*}
 L(u)|_{E_i}=u_i S+\left(\sum_{j<i}(2j-1)u_j\right)F\,.
\end{equation*}
Squaring proves~\eqref{eq:intersection}.
\end{proof}

We record explicit representatives of the nef basis. For~$1\le j\le g$ and either~$T=B$ or~$T=C$,
\begin{equation}
 H_j=\sum_{k=j+1}^{g+1}(k-j)D_{p_k}
 =(2j-1)D_T+\sum_{k=1}^{j-1}(j-k)D_{p_k}
 \quad\text{in }H^2(X_g;\Z)\,.\label{eq:nef}
\end{equation}
Pairing either expression with each~$\beta_\ell$ gives~$\delta_{j\ell}$. For every maximal cone one can thus represent~$H_j$ by a nonnegative integral divisor using only rays outside the cone. The first expression works on~$BCp_1$ and on the triangles with horizontal edge~$p_ip_{i+1}$ for~$i<j$. For~$i\ge j$ use the second expression with~$T$ the off-axis vertex absent from the triangle.

\subsection{The classical polynomial}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By the wall computation, the minimum wall distance is~$\min_i t_i$. The argument by segments in Lemma~\ref{lem:geometry} shows that every~$d_{\tau s}(m)$ is at least this minimum. Conversely each wall distance is one such~$d_{\tau s}(m)$. The condition on~$\delta(m)$ is therefore exactly the required deep chamber, without bounds on ratios. The signs~$(-1)^{r_1r_2}$ are negative only at~$C$, whose charge is~$d_1$. The first interior vertex belongs to three triangles, each subsequent one to four. Thus the linear term of~\eqref{eq:universal} is~$-m\cdot\kappa$, and~$|\Delta_g|=(2g+1)/2$.

To compute~$\mathcal V_{\rm trop}$, set~$m_{g+1}=0$, $s_0=-2m_1$ and~$s_i=m_i-m_{i+1}$ for~$1\le i\le g$. In coordinates~$x=(s,y)$ put~$v=y+s/2$ and~$\ell_i(s)=m_i+(i-\tfrac12)s$. Then
\[
 T_m(s,y)+s/2=\max\{|v|,\ell_1(s),\ldots,\ell_{g+1}(s)\}.
\]
The successive lines meet at~$s_i$ and~$\ell_1(s_0)=0$. The lengths~$s_i-s_{i-1}=t_i$ are positive. In the cell of~$p_i$ for~$i\le g$ one has~$s_{i-1}\le s\le s_i$ and~$|v|\le\ell_i(s)$. Since~$\ell_i(s_{i-1})=\sum_{j<i}(j-\tfrac12)t_j$,
\[
 \partial_{m_i}\mathcal V_{\rm trop}
 =|P_{p_i}(m)|=2\int_{s_{i-1}}^{s_i}\ell_i(s)\,\dd s=Q_i(t).
\]
Homogeneity gives~$\mathcal V_{\rm trop}=\tfrac13m\cdot Q(t)$. Substitution in~\eqref{eq:universal} proves both formulas.
\end{proof}

The polynomial has no quadratic term. It is unique since a polynomial tending to zero along every positive ray vanishes identically. Explicitly,
\[
 (K^{-1})_{ij}=\frac{(2\min\{i,j\}-1)(g+1-\max\{i,j\})}{2g+1}\,.
\]
Indeed each column is piecewise affine in~$i$. Multiplication by~$K$ gives zero away from~$i=j$ and one at~$i=j$, including the first and last rows.

\paragraph{Extracting the invariants.}
For~$\mathbf y=(y_1,\ldots,y_g)$ with~$y_j=\e^{-t_j}$ and~$t_j>T_g$ set
\[
 \mathcal R(\mathbf y)=\F(-K^{-1}\log\mathbf y)-P_g(-\log\mathbf y)\,.
\]
The convergent expansion in~\eqref{eq:main} extends~$\mathcal R$ holomorphically to a polydisc about zero by absolute convergence of the trilogarithm series. Write~$[\mathbf y^d]$ for the coefficient of~$\prod_j y_j^{d_j}$. Then
\begin{equation}
 \GW_d=(-1)^{d_1}[\mathbf y^d]\mathcal R(\mathbf y)\,,\qquad
 n_d^0=\sum_{k\mid d}\frac{\mu(k)}{k^3}\GW_{d/k}\,.\label{eq:recover}
\end{equation}
Indeed the $k$th cover of degree~$d/k$ carries the sign~$(-1)^{d_1}$. The second identity is M\"obius inversion of~\eqref{eq:gv}, with~$\mu$ the arithmetic M\"obius function characterized by~$\sum_{k\mid n}\mu(k)=\mathbf1_{\{n=1\}}$ for~$n\ge1$.

\subsection{The real mirror curve}\label{sec:ronkin}
We use a normalization convenient for real integration. To pass from the general sign distribution to this one multiply the sign at~$r$ by~$(-1)^{g+r_1+gr_2}$. This is an overall sign and two changes of angular origin. Write~$\alpha_r$ for the signed coefficient after this change. Its logarithmic magnitude~$c_r=\log|\alpha_r|$ is unchanged. Put~$b_i=c_{p_i}$.
For~$b=(b_1,\ldots,b_g)\in\R^g$ set~$b_{g+1}=0$ and define
\begin{equation}
 s_0=-2b_1\,,\qquad s_i=b_i-b_{i+1}\ (1\le i\le g)\,,\qquad
 \delta=\min_{1\le i\le g}(s_i-s_{i-1})=\min_i(Kb)_i\,.\label{eq:break}
\end{equation}
The breakpoints~$s_i$ and the lines~$\ell_i(s)=b_i+(i-\tfrac12)s$ are defined for every~$b$. For the following curve construction we require~$\delta$ sufficiently large in terms of~$g$. For~$X,Y\in\C^*=\C\setminus\{0\}$ define
\begin{equation}
 R(X)=\sum_{i=1}^{g+1} \alpha_{p_i} X^{i-1}\,,\qquad
 \alpha_{p_i}=(-1)^{g+1-i}\e^{b_i}\,,\qquad
 f(X,Y)=Y+(XY)^{-1}+R(X)\,.\label{eq:curve}
\end{equation}
We suppress the dependence on~$b$ in~$R,f$ and in the functions and regions constructed from them. Use logarithmic coordinates~$x=(s,y)=(\log|X|,\log|Y|)$ and the shear~$v=y+s/2$, which preserves area. For~$X=\e^{s+\ii\theta}$ with~$\theta\in\R/2\pi\Z$, let~$U(s,\theta)$ be the logarithm of the larger modulus of the two roots of
\begin{equation*}
 w+w^{-1}=-\sqrt X\,R(X)\,.
\end{equation*}
Changing the square root only negates both roots. Their product is one, so~$U\ge0$. Write~$U_0(s)=U(s,0)$ and~$U_\pi(s)=U(s,\pi)$. On the real axis,
\begin{equation}
 U_0(s)=\ac\!\left(\max\{1,\tfrac12\e^{s/2}|R(\e^s)|\}\right)\,.\label{eq:ac}
\end{equation}
Here~$\ac$ is the nonnegative real inverse of~$\cosh$. For any angle~$\phi$ we write~$\av_\phi H=(2\pi)^{-1}\int_0^{2\pi}H(\phi)\,\dd\phi$.

\begin{lemma}\label{lem:roots}
For~$0<\eta\le4$, the polynomial~$XR(X)^2-\eta$ has~$2g+1$ distinct positive roots. The set~$\{s:U_0(s)>0\}$ consists of~$g$ bounded intervals~$I_i$ containing~$(s_{i-1}+s_i)/2$ in order, and a right half-line~$I_{g+1}$. For every~$s$, the function~$U(s,\theta)$ is strictly increasing on~$[0,\pi]$, with~$U_\theta>0$ on~$(0,\pi)$. It is harmonic in~$(s,\theta)$ there, extends harmonically across~$\theta=\pi$, and satisfies~$U_\theta(s,\pi)=0$.
\end{lemma}
\begin{proof}
The logarithmic magnitudes of the terms of~$\sqrt X\,R(X)$ are the lines~$\ell_i(s)=b_i+(i-\tfrac12)s$. Adjacent lines cross at~$s_i$ and~$\ell_1(s_0)=0$. At each indicated midpoint the corresponding line exceeds all others by at least~$\delta/2$, and is at least~$\delta/4$ above zero. The dominant magnitude less the sum of the other horizontal magnitudes is therefore at least~$\e^{\delta/4}(1-g\e^{-\delta/2})>2$. At~$s_g+\delta$ the last term also dominates. Thus the real values at the~$g+1$ tests alternate in sign and exceed two in modulus. Between successive tests there is a zero of~$R$. Starting from~$X=0$, we obtain one root of~$XR^2-\eta$ before the first test and two between every successive pair. This exhausts the degree and proves simplicity, including at~$\eta=4$.

Jensen's formula on the unit circle, applied to the quadratic in~$w$ and then paired at angles~$\phi$ and~$\phi+\pi$, gives
\begin{equation}
 U(s,\theta)=\av_\phi\log|\sqrt X\,R(X)+2\cos\phi|
 =\tfrac12\av_\phi\log|XR(X)^2-4\cos^2\phi|\,.\label{eq:paired}
\end{equation}
For almost every~$\phi$ the last polynomial factors into monic linear factors with positive roots~$r$. Each~$\log|\e^{s+\ii\theta}-r|$ is harmonic off its zeros and has angular derivative~$r\e^s\sin\theta/|\e^{s+\ii\theta}-r|^2$. On compact subsets away from the positive ray these derivatives and higher derivatives are uniformly bounded since all roots stay bounded. This proves the assertions, using continuity of the root moduli at the endpoints.
\end{proof}

\paragraph{Genus of the mirror curve.}
The ordinary genus used here is that of the smooth projective model of~$f=0$. With~$w_0=X(2Y+R(X))$ its function field is given by
\[
 w_0^2=X\big(XR(X)^2-4\big)\,.
\]
Indeed~$Y=(w_0/X-R(X))/2$. Lemma~\ref{lem:roots} gives~$2g+1$ simple positive roots of the second factor. Together with zero these are the~$2g+2$ branch points of the double cover of~$\mathbb P^1$ with coordinate~$X$. The degree is even, so infinity is unramified. Riemann--Hurwitz gives genus~$g$.

\paragraph{The Ronkin function.}
Define~$N\colon\R^2\to\R$ by averaging~$\log|f|$ over the arguments of~$X,Y$. Jensen's formula in~$w=\sqrt X\,Y$ and the symmetry in~$\theta$ give
\begin{equation}
 N(s,y)=\av_{\theta}\av_\phi\log|f(\e^{s+\ii\theta},\e^{y+\ii\phi})|
 =-\frac{s}{2}+\frac1\pi\int_0^\pi\max\{|v|,U(s,\theta)\}\,\dd\theta\,.\label{eq:ronkin}
\end{equation}
Indeed the roots in~$w$ have log moduli~$\pm U$ and the denominator contributes~$-v$.

Let
\begin{equation*}
 \mathcal B=\{(s,y):U_0(s)<|v|<U_\pi(s)\}\,,\qquad
 \mathcal H_i=\{(s,y):s\in I_i,\ |v|<U_0(s)\}\quad(1\le i\le g+1)\,.
\end{equation*}
The log moduli~$\pm U$ sweep out the two closed intervals with~$U_0(s)\le |v|\le U_\pi(s)$. Thus the amoeba~$\{(\log|X|,\log|Y|):f(X,Y)=0\}$ is the closed band obtained by allowing equality in both inequalities for~$\mathcal B$. The boundary graphs~$|v|=U_0(s),U_\pi(s)$ are null sets by Fubini's theorem. We use~$|\cdot|$ for planar area when applied to such sets.
At~$s=(s_{i-1}+s_i)/2$ and~$v=0$ the dominant monomial gives the order~$p_i$ by the proof of Lemma~\ref{lem:roots}. Thus the bounded regions~$\mathcal H_i$ are precisely~$\Omega_{p_i}$ for~$1\le i\le g$. Write~$m_i(b)$ for the intercept of~$N$ on~$\mathcal H_i$, and set
\begin{equation}
 A_i(b)=|\mathcal H_i|=2\int_{I_i} U_0(s)\,\dd s\qquad (1\le i\le g)\,.\label{eq:area}
\end{equation}
By Theorem~\ref{thm:plans} and~\eqref{eq:derivseries}, for~$m=m(b)$, $t=Km$ and
\[
 \mathcal G(t)=\sum_{d\in\N^g\setminus\{0\}}\GW_d(-1)^{d_1}\e^{-d\cdot t},
\]
we have
\begin{equation}
 A_i(b)=Q_i(t)-\kappa_i+\partial_{m_i}\mathcal G(Km)\,.\label{eq:exactarea}
\end{equation}
Let~$b=b(m)$ be the inverse and put~$\widetilde A(m)=A(b(m))=\nabla_m\F(m)$. Also write~$h(x)=\max_{p\in\Delta_g}p\cdot x$ and~$V(b)=\int_{\R^2}(N-h)\,\dd x$. Since~$V=U(c)+\mathcal V_{\rm trop}$ in the notation of Section~\ref{sec:volume}, homogeneity and~\eqref{eq:volume} give
\begin{equation}
 \F(m)=m\cdot A(b)-2V(b).
 \label{eq:dilation}
\end{equation}
For a single facet the right side of~\eqref{eq:dualplan} is the absolute version of the primitive in~\cite[Theorem 3.9, (3.23)--(3.26)]{Z}. In that notation the slope integral is~$-\int_\Delta N^*(p)\,\dd p$.

\subsection{The mirror series in the Mori basis}\label{sec:mirror}
The real chamber of~\eqref{eq:curve} lies in the family~$F_{g,g}$ of~\cite[(2.39), \S4.1]{DKS}. Indeed, setting~$x_1=Y$ and~$x_2=(XY)^{-1}$ gives
\[
 f=x_1+x_2+(x_1x_2)^{-g}+\sum_{j=1}^g \alpha_{p_j}(x_1x_2)^{1-j}\,.
\]
We use the large-radius coordinates of this family, also written out in~\cite[Remark 4.2]{DKS}.

In sums and products over monomials, $r$ ranges over~$\mathcal A$. Set~$\lambda_{rj}=D_r\cdot\beta_j$ and~$\lambda_r(d)=\sum_j \lambda_{rj}d_j$ for~$d\in\Z^g$. Use~$\alpha_B=\alpha_C=1$ and the other coefficients in~\eqref{eq:curve}. Define~$z_j=\prod_{r\in\mathcal A}\alpha_r^{\lambda_{rj}}$ and~$z^d=\prod_j z_j^{d_j}$. Thus
\begin{equation}
 z_1=\frac{\alpha_{p_2}}{\alpha_{p_1}^3}=-\e^{-(Kb)_1}\,,\qquad
 z_j=\frac{\alpha_{p_{j-1}}\alpha_{p_{j+1}}}{\alpha_{p_j}^2}=\e^{-(Kb)_j}\quad(j\ge2)\,.\label{eq:sign}
\end{equation}
For complex coordinates near zero we work on a product of punctured sectors, with~$\pi/2<\arg z_1<3\pi/2$ and~$-\pi/2<\arg z_j<\pi/2$ for~$j\ge2$. We use~$\log z_j=\log|z_j|+\ii\arg z_j$. On the real slice~\eqref{eq:sign} this gives~$\log z=-Kb+\ii\pi e_1$, with~$e_1$ the first standard basis vector of~$\R^g$.

Use a formal parameter~$\hbar$. For a divisor class~$D$ and~$n\in\Z$, set
\begin{equation*}
 \mathcal T_n(D)=
 \begin{cases}
 \prod_{k=1}^{n}(D+k\hbar)^{-1},& n\ge0\,,\\
 \prod_{k=n+1}^{0}(D+k\hbar),& n<0\,.
 \end{cases}
\end{equation*}
Products use the cup product in~$H^*(X_g;\C)$, with inverses expanded at~$\hbar=\infty$. Define the small~$I$-function and the coefficients~$\tau\in\C^g$, $W_i\in\C$ by
\begin{align}
 I(z,\hbar)&=\exp\!\left(L(\log z)/\hbar\right)
 \sum_{d\in\N^g} z^d \prod_{r\in\mathcal A}\mathcal T_{\lambda_r(d)}(D_r)\,,\label{eq:I}\\
 L(\tau)&=[\hbar^{-1}]I\,,\qquad W_i=\int_{E_i}[\hbar^{-2}]I\,.\label{eq:W}
\end{align}
Here~$[\hbar^{-k}]$ denotes coefficient extraction at infinity. Since~$\sum_r \lambda_r(d)=0$, the coefficients of~$\hbar^{-1}$ and~$\hbar^{-2}$ have cohomological degrees two and four. Thus~$W_i$ is a scalar obtained by restricting the second coefficient to~$E_i$ and integrating. On these sectors define~$q_j(z)=\exp(\tau_j(z))$ and~$q^d=\prod_j q_j^{d_j}$.

\begin{lemma}\label{lem:flat}
After removal of the exponential prefactor in~\eqref{eq:I}, the coefficients through order~$\hbar^{-2}$ converge normally in a polydisc about zero. In the real chamber~\eqref{eq:sign} one has
\begin{equation}
 \tau=-Km(b)+\ii\pi e_1\,,\qquad q_j=\e^{\tau_j}=(-1)^{\mathbf1_{\{j=1\}}}\e^{-t_j}\,,\qquad t=Km(b)\,.\label{eq:mirror}
\end{equation}
Every real~$m$ with~$\min_j(Km)_j$ sufficiently large arises on this branch, with~$b$ depending smoothly on~$m$.
\end{lemma}
\begin{proof}
Write~$|d|=\sum_j d_j$ for nonnegative~$d$. For~$d\ne0$ there are positive and negative entries in~$(\lambda_r(d))_r$. The sum~$M$ of the positive entries is also the sum of the negative magnitudes and is~$O_g(|d|)$. Factor out the nonzero integer factors from each product. Their absolute ratio is bounded by
\begin{equation*}
 \frac{\prod_{\lambda_r(d)<0} |\lambda_r(d)|!}{\prod_{\lambda_r(d)>0}\lambda_r(d)!}
 \ \le\ \frac{M!}{\prod_{\lambda_r(d)>0}\lambda_r(d)!}\ \le\ (g+3)^M\,.
\end{equation*}
The remaining factors are powers of~$D_r/\hbar$ and factors~$(1+D_r/(k\hbar))^{\pm1}$ for nonzero integers~$k$. Through second order their coefficients grow at most polynomially in~$1+M$ since there are~$O_g(1+M)$ factors. This proves the convergence assertion.

Only one negative entry is possible in a term contributing to~$[\hbar^{-1}]$ of the sum, since each negative entry supplies a divisor factor. Its point is a convex combination of the other points by the relation, so it is an interior point. For~$1\le i\le g$ let~$\mathcal D_i$ consist of the~$d\in\N^g$ with~$\lambda_{p_i}(d)<0$ and~$\lambda_r(d)\ge0$ for~$r\ne p_i$. Define
\begin{equation}
 G_i(z)=\sum_{d\in\mathcal D_i}
 \frac{(-1)^{n-1}(n-1)!}{\prod_{r\ne p_i}\lambda_r(d)!}\,z^d\,,\qquad n=-\lambda_{p_i}(d)\ \text{in each summand}\,.\label{eq:G}
\end{equation}
Put~$G=(G_1,\ldots,G_g)$. Expanding~\eqref{eq:I} gives~$L(\tau)=L(\log z)+\sum_i E_iG_i(z)$, hence~$\tau=\log z-KG(z)$ by Lemma~\ref{lem:fan} and symmetry of~$K$.
On the real slice~$m(b)=b+G(z)$ by Lemma~\ref{lem:intercepts}. This gives~\eqref{eq:mirror}. Since~$q_j=z_j\exp(-(KG(z))_j)$, the map extends holomorphically to zero with identity derivative. Its inverse preserves the signs of small nonzero real coordinates. Lemma~\ref{lem:intercepts} supplies the claimed real inverse.
\end{proof}

\begin{prop}\label{prop:mirror}
For the chosen logarithms and all sufficiently small nonzero~$z_j$,
\begin{equation}
 W_i(z)=Q_i(\tau)+\sum_{d\in\N^g\setminus\{0\}}\lambda_{p_i}(d)\GW_d\,q^d\,.\label{eq:J}
\end{equation}
The series~$\sum_{d\ne0}\GW_d q^d$ and~$\sum_{d\ne0}n_d^0\Li_3(q^d)$ converge absolutely and locally uniformly near~$q=0$ and agree there.
\end{prop}
\begin{proof}
In this family the divisors with negative charge in a one-negative relation are compact, and~$E_i$ has compact support as an insertion. The change from the ample basis of Section~\ref{sec:loc} to the integral nef basis~$H_j$ merely reindexes effective monomials. Formula~\eqref{eq:nef} verifies the nonnegative representative condition on every cone. In the nonequivariant limit let~$S_1,S_2$ be the first two coefficients of the sum after removing the exponential in~\eqref{eq:I}. Then multiplication of series gives
\[
 W_i-Q_i(\tau)=\int_{E_i}\big(S_2-S_1^2/2\big)
\]
by~\eqref{eq:intersection}. Pairing~\eqref{eq:locW} with the compact divisor and applying~\eqref{eq:locdiv} proves~\eqref{eq:J}. The limit exists by compactness of the insertion and properness in positive degree. The compactly supported Poincar\'e duals of~$E_i$ pair perfectly with~$H^4(X_g;\C)$: the latter has dimension~$g$ by~\cite[\S2.7]{FLZ}, and the images of the former in ordinary cohomology pair with the Mori basis by~$-K$. This identifies the subspace used in~\cite[(2.6)]{FLZ}. Convergence follows from Lemma~\ref{lem:flat}, the invertibility of~$K$, and cover inversion as in Section~\ref{sec:volume}.
\end{proof}

\section{Comparison for mirror curves of genus one and two}\label{sec:comparison}
\paragraph{Local~$\mathbb P^2$.}
In this section we cite equations by their arXiv numbering. For~$g=1$ we have~$X_1=\operatorname{Tot}(\omega_{\mathbb P^2})$. Put~$H=H_1$. The charges are~$(1,1,1,-3)$ with the compact divisor last, and~$\int_{E_1}H^2=1$. In the sum in~\eqref{eq:I} the coefficient of~$z_1$ is
\begin{equation*}
 \frac{(-3H)(-3H-\hbar)(-3H-2\hbar)}{(H+\hbar)^3}
 =-\frac{6H}{\hbar}-\frac{9H^2}{\hbar^2}+O(\hbar^{-3})\,.
\end{equation*}
The square correction in the proof of Proposition~\ref{prop:mirror} starts in order~$z_1^2$, and~$q_1=z_1+O(z_1^2)$. Thus~$-3\GW_1=-9$, giving~$n_1^0=3$. With~$t=3m$ we find
\begin{equation*}
 \F(m)=\frac{t^3}{18}-\frac{\pi^2 t}{6}-\frac32\zeta(3)-3\e^{-t}+O(\e^{-2t})\,.
\end{equation*}
Termwise differentiation in~$m$ gives the correction~$9\e^{-3m}$ to the area~$9m^2/2-\pi^2/2$, as in~\cite[(3.77)]{Z}. Let~$V_c$ be the nodal volume in~\cite[(3.23)]{Z}. Zahabi uses~$V(b)-V_c$ in the primitive~$\mathcal F_{\rm Z}$ of~\cite[(3.29)]{Z}, so~\eqref{eq:dilation} gives~$\F(m)=\mathcal F_{\rm Z}(m)-2V_c$. Removing~$2V_c$ from the expansion following~\cite[(3.75)]{Z} leaves~$-3\zeta(3)/2$.

\paragraph{The resolution of~$\C^3/\mu_5(1,1,3)$.}
For~$g=2$ the charges in the order~$(p_1,B,C,p_2,p_3)$ are those of Codesido, Grassi and Mari\~no~\cite[(2.27)]{CGM}. Writing~$(x',y')$ for their logarithmic variables, in~\cite[(2.30)]{CGM} take
\[
 X=\e^{-x'-y'},\qquad Y=\e^{x'},\qquad x_0=\e^{b_1},\qquad x_3=-\e^{b_2}\,.
\]
This gives~\eqref{eq:curve} and the coordinates~$z_1=x_3/x_0^3$, $z_2=x_0/x_3^2$ of~\cite[(4.1)]{CGM}. Their matrix~$C$ in~\cite[(4.13)]{CGM} is~$K_2$. We compare the free energies at the real argument~$t=-\operatorname{Re}\tau$. On our branch~$-\tau=t-\ii\pi e_1$, so the phase enters the exponential variables once, while the cubic is evaluated at real~$t$.

Write~$P_2^{(3)}$ for the homogeneous cubic part of~$P_2$. Expanding~\eqref{eq:poly} gives
\[
 P_2^{(3)}(t)=\frac{t_1^3}{15}+\frac{t_1^2t_2}{10}
              +\frac{3t_1t_2^2}{10}+\frac{3t_2^3}{10}\,.
\]
This is the cubic in~\cite[(4.16)]{CGM}. See also Klemm, Poretschkin, Schimannek and Westerholt-Raum~\cite[(5.35)--(5.36)]{KPSW}, where the matrix has the opposite sign and the cubic agrees upon substituting~$T_j=-t_j$. The $B$-field~$\mathbf B=(1,0)$ of~\cite[(4.30)]{CGM} changes the sign of the first exponential variable in the instanton series alone, as specified after~\cite[(3.27)]{CGM}. In the conventions of~\cite[(3.5), (3.21)]{CGM}, the resulting free energy is
\[
 \widehat F_0(t)=P_2^{(3)}(t)+\mathcal G(t)\,,
 \qquad (q_1,q_2)=(-\e^{-t_1},\e^{-t_2})\,.
\]
For instance, writing~$y_j=\e^{-t_j}$, the expansion in~\cite[(4.17)]{CGM} gives after this substitution
\[
 \mathcal G(t)=-3y_1-2y_2-\tfrac{45}{8}y_1^2-4y_1y_2-\tfrac14 y_2^2+O(\|\mathbf y\|^3)\,.
\]
By~\eqref{eq:poly} and~\eqref{eq:exactarea}, with~$t=K_2m$,
\begin{align}
 \F(m)&=\widehat F_0(t)-\pi^2\left(\frac{t_1}{3}+\frac{t_2}{2}\right)
                      -\frac52\zeta(3)\,,\label{eq:g2potential}\\
 \widetilde A(m)&=
 \begin{pmatrix}
 3\partial_{t_1}\widehat F_0-\partial_{t_2}\widehat F_0-\pi^2/2\\
 -\partial_{t_1}\widehat F_0+2\partial_{t_2}\widehat F_0-2\pi^2/3
 \end{pmatrix}
 =8\pi^3\begin{pmatrix}\lambda_1\\\lambda_2\end{pmatrix}.
 \label{eq:g2area}
\end{align}
Here~$\lambda_i$ denote the functions of~$t$ defined by the right sides of~\cite[(4.100)]{CGM}. Indeed~$K_2(1/3,1/2)^{\mathsf T}=(1/2,2/3)^{\mathsf T}$. Both shifts are already present in the spectral calculation. Our identification~\eqref{eq:g2area} gives~$8\pi^3\lambda_i$ a geometric meaning as the area of the $i$th hole in the optimal plan. Section~\ref{sec:volume} fixes the constant in~\eqref{eq:g2potential}.

The discussion following~\cite[(4.102)]{CGM} traces the vanishing periods to the numerical study of the two discriminant branches by de la Ossa, Florea and Skarke~\cite[Appendix A, (A.8)--(A.9)]{DFS}. Huang, Sugimoto and Wang~\cite[(4.5), (4.36)--(4.37)]{HSW} use the same matrix and shifts for Bohr--Sommerfeld volumes. The second line of their (4.37) prints~$\partial_{t_2}$ twice. We compare only their matrix and constant shifts. The derivative normalization in~\eqref{eq:g2area} follows~\cite[(4.15)--(4.17), (4.100)]{CGM}. Our comparison is an identity of functions near large radius and makes no claim about quantization or continuation to the discriminant.

\section{Simultaneous collapse in the cyclic family}\label{sec:triangle}
The cost with no atomic targets also controls the cyclic resolutions. For each~$g\ge1$ we use~$\Delta_g$ and the normalization of Theorem~\ref{thm:main}, so that~$\mathcal G$ from~\eqref{eq:exactarea} is the positive-degree germ
\begin{equation*}
 \mathcal G(t)=\mathcal F_{\Delta_g}(m)-P_g(t)
 =\sum_{\nu\in\Z_{\ge0}^g\setminus\{0\}}n^0_\nu
 \Li_3\big((-1)^{\nu_1}\e^{-\nu\cdot t}\big)
\end{equation*}
at large radius. In this section~$d=2g+1$ is twice the area of the triangle, and~$\nu$ denotes a degree. Define~$\Lambda(x)=-\int_0^x\log(2\sin v)\,\dd v$ for~$0\le x\le\pi$.

\begin{prop}\label{prop:triangle}
For~$1\le i\le g$ put~$\theta_i=\pi(g+1-i)/d$,
$m_i^*=(d/\pi)(2\Lambda(\theta_i)-\Lambda(2\theta_i))$ and~$t^*=K_g m^*$.
Start with any sufficiently deep heights and let the real Harnack curve vary with fixed boundary so that each initial hole area is multiplied by~$\rho$ with~$0<\rho\le1$. As~$\rho\downarrow0$,
\begin{equation*}
 t\longrightarrow t^*,\qquad
 \mathcal G(t)\longrightarrow -\frac{d^2}{2}\zeta(3)-P_g(t^*),\qquad
 \nabla_t \mathcal G(t)\longrightarrow -\nabla_t P_g(t^*).
\end{equation*}
The limits of the germ and its gradient use analytic continuation from large radius. Ordinary convergence of the multivariate series at this endpoint is left open.
\end{prop}

\begin{proof}
In this proof~$b$ denotes a translation vector and~$L$ a linear map. Let~$\Delta_0'$ be the standard simplex with vertices~$0,e_1,e_2$ and map them in this order to~$(g,0),(0,1),(-1,-1)$ by~$p\mapsto b+Lp$. Thus
$\Delta_g=b+L\Delta_0'$ with~$|\det L|=d$. At zero atomic masses Lemma~\ref{lem:scale} and~Theorem~\ref{thm:universal} for one triangle give the cost~$d^2\zeta(3)/2$. To identify the intercepts, let~$N_0$ be the Ronkin function of~$1+X+Y$. The limiting potential is
\begin{equation}
 N_*(x)=b\cdot x+d N_0(L^{\mathsf T}x/d).
 \label{eq:norm}
\end{equation}
Here is a construction of the actual limiting curve. Put~$B_0=dL^{-\mathsf T}$, an integral matrix. The monomial map with logarithmic matrix~$B_0$ is a quotient of the complex torus by a kernel~$J$ of order~$d$. The product
$\prod_{(\alpha,\beta)\in J}(1+\alpha X+\beta Y)$ is invariant and descends to a Laurent polynomial. Indeed the invariant exponents form the sublattice~$B_0^{\mathsf T}\Z^2$. The Newton polygon before descent is~$d\Delta_0'$, hence after descent and multiplication by the monomial of exponent~$b$ it is~$\Delta_g$. Translation in the angular variables and invariance of Haar probability give~\eqref{eq:norm}. The amoeba is the image of the trinomial amoeba by~$B_0$. Its area is~$\pi^2|\Delta_g|$ and it has no holes. Thus this is a possibly nodal Harnack curve by~\cite[Theorem 1]{MR}, up to a change of phases of the variables. The positive real factor of a torus rescaling preserves the Harnack property and can be omitted. Changing phases leaves the Ronkin function and vertex log magnitudes unchanged.

We justify continuation to this curve. By~\cite[Proposition 4.2 and its proof, Proposition 5.1]{O}, at fixed boundary the hole areas give global nonnegative coordinates, and at positive areas the interior intercepts are local coordinates with nonsingular differential. For this triangle the boundary consists of three primitive sides. Normalizing the vertex log magnitudes to zero fixes the boundary up to changes of signs of the variables and of the equation, since the determinant is odd. Thus shrinking the areas as stated gives a path of smooth Harnack curves for~$\rho>0$, ending at the unique zero-area vector, represented by~\eqref{eq:norm}.

On the smooth locus the intercepts are real analytic in the coefficients by averaging on zero-free tori. The areas are real analytic as well, by integrating around compact smooth real ovals. For instance, the implicit function theorem writes the perturbed oval as a normal graph over a fixed one with analytic dependence on the parameters, uniformly by compactness. The areas are consequently analytic in the intercepts. The calibration of Section~\ref{sec:calibration} at each such curve identifies them with~$\nabla_m\mathcal F_{\Delta_g}$ by the two bounds from neighbouring optimizers. This gives a real analytic continuation of the germ along the path.

For clarity, the Ronkin functions converge locally uniformly along this path. One can use continuity of logarithmic means in the coefficients, or apply Jensen first in~$Y$ to the monic quadratic obtained on multiplying the normalized equation by~$Y$. Its constant term is a nonzero multiple of~$X^{-1}$, so on compact logarithmic boxes its two roots have moduli bounded above and away from zero. The resulting averaged maxima are continuous. Since each Ronkin function dominates the vertex maximum, for each interior~$p_i$ the minima of~$N(x)-p_i\cdot x$ stay in a fixed compact set. Their limits are~$-N_*^*(p_i)$, where the star in the superscript means convex conjugation.

At barycentric coordinates~$(\lambda_0,\lambda_1,\lambda_2)$ in the standard simplex, the negative conjugate of~$N_0$ equals
$\pi^{-1}\sum_{j=0}^2\Lambda(\pi\lambda_j)$. Indeed Jensen's formula gives the two partial derivatives of~$N_0$ as the angles opposite the sides of lengths~$\e^{x_1},\e^{x_2}$ divided by~$\pi$ in the triangle of side lengths~$1,\e^{x_1},\e^{x_2}$. For example, $\partial_{x_1}N_0$ is the fraction of arguments~$\phi\in[0,2\pi]$ for which~$|1+\e^{x_2+\ii\phi}|<\e^{x_1}$. The sine rule now gives the gradient of the proposed negative conjugate. The constant is zero by taking a vertex limit. For example as~$\lambda_1=\lambda_2\downarrow0$ the two log radii tend to~$-\log2$ and the Ronkin function tends to zero. At~$p_i$ the barycentric coordinates are
$((2i-1)/d,(g+1-i)/d,(g+1-i)/d)$ in the displayed order of the vertices of~$\Delta_g$. Using~$\Lambda(\pi-x)=-\Lambda(x)$ in~\eqref{eq:norm} gives the asserted~$m_i^*$.

Finally the payoff lies between the negative zero-atom cost and that number plus~$\sum_i m_i A_i$ where~$A_i$ are the current masses, by restriction to continuous targets. The latter sum tends to zero. The gradient statement follows from~$\nabla_m\mathcal F_{\Delta_g}=(A_i)_i$ and invertibility of~$K_g$.
\end{proof}
For~$g=1$ this recovers twice the negative nodal volume of~\cite[Proposition 3.19]{Z} as the full transport value. Doran, Kerr and Sinha Babu~\cite[Theorem 4.1 and (4.37)]{DKS} study the limiting regulator periods for the cyclic family. The zero-atom cost fixes the additive constant. For instance, at~$g=3$ the full transport value tends to~$-49\zeta(3)/2$, independently of the initial ratios of the three areas.

\section{Mixed invariants and a three-hole example}\label{sec:mixed}

We first compute~$n^0_{(1,\ldots,1)}$ as part of a formula for all degrees with entries zero or one. We then compute eight mixed degrees for the resolution of~$\C^3/\mu_7(1,1,5)$, including a class with a nontrivial multiple cover. Finally we extract the same coefficients by varying only the real transport data.

\paragraph{Degrees with entries zero or one.}
Let~$\operatorname{supp}(d)=\{i:d_i\ne0\}$. An interval~$[a,b]$ of indices means~$\{a,a+1,\ldots,b\}$, with~$1\le a\le b\le g$.
\begin{prop}\label{prop:intervals}
For~$d\in\{0,1\}^g\setminus\{0\}$ the invariants are
\[
 n_d^0=\begin{cases}
 3 & \operatorname{supp}(d)=\{1\},\\
 4 & \operatorname{supp}(d)=[1,b],\quad b\ge2,\\
 -2 & \operatorname{supp}(d)=[a,b],\quad a\ge2,\\
 0 & \operatorname{supp}(d)\text{ is disconnected}.
 \end{cases}
\]
\end{prop}

\begin{proof}
These degrees are primitive, so~$n_d^0=\GW_d$. Write
\[
 \mathcal W_i(z)=W_i(z)-Q_i(\tau(z))
 =\sum_{d\in\N^g\setminus\{0\}}\lambda_{p_i}(d)\GW_d\,q(z)^d
\]
by~\eqref{eq:J}. The left side extends holomorphically to zero by the proof of Proposition~\ref{prop:mirror}. We write~$[q^d]\mathcal W_i$ for~$[q^d]\mathcal W_i(z(q))$. Since~$q_j=z_j\exp(-(KG)_j)$, the ideals generated by the individual squares~$q_j^2$ and by the~$z_j^2$ coincide. Work modulo this ideal and set~$z_{g+1}=0$.

Each block of consecutive ones in~$d$ gives a negative charge at each endpoint, with a single negative charge for a singleton block. Thus the only terms in~\eqref{eq:G} are
\[
 G_1=2z_1,\qquad G_i=-z_i\quad(2\le i\le g).
\]
To compute~$\mathcal W_i$ remove the exponential prefactor from~$I$ and write the resulting sum as~$1+S_1/\hbar+S_2/\hbar^2+\cdots$. By Section~\ref{sec:mirror},
\begin{equation}
 S_1=\sum_j E_jG_j,\qquad
 \mathcal W_i=\int_{E_i}(S_2-S_1^2/2)\,.\label{eq:secondlog}
\end{equation}
A negative charge gives a factor of its divisor. Two nonadjacent compact divisors do not meet, and three negative charges already exceed the required order.

Suppose first that~$a=\min\operatorname{supp}(d)\ge2$. Set~$q_j=z_j=0$ for~$j<a$. On~$E_{a-1}$ the only possible negative divisor is then~$E_a$. Only the singleton~$z_a$ contributes, and~$S_1^2$ restricts to zero. The coefficient of~$z_a$ in~$S_2$ is
\[
 E_a(E_a+E_{a-1}+D_{p_{a+1}}).
\]
Indeed the negative charge is~$-2$ and the two positive charges are one. The integral over~$E_{a-1}$ is~$(2a-3)-(2a-1)+0=-2$ by~\eqref{eq:wall}. Thus~$\mathcal W_{a-1}=-2z_a$. In the inverse map, once a variable has occurred in a product, a further occurrence vanishes. Thus
\[
 z_a=q_a(1+z_{a+1})=\sum_{j=a}^g q_a\cdots q_j\,.
\]
In fact each subsequent factor~$z_k$ has the recursion~$q_k(1+z_{k-1})(1+z_{k+1})$, and the term going back to~$k-1$ repeats that variable. Since~$\lambda_{p_{a-1}}(d)=1$, the assertion follows in this case.

For~$a=1$ the case~$g=1$ was computed in Section~\ref{sec:comparison}. Let~$g\ge2$. On~$E_1\simeq\mathbb P^2$ write~$H$ for the line class. The restrictions of~$E_1,E_2$ are~$-3H,H$ respectively, and the other compact divisors restrict to zero. The only contributing degrees have support~$\{1\},\{2\}$ or~$\{1,2\}$. The singleton terms are as above and in Section~\ref{sec:comparison}. The pair contributes~$-E_1E_2$ to~$S_2$ since the two negative charges are~$-2,-1$. Hence
\[
 S_1|_{E_1}=(-6z_1-z_2)H,\qquad
 \int_{E_1}S_2=-9z_1-2z_2+3z_1z_2,\qquad
 \mathcal W_1=-9z_1-2z_2-3z_1z_2.
\]
Put~$L_2=\sum_{j=2}^g q_2\cdots q_j$. The same recursion, now starting with~$z_1=q_1(1+z_2)$ and~$z_2=q_2(1-2z_1)(1+z_3)$, gives
\[
 z_1=q_1(1+L_2),\qquad z_2=(1-2q_1)L_2,\qquad z_1z_2=q_1L_2.
\]
Thus the terms containing~$q_1$ in~$\mathcal W_1$ are~$-9q_1-8q_1L_2$. The charge~$\lambda_{p_1}(d)=-3+d_2$ gives the remaining cases. In particular~$n^0_{(1,\ldots,1)}=4$ for every~$g\ge2$.
\end{proof}

\paragraph{Three holes.}
For~$g=3$ the three compact toric divisors correspond to~$(0,0)$, $(1,0)$ and~$(2,0)$. In the basis~\eqref{eq:basis} we have
\[
 K_3=\begin{pmatrix}3&-1&0\\-1&2&-1\\0&-1&2\end{pmatrix},\qquad
 K_3^{-1}=\frac17\begin{pmatrix}3&2&1\\2&6&3\\1&3&5\end{pmatrix}.
\]
For example, the polynomial in the transport potential is
\[
 P_3(t)=\tfrac13(K_3^{-1}t)\cdot Q(t)
       -\pi^2\left(\tfrac12t_1+t_2+\tfrac56t_3\right)-\tfrac72\zeta(3),
\qquad
 Q(t)=\begin{pmatrix}
 t_1^2/2\\ t_1t_2+3t_2^2/2\\ (t_1+3t_2)t_3+5t_3^2/2
 \end{pmatrix}.
\]
We shall compute all~$n_d^0$ for~$d\in\{1,2\}^3$. Such terms disappear on setting any one exponential variable to zero. The calculation below uses just the first hole, since~$\lambda_{p_1}(d)=-3d_1+d_2$ never vanishes in this range.

Write~$(x,y,w)=(z_1,z_2,z_3)$ and~$(a,v,r)=(q_1,q_2,q_3)$ locally in this calculation. Work modulo~$(x^3,y^3,w^3)$, or equivalently~$(a^3,v^3,r^3)$. Formula~\eqref{eq:G} gives
\begin{align*}
 G_1&=2x-15x^2+6x^2y,\\
 G_2&=-y-\tfrac32 y^2+y^2w,\\
 G_3&=-w-\tfrac32 w^2+yw^2.
\end{align*}
For clarity, put~$\theta_n(u)=\mathcal T_n(u)|_{\hbar=1}$ using the products in Section~\ref{sec:mirror}. The scalar version of~\eqref{eq:secondlog} on the first divisor is
\begin{align*}
 J(u)&=\sum_{i,j,k=0}^2 x^iy^jw^k \theta_i(u)^2 \theta_{-3i+j}(-3u)
       \theta_{i-2j+k}(u)\theta_{j-2k}(0)\theta_k(0),\\
 \mathcal W_1&=[u^2]\log J(u).
\end{align*}
In the order~$(B,C,p_1,p_2,p_3,p_4)$ the divisors pair with~$\beta_1$ by the vector~$(1,1,-3,1,0,0)$. Let~$H$ be the line class on~$E_1$. Replacing~$H/\hbar$ by~$u$ gives the displayed product since the total charge vanishes. We have~$J(0)=1$. Terms with~$j<2k$ vanish, so only~$k=0$ and~$(j,k)=(2,1)$ occur. Expanding to second order gives
\begin{align*}
 \mathcal W_1={}&-9x+\tfrac{351}4x^2
   +y\left(-2-3x-\tfrac{27}2x^2\right)\\
 &+y^2\left(-\tfrac92-12x+\tfrac{189}4x^2\right)
   +y^2w\left(3+9x-\tfrac{81}2x^2\right).
\end{align*}

To exhibit the change of variables, keep~$y$ fixed and solve the first and third mirror equations~$z_j=q_j\exp((K_3G)_j)$. With~$Z=r-2r^2$ this gives
\begin{align*}
 w&=Z+(Z-2Z^2)y\pmod{y^2},\\
 x&=a\big(1+y+(2-Z)y^2\big)+6a^2\big(1+2y+(5-2Z)y^2\big).
\end{align*}
No higher power of~$y$ in~$w$ is needed. The middle equation becomes
\[
 (1+r)v=(1+2a-a^2)y\big(1+(2+2a-Z)y\big).
\]
Substituting the inverse of this quadratic relation modulo~$v^3$, and using~$(1+r)^2 Z=r$ modulo~$r^3$, gives
\begin{align}
 [v]\mathcal W_1&=(1+r)(-2-8a+50a^2),\notag\\
 [v^2]\mathcal W_1&=(1+r)^2\left(-\tfrac12-3a+46a^2\right)
                +r(1+2a-28a^2).\label{eq:mix}
\end{align}
For instance~$[a^2v^2r]\mathcal W_1=2\cdot46-28=64$, giving~$n^0_{(2,2,1)}=64/(-4)=-16$. For~$(2,2,2)$ the coefficient is~$46$ and the only proper cover comes from~$(1,1,1)$. Thus
\[
 \GW_{(2,2,2)}=-\frac{23}{2},\qquad
 n^0_{(2,2,2)}=-\frac{23}{2}-\frac{4}{2^3}=-12.
\]

\paragraph{Reading the coefficients from transport alone.}
For~$\mathbf y=(y_1,y_2,y_3)$ with~$0<y_j<\e^{-T_3}$ let~$\mathbf M(\mathbf y)$ be the maximizing vector of atomic masses in~\eqref{eq:dual} at~$m=-K_3^{-1}\log\mathbf y$. This vector is unique. Every maximizer is a subgradient of~$\F$ at~$m$, and Theorem~\ref{thm:plans} gives differentiability and~$\mathbf M(\mathbf y)=\widetilde A(m)$. By~\eqref{eq:exactarea},
\[
 \mathbf M(\mathbf y)=Q(-\log\mathbf y)-\kappa
   -\sum_{d\in\N^3\setminus\{0\}}(-1)^{d_1}K_3 d\,\GW_d\,\mathbf y^d.
\]
For a positive step~$\varepsilon$ define~$\Delta_{j,\varepsilon}f(\mathbf y)
=f(\mathbf y+\varepsilon e_j)-f(\mathbf y)$, where~$e_j$ is the $j$th coordinate vector. Put~$\mathbf 1=(1,1,1)^{\mathsf T}$. For~$d\in\Z_{>0}^3$ write~$|d|=d_1+d_2+d_3$. Take~$(1+\max_j d_j)\varepsilon<\e^{-T_3}$ and consider the normalized difference
\begin{equation}
 \mathbf D_d(\varepsilon)=
 \frac{\big(\Delta_{1,\varepsilon}^{d_1}
            \Delta_{2,\varepsilon}^{d_2}
            \Delta_{3,\varepsilon}^{d_3}\mathbf M\big)(\varepsilon\mathbf1)}
      {d_1!d_2!d_3!\,\varepsilon^{|d|}}
 =(-1)^{d_1+1}K_3d\,\GW_d+O_d(\varepsilon).
 \label{eq:stencil}
\end{equation}
In fact every term of~$Q(-\log\mathbf y)-\kappa$ omits at least one variable and is annihilated exactly. In the analytic remainder only monomials of componentwise degree at least~$d$ survive. The difference of~$\mathbf y^d$ is precisely the denominator, and the higher terms give the stated error by Taylor expansion. Writing~$\mathbf D_d(0)$ for the limit, we recover
\[
 \GW_d=(-1)^{d_1+1}\frac{(K_3d)\cdot\mathbf D_d(0)}{(K_3d)\cdot(K_3d)}
\]
and hence~$n_d^0$ by~\eqref{eq:recover}. No polynomial fitting is needed.

The table gives all eight degrees with~$1\le d_j\le2$. The second column comes from~\eqref{eq:mix}, and the last records the response of all three holes.
\[
\renewcommand{\arraystretch}{1.12}
\begin{array}{crrrr}
 \hline
 d& [q^d]\mathcal W_1 & \GW_d & n_d^0 & \mathbf D_d(0)^{\mathsf T}\\ \hline
 (1,1,1)&-8&4&4&(8,0,4)\\
 (1,1,2)&0&0&0&(0,0,0)\\
 (1,2,1)&-4&4&4&(4,8,0)\\
 (1,2,2)&-3&3&3&(3,3,6)\\
 (2,1,1)&50&-10&-10&(50,-10,10)\\
 (2,1,2)&0&0&0&(0,0,0)\\
 (2,2,1)&64&-16&-16&(64,16,0)\\
 (2,2,2)&46&-23/2&-12&(46,0,23)\\ \hline
\end{array}
\]
The zero in the middle of~$\mathbf D_{\mathbf1}(0)$ is significant. The charge of the middle divisor vanishes because~$-1+2-1=0$, even though the invariant is nonzero. For~$(2,1,1)$ the middle component is negative and the two outer components are positive.

For example, the eight evaluations at~$\{\varepsilon,2\varepsilon\}^3$ give~$\mathbf D_{(1,1,1)}(\varepsilon)$ by alternating signs and dividing by~$\varepsilon^3$. At degree~$(2,2,2)$ we need 27 evaluations, with weights~$(1,-2,1)$ in each direction and denominator~$8\varepsilon^6$. The limiting first component~$46$ gives~$\GW_{(2,2,2)}=-46/4$ and then~$n^0_{(2,2,2)}=-12$ as above.

The table also predicts the leading error for~$\mathbf D_{\mathbf1}$. The first difference of~$y_j^2$ at~$y_j=\varepsilon$ is~$3\varepsilon^2$. Thus only the three degrees~$\mathbf1+e_j$ enter the linear correction, and
\[
 \mathbf D_{\mathbf1}(\varepsilon)
 =\mathbf D_{\mathbf1}(0)+3\varepsilon\sum_{j=1}^3\mathbf D_{\mathbf1+e_j}(0)
     +O(\varepsilon^2)
 =\begin{pmatrix}8\\0\\4\end{pmatrix}
   +\varepsilon\begin{pmatrix}162\\-6\\30\end{pmatrix}
   +O(\varepsilon^2).
\]
In particular the middle component vanishes in the limit but is negative for small positive steps.

\paragraph{Numerical check by area integration.}
We evaluated~\eqref{eq:area} directly on the grid~$\{\varepsilon,2\varepsilon,3\varepsilon\}^3$, without using the series for~$\GW_d$. For example, at~$\mathbf y=10^{-4}\mathbf1$ the prescribed intercepts and the three computed areas are
\[
 m=\frac{\log(10^4)}{7}(6,11,9)^{\mathsf T},\qquad
 A(b)\simeq(37.48108308,205.49608810,544.81786721)^{\mathsf T}.
\]
The table shows the resulting differences for three degrees. These are numerical observations on the large-radius branch. We do not need an explicit bound for~$T_3$ or any numerical input in the proof.
\[
\renewcommand{\arraystretch}{1.1}
\begin{array}{ccrrr}
 \hline
 d&\varepsilon & (\mathbf D_d)_1 &(\mathbf D_d)_2 &(\mathbf D_d)_3\\ \hline
 (1,1,1) & 10^{-4} & 8.01624199 & -0.00060503 & 4.00300447\\
  & 10^{-6} & 8.00016200 & -0.00000600 & 4.00003000\\
  & 10^{-8} & 8.00000162 & -0.00000006 & 4.00000030\\[3pt]
 (2,1,1) & 10^{-4} & 50.32816631 & -10.07242752 & 10.03854436\\
  & 10^{-6} & 50.00326418 & -10.00072004 & 10.00038401\\
  & 10^{-8} & 50.00003264 & -10.00000720 & 10.00000384\\[3pt]
 (2,2,2) & 10^{-4} & 46.41752300 & -0.03337277 & 23.12057539\\
  & 10^{-6} & 46.00414629 & -0.00033004 & 23.00120006\\
  & 10^{-8} & 46.00004146 & -0.00000330 & 23.00001200\\
 \hline
\end{array}
\]
For~$d=(1,1,1)$ the observed middle component agrees with~$-6\varepsilon$ to first order. For~$d=(2,2,2)$ and~$\varepsilon=10^{-8}$, terms of order~$10^2$ in the first component cancel to leave a numerator of about~$3.68\times10^{-46}$.

Here are details of the computation. At each grid point set~$m=-K_3^{-1}\log\mathbf y$ and start with~$b=m$. Fix~$\sigma_i=(s_{i-1}+s_i)/2$ at this starting vector. At each iteration evaluate the intercepts by~\eqref{eq:ronkin} at~$(s,v)=(\sigma_i,0)$,
\[
 m_i(b)=\av_\theta U(\sigma_i,\theta)-(i-\tfrac12)\sigma_i,
 \qquad b\longleftarrow b+m-m(b).
\]
The midpoint tori stay in the corresponding holes for small~$\varepsilon$ by the dominance estimate in Lemma~\ref{lem:roots}. The iteration is locally contracting since~$m(b)-b=G(z(b))$ has derivative~$O(\varepsilon)$ near the starting vector. We used~$P=112$ decimal digits and 192 equally spaced angles, stopping when the maximum norm of the discrete intercept residual was below~$10^{19-P}$.

Recompute the~$s_i$ at the resulting~$b$. For each~$i$ bisect from the midpoint of~$[s_{i-1},s_i]$ towards each neighbouring midpoint, using~$s_0$ and~$2s_3-s_2$ as the two outer tests. The two roots of~$\e^{s/2}R(\e^s)=2(-1)^i$ so obtained are the endpoints~$l_i,r_i$ of~$I_i$. We used~$\lfloor3.322P\rfloor-15$ bisections. For the area integral we used the trapezoidal rule with mesh~$1/1024$ after substituting
\[
 s=l_i+\frac{r_i-l_i}{1+\exp(\pi\sinh u)},\qquad -\infty<u<\infty,
\]
omitting nodes with~$(1+\exp(\pi\sinh |u|))^{-1}<10^{12-P}$. The printed digits were unchanged at~$P=82$ with 96 angles and mesh~$1/512$. This comparison gives no rigorous error bound.

\section{Higher genus from the marked mirror curve}\label{sec:higher}

We separate the recovery of a curve at one parameter from the use of
a family to determine coefficients. Proposition~\ref{prop:arc} gives the
first step for a general polygon. We first give a finite version for
the cyclic family. We then prove the remaining assertions of
Theorem~\ref{thm:higher} using the closed mirror theorems of Fang,
Liu and Zong~\cite{FLZ}. Here~$g$ is the genus of the compactified
mirror curve and~$h$ denotes the genus of a stable map.

\subsection{Interpolation from the atomic part}

For the cyclic triangle use the normalization~\eqref{eq:curve} and the
coordinates~$x=(s,y)$ of Section~\ref{sec:ronkin}. At a point in the
chamber of Theorem~\ref{thm:main}, let~$\gamma$ be any maximizing
plan, including optimization over the atomic masses. Define measures
on~$\R$ by
\[
 \rho_i(J)=\gamma\big((J\times\R)\times\{p_i\}\big)
 \qquad(J\subset\R\text{ Borel},\ 1\le i\le g).
\]

\begin{prop}\label{prop:interpolate}
Each~$\operatorname{supp}\rho_i$ is a closed interval
$[s_i^-,s_i^+]$ of positive length. The monic degree~$g$ polynomial~$R$
is uniquely determined by
\begin{equation}
 R(\e^{s_i^-})=2(-1)^{g+1-i}\e^{-s_i^-/2}
 \qquad(1\le i\le g).
 \label{eq:interpolate}
\end{equation}
The branch locus of the projection to~$X$ on the smooth projective
model consists of
\[
 0,\qquad \e^{s_i^-},\ \e^{s_i^+}\quad(1\le i\le g),\qquad
 4\exp\!\left(-\sum_{i=1}^g(s_i^-+s_i^+)\right).
\]
\end{prop}

\begin{proof}
Let~$N$ be the Ronkin function in that normalization. Equality in the
transport bound requires saturation of the first marginal wherever
$N$ exceeds the maximum of the three vertex planes, and requires
$p\in\partial N(x)$ for~$\gamma$-almost every~$(x,p)$. Indeed these
are the vanishing conditions for the two nonnegative differences in the
bound. On the open hole~$\mathcal H_i$ the gradient is~$p_i$, so
equality with a vertex plane there is impossible. It would give
another subgradient at a differentiability point. Thus all the area
on~$\mathcal H_i$ goes to~$p_i$. Its total mass is already the required
$A_i$, by differentiability in~$m$ and~\eqref{eq:exactarea}. Hence
\[
 \dd\rho_i(s)=2U_0(s)\mathbf1_{I_i}(s)\,\dd s
\]
by the slice description in~\eqref{eq:area}. In particular the support
is~$\overline{I_i}$.

By Lemma~\ref{lem:roots}, $\e^{s/2}|R(\e^s)|$ exceeds~$2$ in~$I_i$
and equals~$2$ at its ends. The sign is constant and given by the
dominant monomial at the midpoint test in that lemma. This proves
\eqref{eq:interpolate}. Subtracting~$X^g$ leaves a polynomial of
degree at most~$g-1$ with values at~$g$ distinct points. The logarithms
of the absolute coefficients recover the~$b_i$ as well. Finally the
double cover has equation
\[
 w_0^2=X\big(XR(X)^2-4\big),\qquad w_0=X(2Y+R(X)).
\]
The~$2g$ ends give distinct roots of the second factor. Their product
times the remaining root is~$4$ by monicity and the constant term.
All branch points are simple, and infinity is unramified.
\end{proof}

\subsection{Coordinates and normalization for recursion}

We return to~$\Xt$ and the lattice~$L$ of relations. Assume throughout
the general construction that every side of~$\Delta$ is primitive.
As proved in Section~\ref{sec:generalgeometry}, the unmarked positive-degree stacks are proper with virtual dimension zero. Consequently the localized
positive-degree numbers in the mirror theorem are the ordinary
virtual degrees~$N_{h,\beta}$, by equivariant pushforward on proper
moduli spaces. If~$L=0$ there are no such coefficients.

Use~$E,H_a,\gamma_a,d(\beta),Z^\beta,Q^\beta$ from
Section~\ref{sec:loc}, with~$1\le a\le b=\operatorname{rank}L$.
Write~$\alpha_r$ for the actual signed coefficient of the monomial with
exponent~$r$ recovered by Proposition~\ref{prop:arc}. In particular
the general logarithmic convention is~$\alpha_r=\exp(C_r)$, up to the
normalizations there. By~\eqref{eq:locz} and~\eqref{eq:locq},
\begin{equation}
 Z^\beta=\prod_{r\in\cA}\alpha_r^{\ell_r(\beta)},\qquad
 Q^\beta=q^{d(\beta)}=\eps(\beta)\e^{-t_\beta},\qquad
 \tau_a=\log q_a .
 \label{eq:markedcoords}
\end{equation}
The first product is invariant under multiplication of the equation
by a scalar and under rescaling the two arguments, including their
signs. We use the inverse~$z=z(q)$ of~\eqref{eq:locq}. In particular
the~$q$ of~\cite{FLZ} corresponds to our~$z$. The coefficient
calculation uses independent variables in the chosen chamber. The
formulas can be applied to the reconstructed family by retaining
the exponents of its monomials as labels and varying the independent
characters~$Z^{\gamma_a}$. Restricting the values of a series to one
ray may combine distinct degrees.

Choose a boundary edge in a triangle~$\sigma_*$ of~$\cT$. Order the
vertices~$r_1,r_2,r_3$ counterclockwise, with~$r_2r_3$ the chosen
edge. Use this triangle as reference for divisor lifts in
Section~\ref{sec:loc}. Put~$\mathbf X^r=X^{r^{(1)}}Y^{r^{(2)}}$
for~$r=(r^{(1)},r^{(2)})$. In the coordinates
\[
 U=(\alpha_{r_1}/\alpha_{r_3})\mathbf X^{r_1-r_3},\qquad
 V=(\alpha_{r_2}/\alpha_{r_3})\mathbf X^{r_2-r_3},
\]
divide the equation by~$\alpha_{r_3}\mathbf X^{r_3}$. For
$r\notin\sigma_*$ write~$r-r_3=i_r(r_1-r_3)+j_r(r_2-r_3)$ and put
\[
 \ell^{\sigma_* r}=e_r-i_r e_{r_1}-j_r e_{r_2}-(1-i_r-j_r)e_{r_3}\in L .
\]
Unimodularity makes the coordinate change invertible and
$i_r,j_r$ integral. The equation becomes
\begin{equation}
 1+U+V+\sum_{r\notin\sigma_*} Z^{\ell^{\sigma_* r}}U^{i_r}V^{j_r}=0 .
 \label{eq:markedcurve}
\end{equation}
By Lemma~\ref{lem:geometry} the relation~$\ell^{\sigma_* r}$ lies in~$L_{\sigma_*}^+\subset E$. Moreover~$d_a(\ell^{\sigma_* r})$ is the coefficient of~$D_r$ in the representative
of~$H_a$ off~$\sigma_*$, hence is nonnegative. This is the smooth
case of the outer flag construction in~\cite[\S\S4.1--4.2]{FLZ}.
It specifies a complex family even when the given transport data
are real.

Write~$\overline{\mathcal C}_z$ for the smooth compactification of
\eqref{eq:markedcurve} near large radius and~$\mathcal C_z$ for its
torus part. Choose a generic integral framing~$f_*$ and set
\[
 \widehat x=-\log U-f_*\log V,\qquad \widehat y=-\log V,\qquad
 \Phi=\widehat y\,\dd\widehat x .
\]
These are the weights~$(u_1,u_2)=(1,f_*)$ in the flag coordinates
of~\cite[\S\S4.6 and 5.2]{FLZ}. Choose them so all three tangent
weights at every fixed point are nonzero. This excludes only finitely
many slopes. In the chart of each triangle~$\sigma$, the limiting
curve is~$1+U_\sigma+V_\sigma=0$ and the differential is
$-u_1^\sigma\,\dd\log U_\sigma-u_2^\sigma\,\dd\log V_\sigma$,
where the coefficients transform by the change of monomial basis.
Since~$u_1^\sigma,u_2^\sigma,u_1^\sigma+u_2^\sigma$ are nonzero,
there is one simple zero at~$U_\sigma=-u_1^\sigma/(u_1^\sigma+u_2^\sigma)$.
They continue to the distinct simple zeros~$P_\sigma$ on~$\mathcal C_z$.
They exhaust the zeros, by~\cite[\S4.6, pp.~46--49]{FLZ} or by
counting the simple poles at the punctures and applying Pick's
formula. In particular the projection in Proposition~\ref{prop:interpolate}
need not be the projection used for recursion.

For clarity we specify the period normalization. At the triangulation
limit the curve splits into rational components, one per triangle,
with nodes for internal edges and punctures for boundary edges
\cite[\S\S5.4 and 5.8]{FLZ}. On the compact fibre take the span of
the loops around the necks of the smoothed nodes. It is isotropic
since the loops are disjoint. Cutting at all necks leaves spheres
with disks removed. For a spanning tree of the dual graph, the necks
outside the tree give~$g$ independent loops, dual by intersection to
paths going around the respective fundamental graph cycles. Indeed
gluing first along the tree gives a sphere with~$2g$ holes, paired
to create the handles. Thus the span is Lagrangian. It is precisely
the large-radius $A$-space of~\cite[\S\S5.8--5.10]{FLZ}, since their
cycles are combinations of these loops and puncture loops, the latter
vanish on compactification and their compact $A$-cycles have rank~$g$.
Choose a basis~$\mathfrak a_1,\ldots,\mathfrak a_g$ of this span.

Let~$\mathcal B_z(p,p')$ be the symmetric bidifferential on
$\overline{\mathcal C}_z$ with only a double pole on the diagonal,
principal part~$\dd w(p)\,\dd w(p')/(w(p)-w(p'))^2$ in any local
coordinate~$w$, and zero periods over all~$\mathfrak a_j$ in either
argument. This fixes the fundamental differential of the second kind
\cite[\S5.1]{FLZ}. The period conditions are empty for~$g=0$.

\subsection{Closed coefficients}

Near each~$P_\sigma$ take local logarithms and a square root~$\zeta$
so that
\[
 \widehat x(p)=\widehat x(P_\sigma)+\zeta(p)^2,\qquad
 \widehat y(p)=\widehat y(P_\sigma)+h_1^\sigma\zeta(p)+O(\zeta(p)^2).
\]
Write~$\bar p$ for the local involution~$\zeta\mapsto-\zeta$.
In particular the bar denotes a holomorphic map. We have~$h_1^\sigma\ne0$
since~$\dd\widehat x,\dd\widehat y$ cannot both annihilate the tangent
line. In expressions at~$\bar p$ pull back all differentials to~$p$.

\paragraph{Genus at least two.}
With~$\omega_{0,1}=0$, $\omega_{0,2}=\mathcal B_z$, form the
Eynard--Orantin recursion in the convention of~\cite[\S6.3, p.~70]{FLZ}.
For~$n\ge1$, $2h-2+n>0$, set~$S_n=\{1,\ldots,n-1\}$ and let~$p_I$
denote the list with indices in~$I$ in increasing order. Then
\begin{align*}
 K_\sigma(p_n,p)&=
 \frac{\int_{\xi=p}^{\bar p}\mathcal B_z(p_n,\xi)}
      {2(\Phi(p)-\Phi(\bar p))},\\
 \omega_{h,n}(p_1,\ldots,p_n)
 &=\sum_{\sigma\in\cT}\operatorname*{Res}_{p=P_\sigma}
 K_\sigma(p_n,p)\bigg(
 \omega_{h-1,n+1}(p,\bar p,p_{S_n})\\
 &\hspace{15mm}+
 \sum_{\substack{h_1+h_2=h\\ I\sqcup J=S_n}}
 \omega_{h_1,|I|+1}(p,p_I)\,
 \omega_{h_2,|J|+1}(\bar p,p_J)\bigg).
\end{align*}
The integral is local, the splittings are ordered, and terms of
negative genus are zero. For~$h\ge2$, use a local primitive
$\dd\widetilde\Phi_\sigma=\Phi$ near each~$P_\sigma$ and put
\begin{equation}
 \check F_h(z)=\frac{1}{2-2h}\sum_{\sigma\in\cT}
 \operatorname*{Res}_{p=P_\sigma}
 \widetilde\Phi_\sigma(p)\,\omega_{h,1}(p).
 \label{eq:highres}
\end{equation}
This is~\cite[Definition 6.10]{FLZ}. The arbitrary constants of
integration drop out since~$\omega_{h,1}$ has zero residues.

\paragraph{Genus one.}
We specify how to take the divisor derivatives with the equivariant
unit coordinate fixed. This makes the subtraction of degree zero
unambiguous even if the scalar term in~\eqref{eq:loctheta} varies.
Use the Calabi--Yau torus~$T'$ in the flag weights above. Write
$D_a'=H_a^T|_{T'}$ and~$t'=\sum_{a=1}^b\tau_aD_a'$. Let~$\star$
be small equivariant quantum multiplication at~$t'$ with the degree
weights~$Q^\beta$. Thus the pairing of~$A\star B$ with~$C$ is
the sum of the genus-zero primary three-point invariants with
insertions~$A,B,C$ times~$Q^\beta$, including the classical term.
Denote by~$\lambda_a^\sigma$ the eigenvalue of multiplication
by~$D_a'$ on the common eigenline deforming the fixed point~$x_\sigma$.
We give a computation of these numbers below. Set
\begin{equation}
 r_\sigma=\operatorname*{Res}_{p=P_\sigma}
       \frac{\mathcal B_z(p,\bar p)}{\dd\widehat x(p)},\qquad
 L_a=-\frac{1}{24}\sum_{\sigma\in\cT}\partial_{\tau_a}\log h_1^\sigma
      -\frac12\sum_{\sigma\in\cT} r_\sigma\lambda_a^\sigma ,
 \label{eq:highone}
\end{equation}
where~$z=z(q)$ and~$\partial_{\tau_a}=q_a\partial_{q_a}$. Changing
the local square root does not change the logarithmic derivative.

Here is the justification of~\eqref{eq:highone}. In the notation
of~\cite[Theorem 7.7]{FLZ}, the genus-one differential is
\[
 \dd F_1^{\Xt}
 =\frac1{48}\sum_\sigma\dd\log\Delta^\sigma
  +\frac12\sum_\sigma (R_1)^\sigma_{\ \sigma}\,\dd u^\sigma .
\]
Here~$\Delta^\sigma$ is the inverse squared norm of the corresponding
quantum idempotent, $u^\sigma$ its canonical coordinate, and~$R_1$
the linear coefficient of the quantum $R$-matrix in that theorem.
The identifications used in the proof of~\cite[Theorem 7.9, p.~79]{FLZ}
give
\[
 (h_1^\sigma)^2=-2/\Delta^\sigma,\qquad
 (R_1)^\sigma_{\ \sigma}=-r_\sigma .
\]
These identifications are independent of translation in the unit
direction. Indeed the product is unchanged by the string equation,
and a unit translation by~$v$ multiplies the fundamental solution by
the scalar exponential~$\exp(v/\hbar)$, absorbed by translating every
canonical coordinate by~$v$ in the exponential factor of the solution
\cite[\S\S3.5--3.7 and Theorem 7.1]{FLZ}.
On our slice~$\partial_{\tau_a}u^\sigma=\lambda_a^\sigma$ by the
defining idempotent coordinates~\cite[(3.2)]{FLZ}. This proves that
$L_a$ is the required derivative. In this form the formula uses the
residues of the Bergman tau function of~\cite[Definition 7.8]{FLZ}
without needing its integration constant.

\paragraph{Computing the eigenvalues.}
For completeness this step requires only~\eqref{eq:locI}. In
localized cohomology form the column
\[
 \mathcal J=\left.\left(\e^{(t'-\Theta)/\hbar}I_T\right)\right|_{T'},
\]
where the expression means first restricting~$\Theta,I_T$ to~$T'$.
By~\eqref{eq:locJ} this is the small $J$-function with input~$t'$.
The fixed point restrictions of the~$D_a'$ separate the triangles.
Indeed for two distinct triangles some ray belongs to one alone.
Its divisor restricts to a nonzero weight there and zero at the other
point, and differs from a linear combination of the~$D_a'$ by a
scalar. Choose~$D=\sum_a v_aD_a'$ with distinct restrictions, and
put~$\partial_D=\sum_a v_a\partial_{\tau_a}$ and~$M=|\cT|$. Form
the square matrix~$\mathcal W$ with columns
$(\hbar\partial_D)^j\mathcal J$ for~$0\le j<M$, in a fixed basis.
Then the joint eigenvalues sought are those of
\begin{equation}
 \mathcal M_a=[\hbar^0]\,
       \mathcal W^{-1}(\hbar\partial_{\tau_a}\mathcal W),
 \label{eq:highmatrix}
\end{equation}
labelled by the simultaneous eigenvalues at~$q=0$. The distinct
eigenvalues for~$D$ there determine all the eigenlines by formal
continuation.

To prove the matrix formula let~$\mathcal S$ be the adjoint for
the equivariant pairing of the $S$-operator of~\cite[\S3.6]{FLZ}.
The quantum differential equation and self-adjointness of multiplication
give
\[
 \mathcal J=\mathcal S\,1,\qquad
 \hbar\partial_{\tau_a}\mathcal S=\mathcal S(D_a'\star)
\]
by~\cite[(3.5) and Definition 3.3]{FLZ}. Thus
$\mathcal W=\mathcal S\mathcal P$ where~$\mathcal P$ has columns
$b_0=1$, $b_{j+1}=D\star b_j+\hbar\partial_D b_j$. These are
polynomial in~$\hbar$, and at~$q=0$ the matrix of their restrictions
is the invertible Vandermonde matrix of the values of~$D$. Hence
$\mathcal P^{-1}$ is polynomial in~$\hbar$ coefficient by coefficient
in~$q$. Now
\[
 \mathcal W^{-1}(\hbar\partial_{\tau_a}\mathcal W)
 =\mathcal P^{-1}\big((D_a'\star)\mathcal P+
                      \hbar\partial_{\tau_a}\mathcal P\big).
\]
Taking the constant term proves simultaneous conjugacy to the desired
multiplication operators. In computing the left side, the common
classical exponential in~$\mathcal J$ cancels after differentiation.
More explicitly, factor~$\mathcal W=\e^{t'/\hbar}\mathcal W_+$ using classical multiplication. At degree zero~$\mathcal W_+$ is the Vandermonde matrix above. Its other coefficients have powers of~$\hbar$ bounded above by~$M-1$. Inverting the series in total degree~$l$ uses at most~$l$ positive-degree factors, so extracting the constant power of~$\hbar$ involves only finitely many Laurent coefficients.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:higher}]
For~$\beta\in E\setminus\{0\}$ choose~$a$ with~$d_a(\beta)>0$.
In the notation above,
\begin{equation}
 N_{1,\beta}=\frac{[q^{d(\beta)}]L_a}{d_a(\beta)},\qquad
 N_{h,\beta}=(-1)^{h-1}[q^{d(\beta)}]\check F_h(z(q))
 \quad(h\ge2).
 \label{eq:highcoeff}
\end{equation}
Indeed~$\Xt$ is smooth, semiprojective and toric Calabi--Yau, and
the chosen boundary flag gives an outer leg. Thus the closed theorem
\cite[Theorem 7.6]{FLZ} applies to~\eqref{eq:highres}, while the
genus-one calculation gives the derivative on the fixed-unit slice.
For positive degree, the divisor equation gives the primary weight
$Q^\beta$ and differentiation multiplies it by~$d_a(\beta)$.
Unit insertions vanish in positive degree by the string equation.
In degree zero the primary potential is constant for~$h\ge2$ and
at most linear in~$\tau$ for~$h=1$. Indeed a divisor can be forgotten
with factor zero whenever the remaining constant map is stable.
Thus degree zero contributes only a constant to either expression
before extraction. Properness gives the claimed ordinary invariants.
These are coefficient identities at large radius, with no assertion
of convergence of a sum over genera.

In the real variables~$\e^{-t_\beta}$ the corresponding coefficient
carries the factor~$\eps(\beta)$ by~\eqref{eq:markedcoords}. One
removes it once, before inverting the cover formula. Use~\eqref{eq:highcover} with~$N_{0,\beta}$ from Theorem~\ref{thm:universal}. Its leading term is~\eqref{eq:gv}. At order~$\lambda^{2h-2}$ the new
unknown~$n_\beta^h$ has coefficient one. All remaining terms have
$j<h$ or~$j=h$ and strictly smaller degree under an ample divisor.
The effective lattice degrees of bounded ample degree form a finite
set since the Mori cone is rational polyhedral and the ample
functional is strictly positive on its nonzero vectors. This
determines all the coefficients by induction.
\end{proof}

\subsection{A scalar genus-one formula for the local plane}

The preceding construction uses the marked family. For
$X_1=\operatorname{Tot}(\omega_{\mathbb P^2})$ one can instead start with
a single scalar germ. In this subsection let
\[
 z=-\e^{-3b_1},\qquad q=Q^{\beta_1}=-\e^{-3m},\qquad
 \tau=\log q,\qquad \theta=z\partial_z,\qquad D_q=q\partial_q .
\]
Both logarithms of negative variables have imaginary part~$\pi$.
Put~$\mathcal Y(q)=\F'''(m)/9$. By~\eqref{eq:main} and~\eqref{eq:poly},
\begin{equation}
 \mathcal Y(q)=1-3\sum_{d\ge1}d^3 N_{0,d\beta_1}q^d .
 \label{eq:highyuk}
\end{equation}

\begin{prop}\label{prop:highscalar}
For~$X_1$ the equation
\begin{equation}
 D_q\log(z/q)=\big(\mathcal Y(q)(1+27z)\big)^{1/3}-1,\qquad
 z=q+O(q^2)
 \label{eq:highode}
\end{equation}
with cube root of constant term one determines the inverse mirror map.
With~$J=(D_q\log z)^{-1}$ the standard positive-degree genus-one
potential is
\begin{equation}
 \sum_{d\ge1} N_{1,d\beta_1}q^d
 =\frac{\log(q/z)-\log(1+27z)}{12}-\frac12\log J .
 \label{eq:highhu}
\end{equation}
Thus all terms on the right are determined by the scalar transport
germ through~$\mathcal Y$.
\end{prop}

\begin{proof}
The mirror map and its logarithmic derivative are
\[
 \tau=\log z+\sum_{d\ge1}\frac{(-1)^d(3d)!}{d(d!)^3}z^d,
 \qquad J=\theta\tau .
\]
Indeed on the torus dominated by~$-\e^{b_1}$ the remaining three
monomials have constant product~$1$. Only equal multiplicities of
the three occur in the angular mean of the logarithm, giving the
displayed factorials on multiplying the intercept by~$-3$.
The series converges for~$|z|<1/27$ by the ratio test. The same
ratio gives
\begin{equation}
 (1+27z)\theta^2 J+27z\theta J+6zJ=0 .
 \label{eq:highpf}
\end{equation}

Write~$\widehat A(z)=\F'(m)$ for the hole area. We verify the same
equation for~$V=\theta\widehat A$ directly. Vary four real
coefficients~$\alpha_B,\alpha_C,\alpha_{p_2}>0$, $\alpha_{p_1}<0$ and take the area
of the domain
\[
 \alpha_B\e^y+\alpha_C\e^{-s-y}+\alpha_{p_2}\e^s+\alpha_{p_1}<0.
\]
At the normalized coefficients this is precisely the hole by
\eqref{eq:area}. The exponential sum is strictly convex and tends to
infinity at infinity, and its minimum is negative near the chosen
point. Thus the boundary is regular and the domains are uniformly
bounded under small coefficient variations. Positive rescalings of
the equation and translations in~$(s,y)$ reduce the three positive
coefficients to one, so the area depends only on
$z=\alpha_B\alpha_C\alpha_{p_2}/\alpha_{p_1}^3$. For this area the derivatives
$\partial_{\alpha_B}\partial_{\alpha_C}\partial_{\alpha_{p_2}}$ and
$\partial_{\alpha_{p_1}}^3$ agree. Indeed replace the step function of the
displayed sum by a smooth approximation, with a common compact
cutoff equal to one near the closed domains. The two third derivatives
agree before integration since~$\e^y\e^{-s-y}\e^s=1$. Passing to the
limit gives equality in distributions in the coefficients. The area
is smooth by using the defining function as a coordinate near the
boundary. Multiplication by~$\alpha_B\alpha_C\alpha_{p_2}$ gives
\[
 \theta^3\widehat A+z(3\theta)(3\theta+1)(3\theta+2)\widehat A=0,
\]
which proves the assertion about~$V$.

By~\eqref{eq:highpf} the Wronskian satisfies
\[
 \theta\big((1+27z)(J\theta V-V\theta J)\big)=0.
\]
The constant equals one. Indeed by~\eqref{eq:exactarea} the area
is~$\tfrac12(\log|q|)^2-\pi^2/2$ plus a convergent series vanishing
at zero. Differentiating that expansion with~$\theta=J D_q$ gives
$V=J(\log|q|+O(q))$ and~$\theta V\to1$ as~$z\to0^-$, while
$J\to1$ and~$\theta J=O(z)$. Consequently
\[
 \mathcal Y(q)=D_q^2\widehat A
   =\frac{J\theta V-V\theta J}{J^3}
   =\frac{1}{(1+27z)J^3}.
\]
This proves~\eqref{eq:highode}. In degree~$n\ge1$ its right side
uses~$z/q$ only through degree~$n-1$, while on the left the new
coefficient is multiplied by~$n$. This gives uniqueness by recursion.

Finally apply Hu's local mirror theorem~\cite[(8)--(12) and
Theorem 1.2]{Hu} for the single summand
$\mathcal O_{\mathbb P^2}(-3)$. In his notation
$n=3$, $l=1$, $a_1=3$, $t=\log z$, $T=\tau$ and~$I_1=J$.
Indeed the constant and linear coefficients in his auxiliary
variable~$w$ are~$1$ and~$\tau$ by the series above. His even case
gives~\eqref{eq:highhu} for the ordinary genus-one invariants.
\end{proof}

\paragraph{The first ray in every cyclic resolution.}
Theorem~\ref{thm:face} treats genus zero. We now compare higher genera as well. As a check, the series for~$\tau-\log z$ begins with
$-6z+45z^2-560z^3$. Thus
\begin{align*}
 z&=q+6q^2+9q^3+O(q^4),\\
 \mathcal Y(q)&=1-9q+135q^2-2196q^3+O(q^4),\\
 \sum_{d\ge1}N_{1,d\beta_1}q^d
 &=\tfrac14q-\tfrac38q^2-\tfrac{23}{3}q^3+O(q^4).
\end{align*}
From~\eqref{eq:highyuk} and~\eqref{eq:gv} the first three values
of~$n^0_{d\beta_1}$ are~$3,-6,27$. Since
$(2\sin(x/2))^{-2}=x^{-2}+1/12+O(x^2)$, the constant term in
\eqref{eq:highcover} reads
\[
 N_{1,d\beta_1}=\sum_{k\mid d}\frac{1}{k}
 \left(n^1_{(d/k)\beta_1}+\frac{n^0_{(d/k)\beta_1}}{12}\right).
\]
This gives~$n^1_{\beta_1}=n^1_{2\beta_1}=0$ and
$n^1_{3\beta_1}=-23/3-27/12-1/12=-10$. These coefficients agree with the local~$\mathbb P^2$ calculation of Klemm and Zaslow~\cite[Fig.~2]{KZ}.

These values hold on the first ray of~$X_g$ for every~$g\ge1$.
In fact the invariants of~$X_g$ and~$X_1$ in degree~$d\beta_1$ agree
for every~$d\ge1$ and every~$h$. By~\eqref{eq:basis} and the Mori
cone calculation, each nonconstant component has class a positive
multiple of~$\beta_1$. Its intersection with~$E_1$ is negative,
forcing it into~$E_1$. Connectedness then puts the entire image
there. The open toric neighbourhood given by all cones containing
the ray of~$p_1$ and their faces has exactly the four-ray fan of
$X_1$, with the relation~$B+C+p_2=3p_1$. Every such map factors
through this open subset, also in families, and the obstruction
theory restricts unchanged because the tangent bundle does.
This proves the equality of the virtual degrees and hence of the
cover coefficients.

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}